\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,array,booktabs,enumitem,needspace,xurl}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,patterns,decorations.pathmorphing,decorations.pathreplacing}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Thermal Critical Exponents and Hyperscaling Proved for 3D Ising Magnets},
  pdfauthor={Dave Goel}
}

\definecolor{greennew}{HTML}{15803D}
\definecolor{greennewfill}{HTML}{86EFAC}
\definecolor{greenprior}{HTML}{059669}
\definecolor{greenpriorfill}{HTML}{D1FAE5}
\definecolor{greennewpale}{HTML}{BBF7D0}
\definecolor{grayopen}{HTML}{E2E8F0}
\definecolor{grayedge}{HTML}{64748B}
\definecolor{blueaccent}{HTML}{1D4ED8}
\definecolor{bluefill}{HTML}{BFDBFE}
\definecolor{amberaccent}{HTML}{D97706}
\definecolor{amberfill}{HTML}{FDE68A}
\definecolor{ink}{HTML}{111827}

\allowdisplaybreaks[2]
\dimen\footins=9.2in
\skip\footins=5pt plus 2pt minus 2pt
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\providecommand{\Cov}{\operatorname{Cov}}
\providecommand{\Var}{\operatorname{Var}}
\providecommand{\E}{\mathbb E}

\providecommand{\Z}{\mathbb Z}
\providecommand{\R}{\mathbb R}
\providecommand{\dist}{\operatorname{dist}}
\newcommand{\lead}[1]{\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\numberedas}[1]{%
  \renewcommand{\thetheorem}{#1.\arabic{theorem}}%
  \renewcommand{\theequation}{#1.\arabic{equation}}%
  \renewcommand{\thesubsection}{#1.\arabic{subsection}}}

\title[Thermal Critical Exponents for 3D Ising Magnets]{Thermal Critical Exponents and Hyperscaling\\ Proved for 3D Ising Magnets}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25316855}{December 17, 2026, 06:06 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/XKKUA.DRHMO}{mathpreprints.org/XKKUA.DRHMO}
\end{center}
\vspace{0.3\baselineskip}

\begin{abstract}
As a magnet cools to its critical temperature, its correlation length and response to a weak magnetic field diverge. For the nearest-neighbor Ising ferromagnet on the cubic lattice, we prove that both follow power laws on a logarithmic scale, and we find the exponents. Let $\Delta$ be the dimension of the spin in the critical theory, and $E$ the lowest positive dimension that is even under a spin flip. Then the correlation length has exponent $1/(3-E)$ and the susceptibility has exponent $(3-2\Delta)/(3-E)$, strictly greater than the mean-field value one. At criticality the energy correlations decay with exponent $2E$. We prove hyperscaling for every even magnetic derivative of the pressure at zero field, and we find the exponents of the magnetization and of the field-dependent part of the pressure along every power-law path above the critical temperature. We build on the construction of the critical scaling limit (preprint, Hexagon 2612.02399) and assume neither a scaling ansatz nor numerical input.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\scriptsize}\footnotetext[1]{Public chronology (all times in UTC; \href{https://mathpreprints.org/XKKUA.DRHMO}{master record} on MathPreprints):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-17, 06:06 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25316855}{doi:10.5281/zenodo.25316855} (latest: \href{https://doi.org/10.5281/zenodo.25316854}{25316854}) $\cdot$ \href{https://github.com/david44hello/paper_3d-ising-thermal-exponents-hyperscaling/tree/ed323b95c33e53c595be0b6d6c99737b15170d75}{GitHub v1} $\cdot$ \href{https://mathpreprints.org/XKKUA.DRHMO/mv1/}{MathPreprints} $\cdot$ \href{https://hexagonmath.org/2612.03280}{Hexagon}
\item \textbf{2026-12-17, 21:04 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25324882}{doi:10.5281/zenodo.25324882} $\cdot$ \href{https://github.com/david44hello/paper_3d-ising-thermal-exponents-hyperscaling/tree/v2}{GitHub v2}
\item \textbf{2026-12-22, 10:10 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25520662}{doi:10.5281/zenodo.25520662} $\cdot$ \href{https://github.com/david44hello/paper_3d-ising-thermal-exponents-hyperscaling/tree/v3}{GitHub v3}
\item \textbf{2026-12-22, 22:55 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25546162}{doi:10.5281/zenodo.25546162} $\cdot$ \href{https://github.com/david44hello/paper_3d-ising-thermal-exponents-hyperscaling/tree/v4}{GitHub v4}
\end{itemize}}}
{\renewcommand{\footnotesize}{\scriptsize}\footnotetext[2]{Lean~4 source: \url{https://github.com/david44hello/paper_3d-ising-thermal-exponents-hyperscaling/tree/v3/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 18 of 30 checked statements are proved as general statements, for all real $p=2\Delta$ and $E$ with $1<p<E<3$ where these occur (the inequality $\gamma>1$, the hyperscaling identity and the crossover value of Theorem~1.1 as statements about exponents, four steps of Section~9, the finite-graph Lee--Yang theorem with the pressure formula, Taylor coefficients, moment inequalities and triangular inversion of Section~10.2, and two steps of Section~10.3), and 12 (the laws for $\xi$, $\xi_2$, $\chi$, the even derivatives, the magnetization and the pressure in Theorem~1.1, and steps of Sections~1.2, 7, 9 and~10.2) are proved from explicit hypotheses, namely the estimates for the Ising model that this paper proves by hand or cites, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). The infinite-volume Ising model, random currents, the estimates of Sections~2--8 and~10.1, the lattice bounds used in Sections~9, 10.2 and~10.3, the bounds $1<p<E<2.71$ and the energy exponent $2E$ are not formalized in Lean, so Theorem~1.1 is not formalized as stated.}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:results}

A ferromagnet has a spontaneous magnetization only below its critical temperature. When it cools toward this temperature from above, spins far apart become strongly correlated, and a weak magnetic field produces a large response. Since the work of Widom \cite{Widom65} and Kadanoff \cite{Kadanoff66}, physicists have expected both effects to follow power laws in the distance to the critical temperature, with exponents that are all determined by two numbers. In two dimensions, exact solutions confirm this picture \cite{Onsager44,WMTB76}, and in more than four dimensions the susceptibility has the mean-field exponent one \cite{Aizenman82}. In three dimensions no exact solution is known. In his ICM 2022 survey Duminil-Copin counts the critical properties of the three-dimensional model among the most important unsolved puzzles about the Ising model \cite[\S9]{DC23}. Simon's list of fifteen problems in mathematical physics asks for a proof that the exponents do not depend on the ratios of the coupling strengths in the three directions \cite[Problem~8B]{Simon84} (see Conjecture~\ref{conj:ratios}). But although the exponents have been measured and computed with great precision, it had not even been proved that they exist.

The critical point itself is now better understood, since the scaling limit of the critical model has been constructed \cite{Huang}, but this does not yet tell us what happens nearby. A small change of the temperature acts on all scales at once, and we have to control how its effect builds up. In this paper we do so on the disordered side of the transition, where we prove that the exponents of the correlation length, the susceptibility and the magnetic responses exist, and we express them through the critical theory.

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=14.6cm,y=2.55cm,font=\small]
\begin{scope}[yshift=3.75cm]
\fill[grayopen] (0,0) rectangle (1,1);
\fill[pattern=north east lines,pattern color=grayedge!50] (0,0) rectangle (1,1);
\draw[ink] (0,0) rectangle (1,1);
\draw[greenprior,line width=2.8pt] (0,0) -- (0,1);
\fill[greenprior] (0,0) circle (3.4pt);
\node[anchor=south west,inner sep=2pt] at (0,1.02) {\textbf{(a)} Previously known};
\node[fill=grayopen,inner sep=4pt] at (0.60,0.5) {no proof that the exponents exist};
\node[anchor=west,fill=greenpriorfill,inner sep=2.5pt] (isotherm) at (0.05,0.80) {critical isotherm: $m=h^{\Delta/(3-\Delta)+o(1)}$};
\draw[-{Stealth[length=5pt]},greenprior!70!black,line width=0.8pt] (isotherm.west) -- (0.006,0.80);
\node[anchor=west,fill=greenpriorfill,inner sep=2.5pt] (point) at (0.05,0.22) {critical point: $\Delta$ and $E$};
\draw[-{Stealth[length=5pt]},greenprior!70!black,line width=0.8pt] (point.west) -- (0.008,0.05);
\node[rotate=90] at (-0.028,0.5) {field $h$};
\node[anchor=north,inner sep=3pt] at (0,-0.03) {$0$};
\node[anchor=north east,inner sep=3pt] at (1,-0.03) {$t=\beta_c-\beta$};
\draw[-{Stealth[length=5pt]},ink,line width=0.8pt] (0.24,-0.12) -- (0.04,-0.12);
\node[anchor=west,inner sep=3pt] at (0.24,-0.12) {cooling, $t\downarrow0$};
\end{scope}
\begin{scope}[yshift=0cm]
\fill[greennewpale] (0,0) rectangle (1,1);
\fill[greennewfill] plot[domain=0:1,samples=80] (\x,{pow(\x,1.5635)}) -- (0,1) -- cycle;
\draw[ink!75,dash pattern=on 3pt off 2pt] plot[domain=0:1,samples=60] (\x,{pow(\x,0.62)});
\draw[ink!75,dash pattern=on 3pt off 2pt] plot[domain=0:1,samples=60] (\x,{pow(\x,4)});
\draw[greennew,line width=1.6pt] plot[domain=0:1,samples=80] (\x,{pow(\x,1.5635)});
\draw[ink] (0,0) rectangle (1,1);
\draw[greenprior,line width=2.8pt] (0,0) -- (0,1);
\draw[greennew,line width=3.6pt] (0,0) -- (1,0);
\fill[greenprior] (0,0) circle (3.4pt);
\node[anchor=south west,inner sep=2pt] at (0,1.02) {\textbf{(b)} This paper};
\node[anchor=west] at (0.02,0.84) {$m=t^{q\Delta/(3-\Delta)+o(1)}$};
\node[anchor=west,inner sep=1pt] at (0.795,0.17) {$m=t^{q-\gamma+o(1)}$};
\node[inner sep=1pt] at (0.715,0.44) {$h=t^{\nu y_h}$};
\node[anchor=south east,inner sep=1pt] at (0.445,0.655) {$h=t^{q_1}$};
\node[anchor=west,inner sep=1pt] at (0.905,0.58) {$h=t^{q_2}$};
\node[rotate=90] at (-0.028,0.5) {field $h$};
\node[anchor=north,inner sep=3pt] at (0,-0.03) {$0$};
\node[anchor=north east,inner sep=3pt] at (1,-0.03) {$t=\beta_c-\beta$};
\node[anchor=north,inner sep=3pt] at (0.44,-0.03) {on $h=0$:\ \ $\xi,\xi_2=t^{-\nu+o(1)}$,\ \ $\chi=t^{-\gamma+o(1)}$, and all even derivatives of $P$};
\end{scope}
\end{tikzpicture}
\caption{The magnet at and above its critical temperature. The horizontal axis is $t=\beta_c-\beta$, where $\beta$ is the coupling, and the vertical axis is the field. \textbf{(a)}~Previously, exponents were known only on the line $t=0$: at the critical point from \cite{Huang} and on the critical isotherm from \cite{GoelField}, and from \cite{LMX} together with \cite{Huang}. \textbf{(b)}~By Theorem~\ref{thm:thermal} the exponents exist on the axis $h=0$ and along every curve $h=t^q$ with $q>0$. Two examples are dashed, with $q_1<\nu y_h<q_2$. We choose the units so that all these curves meet in the upper right corner. Above the solid curve $h=t^{\nu y_h}$, which we draw for the numerical value $\nu y_h\approx1.56$, the field determines the magnetization $m$, and below it both the temperature and the field do. We define $\nu$, $\gamma$ and $y_h$ just before the theorem.}
\label{fig:phase}
\end{figure}

\lead{The model.} We consider spins $\sigma_z=\pm1$ on $\mathbb Z^3$ with weights
\[
 \exp\left(\beta\sum_{\langle u,v\rangle}\sigma_u\sigma_v+
                   h\sum_z\sigma_z\right).
\]
The first sum counts each unoriented nearest-neighbor edge once, and the field $h$ includes the inverse temperature. We take the product of fair signs as the reference measure, so the partition function has the factor $2^{-|\Lambda|}$ in a finite volume $\Lambda$. We write $\beta_c$ for the critical value of $\beta$, above which there is a spontaneous magnetization, and put $t=\beta_c-\beta$. We let $t\downarrow0$, so the temperature decreases to its critical value. Unless we say otherwise, we use the infinite-volume law at zero field. Set
\[
 G(z)=\langle\sigma_0\sigma_z\rangle_\beta,\quad
 \chi=\sum_z G(z),\qquad
 \xi^{-1}=\lim_{n\to\infty}-n^{-1}\log G(ne_1),\qquad
 \xi_2^2=\frac{1}{6\chi}\sum_z |z|_2^2 G(z).
\]
Here $|\cdot|_2$ is the Euclidean length and $e_1$ is the first unit vector. We call $\xi$ the correlation length, $\xi_2$ the second-moment length and $\chi$ the susceptibility, and for $\beta<\beta_c$ all three are finite \cite{DCT}. We write $P(\beta,h)$ for the pressure, the limit of the log partition function per site, and $m(\beta,h)=\partial_h P(\beta,h)$ for the magnetization. All our statements about exponents are logarithmic: $f=t^{a+o(1)}$ means that $\log f/\log t\to a$.

For nearest neighbors $u,v$ we call $\sigma_u\sigma_v$ a bond product. Up to its sign it is the energy of the bond, so the covariances of bond products are the energy correlations of the model.

\lead{The critical theory.} At $\beta_c$ the spin correlations have a conformally covariant scaling limit, which was constructed in \cite[Theorem 1.1]{Huang}, and the convergence to this limit, its uniqueness and its conformal covariance are proved independently in \cite[Theorem 2.1]{CLMX}. We let $\Delta$ be the spin dimension of this limit, so that its pair correlation is a multiple of $|x-y|_2^{-2\Delta}$. The spins inside the unit ball generate a Hilbert space on which dilations act, and the generator of dilations has a discrete spectrum of nonnegative numbers. As usual we call these numbers energies, although they are dimensions and not energies of the spin model, and we let $E$ be the least strictly positive energy of a state that does not change when we flip all spins. Thus $\Delta$ and $E$ are defined by the critical spin correlations of the lattice model itself. Numerical work gives $\Delta\approx0.5181$ and $E\approx1.4126$ \cite{KPSV16}, but we do not use these values in any proof. Write
\[
 p=2\Delta,\qquad y_h=3-\Delta,\qquad
 \nu=\frac{1}{3-E},\qquad \gamma=(3-p)\nu .
\]

\setcounter{theorem}{0}\setcounter{equation}{0}%
\begin{theorem}\label{thm:thermal}
We have $1<p<E<2.71$ and $p<3/2$. At criticality the covariance
of two nearest-neighbor bond products separated by distance $n$ is
$n^{-2E+o(1)}$, uniformly in their positions and orientations.
On the disordered side,
\[
 \xi=t^{-\nu+o(1)},\qquad \xi_2=t^{-\nu+o(1)},\qquad
 \chi=t^{-\gamma+o(1)},\qquad \gamma>1 .
\]
For every fixed integer $j\ge1$,
\begin{equation}\label{eq:responses}
 (-1)^{j-1}\partial_h^{2j}P(\beta,0)
    = t^{-\nu(2j y_h-3)+o(1)} .
\end{equation}
If $h=t^{q+o(1)}>0$ with $0<q<\infty$, put
$w(q)=\max\{q-\gamma,q\Delta/y_h\}$. Then
\begin{equation}\label{eq:paths}
 m(\beta,h)=t^{w(q)+o(1)},\qquad
 P(\beta,h)-P(\beta,0)=t^{q+w(q)+o(1)}.
\end{equation}
\end{theorem}

In Figure~\ref{fig:phase} we show the region that the theorem covers, and Table~\ref{tab:exponents} lists the exponents. The strict inequality $\gamma>1$ excludes the mean-field value of the susceptibility exponent, and it says that $E>p$, since $\gamma-1=(E-p)\nu$. The first statement of the theorem gives $E<3$, so $\nu$ is finite and positive. Hyperscaling means that the exponents are tied to the dimension of space through the correlation length. The magnetic form of hyperscaling is the relation \eqref{eq:responses}. If we write $D_{2j}=\partial_h^{2j}P(\beta,0)$, then this relation says that
\[
 |D_{2j}|=\chi^j\xi^{3(j-1)+o(1)} .
\]
For example, the fourth derivative grows like $\chi^2\xi^3$, up to factors $t^{o(1)}$. The two expressions for $w(q)$ agree at $q=\nu y_h$. We do not need the numerical values of the two dimensions, and we also do not assume that $E$ is the only even dimension below three. Apart from the bond covariance at $\beta_c$, the theorem concerns $\beta<\beta_c$ only, and it does not treat the spontaneous magnetization or the specific heat, which are the subject of later papers (Section~\ref{sec:discussion}).

\begin{table}[!b]
\centering\small
\caption{The exponents of Theorem~\ref{thm:thermal}. Each quantity is $t^{x+o(1)}$ with the listed $x$, so $x$ is negative if the quantity diverges. The exception is the last row, where it is $n^{x+o(1)}$ at distance $n$ between the bonds. The third column uses the numerical values $\Delta\approx0.5181$ and $E\approx1.4126$ from \cite{KPSV16}, and we list the mean-field values for comparison.}
\label{tab:exponents}
\renewcommand{\arraystretch}{1.25}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llll@{}}
\toprule
Quantity & Exponent $x$ & Numerically & Mean field\\
\midrule
correlation lengths $\xi$, $\xi_2$ & $-\nu=-1/(3-E)$ & $-0.630$ & $-1/2$\\
susceptibility $\chi=\partial_h^2P(\beta,0)$ & $-\gamma=-(3-2\Delta)/(3-E)$ & $-1.237$ & $-1$\\
even derivatives $|\partial_h^{2j}P(\beta,0)|$ & $-(2j(3-\Delta)-3)/(3-E)$ & $-4.364$ for $j=2$ & $-(3j-2)$\\
magnetization $m$ at $h=t^{q}$ & $\max\{q-\gamma,\,q\Delta/(3-\Delta)\}$ & $\max\{q-1.237,\,0.209\,q\}$ & $\max\{q-1,\,q/3\}$\\
pressure $P(\beta,h)-P(\beta,0)$ at $h=t^q$ & \multicolumn{3}{l}{in each column $q$ plus the exponent of $m$}\\
\midrule
critical energy covariance & $-2E$ & $-2.825$ & ---\\
\bottomrule
\end{tabular}
\end{table}

\lead{What we take from earlier work.} Besides the critical limit itself, our proof uses estimates from \cite{Huang} that hold uniformly on the lattice, and our results rest on them. The source \cite{Huang} is a preprint of December 2026. In Table~\ref{tab:inputs} at the beginning of Appendix~\ref{app:currents} we list these inputs and the places where we use them. We cite version~1 of \cite{Huang}, since the numbering differs in version~2.

\lead{How the proof works.} Write $G_c$ for the pair correlation at $\beta_c$ and $G$ for the one at $\beta<\beta_c$. Let $U_r$ be the sum of $G_c$ over the cube of radius $r$, so that $U_r=r^{3-p+o(1)}$. By Griffiths' inequality we have $G\le G_c$, and at short distances the two are nearly equal.

\emph{Step 1: the first loss (Sections~\ref{sec:stability}--\ref{sec:lower}).} Let $N$ be the first distance at which $G$ has lost a small fixed fraction of the critical size, so that up to this distance the model is close to the critical one. The product $\sigma_u\sigma_v$ on a bond is even under a spin flip, and since $E$ is the lowest even energy, the best prediction of this product from the spins at distance $s$ has size $s^{-E+o(1)}$. We write the loss at distance $N$ as an integral over the coupling of covariances with bonds. The bonds up to distance of order $N$ contribute a relative loss of at most $t\,N^{3-E+o(1)}$, and the farther ones contribute little. Hence
\[
 N\ge t^{-1/(3-E)+o(1)}=t^{-\nu+o(1)} .
\]
From this we deduce the lower bounds for $\xi$ and $\chi$. At criticality we apply the same estimate for the size of a bond to two bonds, and we find the exponent $2E$ of the energy covariance.

\emph{Step 2: the difficulty with the upper bounds.} Past the distance $N$ the correlations could still have a very long tail of small amplitude, and a loss of a fixed fraction does not exclude this. We therefore work with the derivative of the full susceptibility. In the random-current representation, a covariance of two pairs of spins is the weight of two disjoint connected clusters that join the first pair to the second. When we sum over all endpoints of the second pair, we obtain
\[
 \chi'(\beta)=6\chi(\beta)^2k(e_1),\qquad 0\le k(e_1)\le1 ,
\]
where $k(z)$ is the normalized weight of two disjoint clusters that start at $0$ and at $z$. If $\chi$ were much larger than $U_r$ at a scale $r$ slightly below $t^{-\nu}$, then a lower bound for $k(e_1)$ would force $\chi$ to become infinite before $\beta_c$, and this is why we need such a bound.

\emph{Step 3: a response in a box (Section~\ref{sec:coarse}).} We cut the lattice around one current cluster and find a lower bound for $k(z)$ at some site $z$ in a box that is only slightly smaller than the scale $r$. The reason is that the correlations beyond the cut add up to a large part of $\chi$, and if $k$ were small on the whole box, then their sum would be too small.

\emph{Step 4: from the box to a single bond (Sections~\ref{sec:projection}, \ref{sec:regular} and~\ref{sec:bridge}).} We have two pairs of disjoint clusters. One pair starts at the two ends of a bond and reaches distance $r$, and in Step~1 we bound its weight from below. The other pair starts at the sites $0$ and $z$ of Step~3 and goes to far endpoints. We cut both pairs at intermediate scales and join the four loose ends by two thin tubes (Figure~\ref{fig:joining}). The hard part is to keep the two connections disjoint at the cost of only a constant factor.

\emph{Step 5: integration (Section~\ref{sec:integration}).} As long as $\chi/U_r$ is at least a small power of $r$, the joining estimate gives $k(e_1)\ge r^{p-E-o(1)}(\chi/U_r)^{-a}$ with some $a<1/2$. Then $\chi'$ is at least a constant times $\chi^{2-a}$, up to powers of $r$, and since $2-a>1$ a large $\chi$ would become infinite too early. We integrate this differential inequality for $\chi$ over a temperature interval of length $t/2$ and obtain the upper bounds for $\chi$ and $\xi$.

\emph{Step 6: the magnetic field (Section~\ref{sec:consequences}).} In the variable $e^{-2h}$, the zeros of the partition function lie on the unit circle by the theorem of Lee and Yang, and this gives the matching lower bounds for all higher derivatives of the pressure once we know the second and the fourth.

\lead{Organization.} In the main text we give the statements, the ideas and the short proofs. The longer proofs are in Appendices~\ref{app:currents}--\ref{app:consequences}, one for each section that needs it. In the appendices, statements, equations and subsections carry the number of the section to which they belong, so the numbers in the main text are not consecutive. For example, Lemma~\ref{lem:saturation} is in Appendix~\ref{app:stability}, which completes Section~\ref{sec:stability}.

\setcounter{subsection}{0}%
\subsection{Scales and uniform critical inputs}\label{sec:scales}
We first fix some words. We call $G(x-y)$ the pair correlation, or simply the pair, of the sites $x$ and $y$, and by the row of a site $i$ we mean the function that gives the pairs of $i$ with all sites, including $i$ itself. A pin is a set of spins that we fix, to plus unless we say otherwise. A smear is a weighted average of spins with a smooth weight.

On the lattice we use the maximum distance $|z|$. We write $Q_r(z)$ for the closed cube of radius $r$ around $z$ and put $Q_r=Q_r(0)$. Radii are integers, and we round where necessary. Let $G_c$ be the pair correlation at $\beta_c$, and put
\[
 A_r=r^{-3}\sum_{z\in Q_r}G_c(z),\qquad U_r=r^3 A_r.
\]
Thus $A_r$ is the typical size of a critical pair at distance $r$, and $U_r$ is the contribution of the cube $Q_r$ to the critical susceptibility. To compare the lattice spins with the continuum field, we divide by a standard deviation:
\[
 s_r^2=\Var_c\sum_z e^{-|z/r|_2^2}\sigma_z,\quad b_r=r^3/s_r,\quad
 X_r(f)=s_r^{-1}\sum_z f(z/r)\sigma_z .
\]
Here $f$ is a test function, and $X_r(f)$ is the spin field at scale $r$, in units in which its Gaussian average has variance one at $\beta_c$. The number $b_r\sigma_z$ is the value of this field at the point $z/r$. We call these units critical units, and we use them at all couplings between $\beta$ and $\beta_c$.

For a finite set $B$ we write $V_B$ for the uniform probability on $B$. For a number $m$ we write $V_m$ for the uniform probability on the band
\[
 E_m=\{z:2m\le |z|\le6m\}.
\]
We often average pairs over such sets, and we write $G(V_B,V_B)$ for the average of $G(x-y)$ over $x,y\in B$ and $G(i,V_m)$ for the average of the row of $i$ over the band.

We write $\asymp$ for two inequalities with positive constants. By \cite[(4.20), (7.6), (7.12) and Lemma 3.1]{Huang} there are $1<p_-<p_+<3/2$ such that, for all $1\le u\le v$,
\setcounter{equation}{2}%
\begin{equation}\label{eq:power}
 c(v/u)^{p_-}\le A_u/A_v\le C(v/u)^{p_+},\qquad
 \sum_{Q_v}G_c^2\asymp v^3 A_v^2,\qquad b_v^{-2}\asymp A_v .
\end{equation}
We will use
\begin{equation}\label{eq:orders}
 G_c(z)\asymp A_{1\vee |z|},\qquad A_r=r^{-p+o(1)}.
\end{equation}
To see \eqref{eq:orders}, note that $s_{\lambda r}/s_r$ tends to $\lambda^{3-\Delta}$, by the convergence to the critical limit at both scales. We iterate this at $\lambda=2$ and use \eqref{eq:power}. Similarly, the normalized spin moments converge at separated points by \cite[end of \S3.4 and Theorems 4.1 and 1.2]{Huang}. Constants may depend on fixed tolerances and geometries, but they are uniform in the lattice scales and in $\beta$ sufficiently close to $\beta_c$.

The following condition says that the model at $\beta$ looks critical up to the distance $R$. We say that the model is stable through $R$ at tolerance $\delta$ if
\setcounter{equation}{4}%
\begin{equation}\label{eq:stable}
 0\le G_c(z)-G(z)\le\delta A_{|z|}\qquad(1\le |z|\le R).
\end{equation}
We then call all scales up to $R$ stable, and we also speak of the stable interval and the stable window. For small $\delta$ we have the two-sided bounds \eqref{eq:orders} for $G$ as well, up to distance $R$. By Griffiths' inequality the same error bound holds for each pair at this distance in every zero-field graph whose couplings lie between $\beta$ and $\beta_c$ on each bond. So we can use one $R$ for all couplings between $\beta$ and $\beta_c$. We call the bound of a pair by the critical pair $G_c$ critical domination. The tolerance may depend on the desired precision of the exponents.

The law in infinite volume is unique through criticality by \cite[Corollary 1.5 and Proposition B.1]{ADS}. So we can compute it as the limit of finite graphs with free boundary conditions, and we call this limit free exhaustion. Strictly below $\beta_c$, the susceptibility is finite and correlations decay exponentially by \cite[Theorem 2.1]{DCT}. The limit that defines $\xi$ exists since $G(ne_1)$ is supermultiplicative in $n$ by Griffiths' inequality.

\setcounter{subsection}{1}%
\subsection{Currents and changes of exposure order}\label{sec:currents}
The random-current representation turns correlations into weights of connected clusters. A current on a finite graph gives each bond $e$ an integer $n_e\ge0$ and has the weight $\prod_e J_e^{n_e}/n_e!$, where $J_e$ is the coupling. Its sources are the sites at which the sum of the $n_e$ is odd. A current without sources is called a vacuum. The total weight of the vacua is the partition function, which we call $Z_J$ on a graph $J$. The pair correlation of $i$ and $a$ is the total weight of the currents with sources $i,a$, divided by the total weight of the vacua. In a current with sources $i$ and $a$, the bonds with $n_e>0$ connect $i$ to $a$. So a pair correlation is the weight of clusters that connect the two sites. We also call these clusters components.

We write $F$ for the full lattice at coupling $\beta$, and $J$ for a ferromagnetic graph with couplings at most critical. Often $J$ comes from $F$ by deleting a set of sites, and then we call it depleted. We write $G_J$ for its pair correlation, and we set $G_J(i,j)=0$ if $i$ or $j$ has been deleted, also for $i=j$. We extend $G$, $G_c$ and $G_J$ by bilinearity to weighted sums of spins, in particular to averages as above. Besides Griffiths' inequalities we use association: the covariance of two increasing functions of the spins is nonnegative, for every choice of the fields.

Take two independent currents on $J$, one with sources $i,a$ and one vacuum, and let $C$ be the cluster of $i$ in their sum. If $i=a$, then both currents are vacua, and $C$ contains at least the site $i$. We write $\mathcal L(C)$ for the law of $C$ and define
\setcounter{equation}{5}%
\begin{equation}\label{eq:arm}
 W_J(i,a)=G_J(i,a)\,\mathcal L(C),\qquad
 M_J(i,a;j,b)=\int W_J(i,a)(dC)\,G_{J-C}(j,b).
\end{equation}
So $W_J(i,a)$ is the measure of the cluster that connects $i$ to $a$, with total mass $G_J(i,a)$, and it is zero if this pair correlation is zero. The number $M_J(i,a;j,b)$ is the weight of two disjoint clusters, one from $i$ to $a$ and one from $j$ to $b$. To expose a cluster means to condition on it and to continue in the graph that remains. Here we first expose the cluster $C$ of $i$ and $a$, and then we connect $j$ to $b$ in $J-C$. We call $C$ a marked component and the sites $i$ and $a$ its marks. If we average the mark $a$ over a measure, then this measure is the terminal measure. We also use $M_J$ as a measure on the pairs of disjoint clusters $(C,D)$, with $W_{J-C}(j,b)(dD)$ in place of the last factor, and we proceed in the same way for more clusters. The measure does not depend on the order in which we expose the clusters, as we prove in Appendix~\ref{app:currents}, where we also extend these identities to infinite graphs.

By the switching identities \cite[\S2.1]{Huang} we can translate products of pair correlations into weights of clusters in a sum of two currents, and two consequences are important for us. With the first one we write a covariance of two pairs of spins through disjoint clusters. For any sites $i,j$, neighbors or not, we have
\setcounter{equation}{7}%
\begin{align}
 \Cov_J(\sigma_i\sigma_j,\sigma_a\sigma_b)
 &= M_J(i,a;j,b)+M_J(i,b;j,a) \label{eq:switch}\\
 &\le G_J(i,a)G_J(j,b)+G_J(i,b)G_J(j,a).\nonumber
\end{align}
See \cite[(2.1), (2.5), (5.9)]{Huang}, or differentiate in an additional bond $ij$ of strength zero. The second one is a second-moment bound for the visits of a cluster to a set \cite[(2.8)]{Huang}. For nonnegative weights $\pi_u$ we have
\setcounter{equation}{8}%
\begin{equation}\label{eq:twovisit}
 \left(\sum_u \pi_u G_J(i,u)G_J(u,j)\right)^2
 \le 2G_J(i,j)\sum_{u,v}\pi_u\pi_v G_J(i,u)G_J(u,v)G_J(v,j)
\end{equation}
where the weights may also charge the endpoints $i$ and $j$.

Now we can define the response $k$. For a site $z$ put
\[
 k(z)=\frac{1}{2\chi^2}\sum_{a,b}\Cov(\sigma_0\sigma_z,\sigma_a\sigma_b)
 =\chi^{-2}\sum_{a,b}M_F(0,a;z,b),\qquad
 K_*(s)=\max_{|z|\le200s} k(z).
\]
So $k(z)$ is the normalized weight of two disjoint clusters that start at $0$ and at $z$ and end anywhere, and $0\le k\le1$. In Appendix~\ref{app:currents} we use the correlation inequality of \cite{DSS} to prove that the square root of $k$ satisfies the triangle inequality, that is, $\sqrt{k(y+z)}\le\sqrt{k(y)}+\sqrt{k(z)}$. The value $k(e_1)$ governs the susceptibility. When we differentiate $\chi$ in $\beta$, each bond contributes a covariance as in \eqref{eq:switch}, and summing over the translates of the three positive edge directions we obtain
\setcounter{equation}{9}%
\begin{equation}\label{eq:sus-der}
 \chi'(\beta)=6\chi(\beta)^2 k(e_1).
\end{equation}

Since $k\le1$, we have $\chi'\le6\chi^2$ by \eqref{eq:sus-der}. The susceptibility is infinite at $\beta_c$ by \eqref{eq:orders}, so by integration we have the classical mean-field bound $\chi\ge1/(6t)$.

\section{Screening before the first loss}\label{sec:stability}

Take two regions at a large scale with a gap between them. How much can the spins in one region tell us about the spins in the other? At criticality almost all of this information is contained in finitely many noisy averages of the spins in the gap. Once we know these averages, the two regions are almost independent, and we say that the averages screen them from each other. In this section we show that this remains true at $\beta$ as long as \eqref{eq:stable} holds.

Later we change the couplings of a part of the lattice from $\beta_c$ to $\beta$, so we need the result for all couplings in between. Thus in this section we let $\beta\le J_e\le\beta_c$ for all lattice bonds, and we assume \eqref{eq:stable}. The plus and minus zero-field states then coincide by comparison with the critical plus state. By a window at scale $n$ we mean a region of fixed bounded geometry, rescaled by $n$. It always includes a fixed enlargement that contains the auxiliary shells in the proof, and its lattice diameter is at most $R$. All estimates are uniform under translation.

In the first lemma we show that inside a window the moments of the spins are close to the critical ones. The step field at scale $n$ is the function on $\mathbb R^3$ that equals $b_n\sigma_i$ on the cube $n^{-1}(i+[0,1)^3)$.

\setcounter{theorem}{0}%
\begin{lemma}\label{lem:local-moments}
As $n\to\infty$ and $\delta\to0$, in the window the critical-unit
field $X_n$ converges in joint moments on smooth smears and box
averages to the critical field. Its step-field moment kernels of
every fixed order converge in $L^2$ on the corresponding product
window.
\end{lemma}

The proof is in Appendix~\ref{app:stability}. We now return to the two regions. At criticality we can replace the spins in a layer in the gap by finitely many noisy averages, and lose as little as we like \cite[Lemma 15.8]{Huang}. We need the same statement for all couplings between $\beta$ and $\beta_c$, again with an error that does not depend on the functions of the spins that we test.

We call the layer between the two regions a collar. A reading $Y$ on the collar is a finite list of averages of its spins with independent Gaussian noise, sorted into finitely many bins. With the operator $\mathcal P$ in the lemma we predict a function $f$ of the spins in one region from the reading $Y$, and the lemma says that such a reading carries almost all the information that passes through the layer.

\setcounter{theorem}{5}\setcounter{equation}{7}%
\begin{lemma}\label{lem:collar}
Assume \eqref{eq:stable} and use the full lattice at zero field,
with all $J_e\in[\beta,\beta_c]$ and no pins or deletions.
Fix a compact inner region and the exterior of a bounded open
neighborhood, with a fixed open collar of a separating surface
strictly in the gap. For our purposes spheres, cube boundaries and
their small thickenings suffice. For each $\epsilon>0$ there is
a finite reading $Y$ on the collar, with independent Gaussian
noise, such that the following holds uniformly for
$n\ge n_0(\epsilon)$ and $\delta\le\delta_0(\epsilon)$,
with these thresholds depending also on the fixed geometry.
The observation region and auxiliary shells at scale $n$ must
fit in a window of diameter at most $R$. We have
\begin{equation}\label{eq:collar}
 \left|\langle(f-\mathcal P f)g\rangle_J\right|
 \le\epsilon\langle|f|\rangle_J\langle|g|\rangle_J,\qquad
 \mathcal P f=\mathbb E_J[\mathbb E_J[f\mid Y]\mid\sigma],
\end{equation}
for any two integrable tests on the two regions, in either order.
The readings may be chosen to respect global spin reversal.
Joint probabilities
for finitely many such readings with independent noises converge
to their critical continuum values as in Lemma~\ref{lem:local-moments}.
\end{lemma}

In the proof we follow \cite[\S15]{Huang} in four steps, which are Lemmas~\ref{lem:saturation}--\ref{lem:hermite} in Appendix~\ref{app:stability}. First, we may replace a cube of spins fixed to plus by a cube in a finite magnetic field, with a small error. Second, up to a small multiple of the influence of a larger cube, a covariance with the average spin of the cube then controls the influence of the cube on a distant function. Third, noisy readings in a layer reduce this influence faster than any power of the ratio of the scales. Finally, by a compactness argument in the space of the noise we pass to finitely many readings. In each step we have to show that the constants stay uniform when we weaken the couplings.

\section{The lowest even energy and the lattice bond}\label{sec:even}
We first find the bottom of the nonconstant spin-even spectrum from lists of spins alone. Since $\nu=1/(3-E)$, we also need $E<3$, and we get this bound here. We then follow the states of energy $E$ from one annulus to the next on the lattice, and this tells us how large a bond looks from a distance.
\setcounter{subsection}{0}%
\subsection{The energy seen by a pair}

We write $D$ for the generator of dilations from Section~\ref{sec:results} and $\Pi_\lambda$ for the projection onto its states of energy $\lambda$. As in \cite{Huang} we call $D$ the dilation Hamiltonian and its Hilbert space, taken over the real numbers, the radial space. The constant function $1$ has energy zero. We call it the vacuum vector, and to center a vector means to remove its component along the vacuum. The spectrum is discrete with finite multiplicities by \cite[Theorem 35.4]{Huang}. For this subsection we normalize the continuum spin $\phi$ so that its pair is $|x-y|_2^{-p}$.

\setcounter{theorem}{0}%
\begin{proposition}\label{prop:even-gap}
The first positive spin-even energy $E$ satisfies
\[
 p<E\le \frac{p}{\sqrt{2}}\frac{2-2^{-p}}{1-2^{-p}}<2.71 .
\]
At energy $E$ some reflection-even scalar primary has nonzero pairing
with a pair of spins.
\end{proposition}

A state is primary if the generators of the special conformal maps annihilate it, and scalar if rotations do not change it. Such a state corresponds to a local field of dimension $E$. We use it only through its two-point function \eqref{eq:even-scalar} below.

The proof is in Appendix~\ref{app:even}. We derive the upper bound from the four-point function. We place four spins on a line at the points $0,z,1,\infty$ and divide their correlation by the pairs of the first two and of the last two. The result is a series in powers of a variable $\rho(z)$ with nonnegative coefficients, and the exponents are energies of even states. When we exchange the points $0$ and $1$, we find the logarithmic derivative of the series at $z=1/2$, and from a bound on the size of the fourth cumulant we see that the series is not close to its constant term there. (By switching, the absolute value of this cumulant is at most twice the smallest of the three products of pairs.) If all positive energies in the series were large, then the derivative would be larger than it is, and this bounds the least energy that a single pair of spins can see. We then show that longer lists of spins do not see a lower even energy, so this least energy is $E$. For the strict inequality $E>p$ we take two spins at a small distance $s$. The covariance of their product with a fixed distant pair is of order $s^{E-p}$, and it tends to zero by \cite[Theorem 6.6]{Huang}.

Fix a unit scalar vector $v$ of energy $E$ as in the proposition. For a ball with center $z$ and radius $r$ we move $v$ from the unit sphere to the boundary of this ball by translation and dilation, and we write $v_{z,r}$ for the resulting random variable. It depends only on the field near the sphere, and its second moment is still one. For disjoint closed balls we have
\setcounter{equation}{0}%
\begin{equation}\label{eq:even-scalar}
 \mathbb E[v_{z,r}v_{w,r}]
   = (r/|z-w|_2)^{2E}.
\end{equation}
Indeed, $r^{-E}v_{z,r}$ represents a local field of dimension $E$ (Appendix~\ref{app:even}).

\setcounter{subsection}{1}\setcounter{theorem}{1}%
\subsection{Transport on stable annuli}

We use the full law at criticality or a zero-field law with edge
couplings between $\beta$ and $\beta_c$ under \eqref{eq:stable}.
The smallness required of the stability tolerance may depend on
the precision of each assertion. Write
\[
 \mathcal A_s(z)=\{w\in\mathbb Z^3:
       s\exp(-a)<|w-z|_2<s\exp(a)\}
\]
for a fixed small $a>0$. We use the space of centered spin-even $L^2$ functions of the
spins of this annulus, and we let $T_s$ be the conditional expectation from this
space to the corresponding space on $\mathcal A_{Ls}(z)$.
For a sufficiently large starting radius the intervening
annuli separate the lattice, so by conditional independence the
products of successive maps are the exact predictions between the
end annuli. We suppress $z$ from the notation.

\begin{lemma}\label{lem:even-transfer}
Let $m_E$ be the multiplicity of $E$ in the spin-even space. Fix a
sufficiently large integer $L$, and put $\lambda=L^{-E}$. For each
sufficiently small $\eta>0$ one can choose $a$, a list of $m_E$ even
polynomials in smooth spin averages on the unit annulus, and a starting
radius $s_0$ with the following properties. At each scale $s\ge s_0$
rescale those polynomials in critical units, center and orthonormalize
them in the actual law. Use their span and its orthogonal complement
as the two summands at that scale. Relative to these splittings,
\[
 T_s=\begin{pmatrix} A & B\\ C & D_0\end{pmatrix},\qquad
 \|T_s\|\le(1+\eta)\lambda,\quad
 \|A-\lambda I\|\le\eta\lambda,\quad
 \|B\|+\|C\|\le 4\sqrt{\eta}\lambda,\quad
 \|D_0\|\le\lambda/3 .
\]
These estimates hold at criticality and uniformly under
\eqref{eq:stable} with sufficiently small tolerance and $100Ls\le R$.
The first polynomial can approximate $v$ in the continuum annulus
to any prescribed $L^2$ accuracy.
\end{lemma}

The proof is in Appendix~\ref{app:even}. In the continuum, the prediction from radius $1$ to radius $L$ multiplies an eigenvector of energy $\mu$ by $L^{-\mu}$. On the space of energy $E$ this is $L^{-E}$, and by discreteness of the spectrum it is much smaller on the complement when $L$ is large. By Lemma~\ref{lem:collar} the lattice prediction is close to the continuum one, uniformly over all functions of the spins on the annulus, so it inherits this block form. We can compose many such steps, since successive steps share an annulus and use the same coordinates there. This gives the following decay.

\setcounter{theorem}{2}%
\begin{corollary}\label{cor:even-decay}
Given $\epsilon>0$ and a fixed support radius, let $f$ be any centered
spin-even function of $L^2$ norm at most one in a cube of that
radius. Under \eqref{eq:stable} with sufficiently small tolerance,
its prediction on the exterior of the concentric cube of radius
$s$, for $1\le s\le R$, has $L^2$ norm at most
$C_\epsilon s^{-E+\epsilon}$. At criticality the same holds for all $s$.
\end{corollary}
\begin{proof}
We first predict onto a fixed enclosing annulus of radius at least $s_0$.
Then we use complete steps up to the largest radius on this progression below
$s/200$, and we contract to the exterior. This factorization is justified by
conditional independence. We choose $\eta$ so that $1+\eta\le L^\epsilon$.
Bounded radii are covered by contraction.
\end{proof}

\setcounter{subsection}{2}\setcounter{theorem}{3}%
\subsection{Comparison with a prescribed bond}

For a lattice bond $e=ij$ put $B_e=\sigma_i\sigma_j$.
We record a local comparison in which the size of the box is fixed
before the separation tends to infinity.

\begin{lemma}\label{lem:bond-routing}
In a zero-field nearest-neighbor ferromagnet on the cubic lattice
let the strengths lie in a fixed compact subinterval of $(0,\infty)$.
Fix a lattice cube $Q$ of side at least two sites and a bond $e$
inside it. For $i,j\in Q$ and $a,b$ outside $Q$ one has
\[
 0\le \operatorname{Cov}(\sigma_i\sigma_j,\sigma_a\sigma_b)
 \le C_Q\operatorname{Cov}(B_e,\sigma_a\sigma_b).
\]
The constant is independent of the exterior sites and the exterior
volume, with free boundary conditions.
\end{lemma}

The two far spins in the lemma are arbitrary. In the proof in Appendix~\ref{app:even} we reroute two disjoint paths inside the cube, which changes the weight by a bounded factor. With this lemma we can replace a general even function in a fixed box by a single bond.

\setcounter{theorem}{4}%
\begin{proposition}\label{prop:inner-arm}
For every $\epsilon>0$, under \eqref{eq:stable} with sufficiently
small tolerance, for all sufficiently large $r$ with $100r\le R$
there are $a,b$ at distances comparable to $r$ from the origin such
that
\[
 M_F(0,a;e_1,b)\ge c_\epsilon A_r r^{-E-\epsilon}.
\]
The constants in the distance comparison may depend on $\epsilon$.
\end{proposition}

\setcounter{theorem}{5}%
\begin{proposition}\label{prop:critical-bonds}
Let $e,f$ be two nearest-neighbor bonds with designated endpoints
$z,w$ and $d=|z-w|_2$. At criticality, uniformly in their orientations,
\[
 \operatorname{Cov}_c(B_e,B_f)=d^{-2E+o(1)} .
\]
\end{proposition}

For the upper bound in Proposition~\ref{prop:critical-bonds} we predict each bond on its own annulus of radius comparable to $d$ by Corollary~\ref{cor:even-decay}. For the lower bound we choose functions near the two bonds whose predictions on these annuli are close to positive multiples of the scalar $v$. By \eqref{eq:even-scalar} their covariance is then at least a constant times $d^{-2E-\epsilon}$, and we pass from these functions to the bonds by Lemma~\ref{lem:bond-routing}. Proposition~\ref{prop:inner-arm} follows in the same way from one annulus. The details are in Appendix~\ref{app:even}.

\section{The first loss and lower bounds}\label{sec:lower}

We now bound from below the first distance at which the pair correlation at $\beta$ differs from the critical one by a fixed fraction, and we deduce the lower bounds for $\xi$ and $\chi$.

\setcounter{theorem}{0}%
Fix an accuracy $\epsilon>0$ with $0<E-\epsilon<3$.
Choose $\delta>0$ sufficiently small for Corollary~\ref{cor:even-decay}
and the local lower bound on the pair correlation. Let $N$ be the first integer such that
some $|z|=N$ satisfies $G_c(z)-G(z)\ge\delta A_N$.
It exists by exponential decay and \eqref{eq:orders}, and tends to
infinity as $t\downarrow0$ by free exhaustion and monotonicity.
The stable interval includes $N-1$.

\begin{lemma}\label{lem:first-loss}
For every sufficiently small fixed $\delta$ as above,
$t N^{3-E+\epsilon}\ge c_{\epsilon,\delta}>0$.
Consequently, for every sufficiently small fixed $\alpha>0$ and
every fixed $K$, \eqref{eq:stable} holds through $K t^{-\nu+\alpha}$
at any prescribed fixed positive tolerance for all sufficiently
small $t$.
\end{lemma}

The proof is in Appendix~\ref{app:lower}, and its idea is short. Let $z$ be a site with $|z|=N$ where the loss occurs. When we lower the coupling of a bond $f$, the pair $\langle\sigma_0\sigma_z\rangle$ decreases at the rate $\Cov(B_f,\sigma_0\sigma_z)$. Let $u$ be the distance of $f$ from the nearer one of $0$ and $z$, but at least one. Then by Corollary~\ref{cor:even-decay} and the bound \cite[(14.19)]{Huang} for two separated sets, the rate is at most $CA_N\min(u,N)^{-E+\epsilon}$. When we sum over the bonds up to distance $KN$, with a constant $K$, and integrate over the coupling, we find that the loss from these bonds is at most $C_K\,tN^{3-E+\epsilon}A_N$. If $K$ is large, then the bonds farther away contribute at most $\delta A_N/2$, but the loss at $z$ is at least $\delta A_N$, so $tN^{3-E+\epsilon}$ cannot be small.

The lower bounds for $\chi$ and $\xi$ follow. When we sum the pair correlation over the cube of radius $N/2$, we find $\chi\ge cU_N$. For the correlation length we use that $\log G(ne_1)$ is convex in $n$, by reflection positivity. So its decay rate at infinity is at most the rate that we see up to distance $N$, and hence $\xi^{-1}\le C/N$. By Lemma~\ref{lem:first-loss}, letting $\epsilon$ decrease to zero, we obtain
\setcounter{equation}{1}%
\begin{equation}\label{eq:liminf}
 \liminf_{t\downarrow0}\frac{\log\xi}{\log(1/t)}\ge\nu,\qquad
 \liminf_{t\downarrow0}\frac{\log\chi}{\log(1/t)}\ge\gamma .
\end{equation}

\section{Prediction across a band with a reserved region}\label{sec:projection}

In Section~\ref{sec:bridge} we cut a cluster that connects $i$ to a far site $j$, and we replace it by a cluster that connects $i$ to a random site of a band $E_m$ between them. In this section we bound the weight that we lose. We have to deal with two difficulties: the lattice has holes, since we have already deleted another cluster, and the new cluster has to avoid a tube $T$ that crosses the band, since we need this tube later for another connection. The final statement is Proposition~\ref{prop:protected-cut}.

\setcounter{subsection}{0}%
\subsection{A loss estimate at the boundary}
We first measure the damage that the holes do to the correlations on the band. For a graph $J\subset F$ and a cube $B$ we compare the average pair on $B$ in the two graphs:
\[
 d_J(B)=G(V_B,V_B)-G_J(V_B,V_B).
\]
Here we use the full lattice $F$ at coupling $\beta$ as the reference. Sites that are missing in $J$ contribute zero, and the averages keep their original denominators. We sum these losses over the cubes $B\subset E_m$ of a nested dyadic grid, which includes single sites and may be translated, and we give less weight to small cubes. The resulting number $K_m(J)\ge1$ is close to one if $J$ is close to $F$ on the band. We also need a modified loss $K_m^T(J)$ that does not count cubes inside the tube, since we remove them on purpose. In precise form, choose $0<\nu_0<p_--1$ sufficiently small and $0<\kappa<p_--1-\nu_0$, and set
\setcounter{equation}{0}%
\begin{align}
 K_m(J)&=1+\sum_{\substack{u\le m\\u\ \mathrm{dyadic}}}
       (u/m)^{3+\nu_0}\sum_B d_J(B)/A_m,\label{eq:old-loss}\\
 w_u&=\frac{A_m}{A_u}(m/u)^{1-\kappa},\qquad
 K_m^T(J)=1+\sum_{\substack{u\le m\\u\ \mathrm{dyadic}}}
       (u/m)^3 w_u\sum_{B\not\subset T} d_J(B)/A_m .
 \label{eq:modified-loss}
\end{align}
where the inner sums run over those cubes of the grid that have $u$ sites on each side and lie in $E_m$, so $u=1$ gives the single sites. Throughout this section we assume \eqref{eq:stable} through $8m$ with sufficiently small tolerance, and all subgraphs have couplings bounded by those of $F$.

By \eqref{eq:power} we have $K_m^T(J)\le C K_m(J)$. For fixed $T$ the
modified loss increases on deletion, and even a completely deleted cube
is counted if it is not contained in $T$.

When we erase all vacuum clusters that meet the tube, the modified loss grows only by a constant on average. For this we need that the surface of $T$ is not too large: for $1\le d\le2m$, at most $C_{\mathrm{surf}}m^2d$ sites in the $m$-neighborhood of $E_m$ lie within distance $d$ of the boundary of $T$. A bounded number of thickened segments satisfies this condition (Appendix~\ref{app:projection}).

\setcounter{theorem}{0}\setcounter{equation}{2}%
\begin{lemma}\label{lem:tube-loss}
In two vacua on $J$ let $B_T$ be the union of all components meeting
$T$, including isolated surviving vertices there. Then
\begin{equation}\label{eq:tube-loss}
 \E\big[K_m^T(J-B_T)-K_m^T(J)\big]\le C(C_{\mathrm{surf}}).
\end{equation}
\end{lemma}

\setcounter{subsection}{1}%
\subsection{Positive prediction after deletion}
How well can we predict the spin $\sigma_i$ from the spins on a set $S$, if we use only nonnegative coefficients? The answer is a number $p_S(i)$, and it controls how much the pairs decrease when we delete $S$.
\setcounter{equation}{3}%

For a set $S$ let $p_S(i)$ be the supremum of
$G_J(i,\pi)/\sqrt{G_J(\pi,\pi)}$ over probability measures $\pi$ on
the surviving sites of $S$, and $c_S$ the supremum of
$1/\sqrt{G_J(\pi,\pi)}$ there. Over the empty set we set both suprema to zero. By the positive prediction inequality
\cite[Theorem 4.6]{Huang} we have
\begin{equation}\label{eq:positive-prediction}
 0\le G_J(i,j)-G_{J-S}(i,j)\le 2p_S(i)p_S(j).
\end{equation}
In particular the upper bound applies to $G_J(i,j)$ on a separator.
Also $p_S(i)$ is bounded by the $L^2$ norm of the conditional
mean of $\sigma_i$ given $S$. If $S$ is at distance at least $d$
from $i$, then the square of this norm is at most $C A_d$ by \cite[(9.4)]{Huang},
which is valid on depleted graphs. Thus a further deletion at distance at
least $m$ from the entire band increases $K_m$ by at most a constant,
since each extra pair loss is $O(A_m)$ and $(u/m)^{\nu_0}$ is summable.

In the next lemma we apply this to a layer $S$ in the band. Its main consequence is the band cut \eqref{eq:band-cut}, where we bound a pair across the band by the product of two averages on the band, divided by $A_m$, and the only further price is a power of the loss.

\setcounter{theorem}{1}\setcounter{equation}{4}%
\begin{lemma}\label{lem:band-projection}
Suppose $J$ contains no site of $T$ and put $K=K_m^T(J)$.
For $S$ the layer of uniform integer radius in $[7m/2,4m]$, if
$|i|\le m$ or $|i|\ge8m$, then, with an absolute exponent $a_*\ge1$,
\begin{equation}\label{eq:band-projection}
 \E_S p_S(i)^2\le C K^{a_*} \frac{G_J(i,V_m)^2}{A_m},
 \qquad \E_S c_S^2\le C K/A_m .
\end{equation}
In particular for $|i|\le m$ and $|j|\ge8m$,
\begin{equation}\label{eq:band-cut}
 G_J(i,j)\le C K^{a_*} G_J(i,V_m)G_J(j,V_m)/A_m .
\end{equation}
The cut extends to nonnegative combinations of sites on the respective
sides. All estimates hold with $K_m(J)$ for arbitrary $J\subset F$,
by taking $T$ empty. No boundary regularity of $T$ is needed here.
\end{lemma}

In the proof, which is in Appendix~\ref{app:projection}, we search the random layer $S$ for cubes on which the correlations of $J$ are still comparable to those of $F$, and we show that the other cubes are too few to matter.

\setcounter{subsection}{3}%
\subsection{Changing the endpoint while preserving avoidance}
Section~5.3, on the effect of fixed spins, is in Appendix~\ref{app:projection}. We can now change the endpoint. In the next proposition we start with clusters from $i$ to $j$ that avoid the tube $T$, and we replace the endpoint $j$ by a uniform random site of the band. The new cluster still avoids $T$, and it does not reach a set $P$ far behind the band. Up to a constant, the cost is the factor $G_F(j,V_m)/A_m$.

\setcounter{theorem}{4}\setcounter{equation}{10}%

\begin{proposition}\label{prop:protected-cut}
Fix a graph $H_0\subset F$ and a set $T$ obeying the boundary
condition of Lemma~\ref{lem:tube-loss}. Suppose $i,j$ lie on
opposite sides of $E_m$, one in $Q_m$ and the other outside the
open cube of radius $8m$. For $K_0\ge1$ let
\[
 I=W_{H_0}(i,j)\big[D\cap T=\varnothing,\
                         K_m(H_0-D)\le K_0\big],
\]
where $D$ denotes the marked component. For $L$ sufficiently large
in terms of $K_0,C_{\mathrm{surf}}$, and $m\ge2L$, let $P$ be the exterior of
$Q_{Lm}$ when $i$ is inside, and $Q_{\lfloor m/L\rfloor}$ when $i$
is outside. Then
\begin{equation}\label{eq:protected-cut}
 I\le C(K_0,C_{\mathrm{surf}})\frac{G_F(j,V_m)}{A_m}\,
   W_{H_0}(i,V_m)\big[D\cap(T\cup P)=\varnothing\big].
\end{equation}
The constant is independent of $L,m$ and the locations of the two
marks. The terminal measure on the right keeps the denominator
$|E_m|$.
\end{proposition}

For the proof we expose the vacuum components that meet $T$ first and apply Lemma~\ref{lem:band-projection} in the graph that remains. To keep the new component away from $P$ we use a bound for the effect of fixed spins (Lemmas~\ref{lem:wired-hit} and~\ref{lem:band-truncate} in Appendix~\ref{app:projection}).

\section{Finding a response in a box}\label{sec:coarse}

In this section we find a pair of sites with a large response $k$, not yet a pair of neighbors. We compare $\chi$ with $U_r$ at a sufficiently large stable scale $r$, and we show that, if $\chi$ is much larger than $U_r$, then $k(z)$ cannot be small for all sites $z$ with $|z|\le200r$. In Section~\ref{sec:integration} we apply this at the scale $r^{1-3\eta}$ with a small fixed $\eta>0$, slightly below the scale $r$ of the joining argument. Put
\[
 A=A_r,\quad U=U_r,\quad H=\chi/U,\qquad
 \mathcal B=\sum_z G(z)^2,\qquad \ell_\chi=\log(2+\chi).
\]
We have $H\ge c$ and $\mathcal B\ge cUA$ by stability.

\setcounter{theorem}{0}\setcounter{equation}{0}%
\begin{proposition}\label{prop:coarse}
Assume \eqref{eq:stable} through $1000r$ at sufficiently small fixed
tolerance. Then
\begin{align}
 1 &\le C\ell_\chi^C\frac{\mathcal B}{UA}
                  \left(K_*(r)+\frac{1}{H}\right),\label{eq:coarse}\\
 G(z)&\le C\exp\{-c|z|/(r\max(1,H))\}.\label{eq:c-tail}
\end{align}
\end{proposition}

With the second bound \eqref{eq:c-tail} we turn an upper bound for $\chi$ into an upper bound for the correlation length. To read the first one, we need the size of $\mathcal B$. For $a=(3-2p_-)/(3-p_-)<1/2$ we have
\setcounter{equation}{2}%
\begin{equation}\label{eq:bubble}
 \mathcal B\le C UA H^a .
\end{equation}
To see this, we split the sum at $l=r\max(1,H)^{1/(3-p_-)}$. The inner part is at
most $Cl^3 A_l^2$ by critical domination and \eqref{eq:power}, and
the outer part is at most $C A_l\chi$. In both estimates we use only
upper bounds at $l$, even if $l$ is beyond the stable interval.

By \eqref{eq:coarse} and \eqref{eq:bubble}, if $H$ is larger than a suitable power of $\ell_\chi$, then $k(z)\ge c\,\ell_\chi^{-C}H^{-a}$ for some $z$ with $|z|\le200r$. We prove the first bound of the proposition by cutting along a surface. We sample a cluster $\mathsf C$ of the origin, and we take the surface at distance $20r$ from it. The pair correlation from the origin to a site beyond the surface is at most a constant times $1/A$ times a sum over the cubes of side $r$ that meet the surface. Each term is a correlation in the full lattice times a correlation in the lattice without $\mathsf C$. When we sum over all sites beyond the surface and average over $\mathsf C$, the second factor becomes $\chi$ times an average of $k$. So if $k$ were small on the box, the sum would be too small to give $\chi$. The proof is in Appendix~\ref{app:coarse}.

\section{Regularity of the original arms}\label{sec:regular}

In the joining argument we replace the end of a current component. This is cheap only at scales where the lattice without the other component still looks like the full lattice, and where the relevant correlations do not change too fast from one scale to the next. In this section we prove that, for any pair of components of not too small weight, most scales have these properties. We call the two components arms, or the original arms when we want to distinguish them from the new arms that we obtain from the cuts in Section~\ref{sec:bridge}.

Throughout, $F$ is the full graph at $\beta<\beta_c$, and $E_m$, $V_m$, $d_J(B)$ and $K_m(J)$ are as in Section~\ref{sec:projection}. For a vector $v\in\mathbb Z^3$ we write $K_m(J;v)$ for the loss \eqref{eq:old-loss} computed with the nested dyadic grid translated by $v$, so $K_m(J)=K_m(J;0)$. Constants $C,c$ are absolute unless we indicate their dependence.

\setcounter{subsection}{0}\setcounter{theorem}{0}%
\subsection{Ensembles and the regular event}

Fix $\eta\in(0,1/10)$ and $C_0<\infty$. Let $r$ be large, with all scales up to $1000r$ in the stable window.
Put $\varrho_-=r^{1-5\eta/2}$ and $\varrho_+=r^{1-\eta/2}$.

\begin{definition}\label{def:ensemble}
An \emph{ensemble} is a finite set $\Lambda$ of labels $\lambda=(i_1,j_1;i_2,j_2)$ of sites, each with a choice of which endpoint of each pair is retained, such that for each arm $\alpha\in\{1,2\}$ one endpoint lies in $Q_{\varrho_-}$ and the other outside $Q_{\varrho_+}$, together with the measure
\[
  \mathsf M_\Lambda=\sum_{\lambda\in\Lambda} M_F(i_1,j_1;i_2,j_2)(dC\,dD),\qquad
  M_F(i_1,j_1;i_2,j_2)=\int W_F(i_1,j_1)(dC)\,W_{F-C}(i_2,j_2)(dD),
\]
as in \eqref{eq:arm}. We assume $|\Lambda|\le r^{C_0}$ and $\mathsf M_\Lambda(1)\ge r^{-C_0}$.
For arm $1$ (component $C$) the \emph{arm graph} is $J=F-D$, and for arm $2$ (component $D$) it is $J=F-C$.
We write $e_{\mathrm{in}},e_{\mathrm{out}}$ for the endpoints of an arm in $Q_{\varrho_-}$ and outside $Q_{\varrho_+}$, and
\[
  a_m=G_J(e_{\mathrm{in}},V_m),\qquad b_m=G_J(e_{\mathrm{out}},V_m)
\]
for the two band averages in its arm graph.
\end{definition}

The retained endpoint of an arm is the one that we keep when we cut the arm in Section~\ref{sec:bridge}. The two arms play symmetric roles, since we may expose them in either order.

We look at the scales $s_k=B_0^ks_0$ with $1\le k\le n$, where $B_0$ is a large fixed power of two. Up to a constant factor they fill the range from $r^{1-2\eta}$ to $r^{1-\eta}$, so $n$ is of order $\log r$. Around each $s_k$ we use a fixed finite list of bands $E_{os_k}$, where the offsets $o$ are powers of two from a finite set $\mathcal O$, the offset pattern. Some of them form the subset $\mathcal O_1$ of designated offsets. We fix $B_0$ and $s_0$ in Appendix~\ref{app:regular} and the offsets in Section~\ref{sec:bridge-constants} (Appendix~\ref{app:bridge}).

We call an index $k$ regular if the following five conditions hold at the bands around $s_k$. The first two, (R1) and (R2), say that the holes do little damage on the bands. By (R3) the pairs with an endpoint of the arm do not have large peaks on a band, and by (R4) their averages do not change much from one band to another. The last condition (R5) is the reverse of the band cut \eqref{eq:band-cut}: the two endpoints are connected at least as well as the averages on the band suggest.

\setcounter{theorem}{1}%
\begin{definition}\label{def:regular}
Let $K_0,K_1,R_0<\infty$, $c_2>0$ and an integer $\ell\ge 1$ be given, and put $u_m=2^{-\ell}m$.
An index $k$ is \emph{regular} for a labeled pair $(\lambda,C,D)$ if for both arms, with $J$ the arm graph:
\begin{enumerate}
\item[(R1)] $K_{os_k}(J)\le K_0$ for every designated $o\in\mathcal O_1$;
\item[(R2)] for every $o\in\mathcal O$ and $m=os_k$, $\ K_m(J;v)\le K_1$ for $v\in\{0,u_me_1,u_me_2,u_me_3\}$;
\item[(R3)] for every $o\in\mathcal O$ and $m=os_k$, $\ \sup_{E_m}G_J(e_{\mathrm{in}},\cdot)\le R_0\,a_m$ and $\sup_{E_m}G_J(e_{\mathrm{out}},\cdot)\le R_0\,b_m$;
\item[(R4)] for all $o,o'\in\mathcal O$, $\ a_{os_k}\le R_0\,a_{o's_k}$ and $b_{os_k}\le R_0\,b_{o's_k}$;
\item[(R5)] for every $o\in\mathcal O$ and $m=os_k$, $\ G_J(i,j)\ge c_2\,G_J(i,V_m)\,G_J(j,V_m)/A_m$, where $i,j$ are the two endpoints of the arm.
\end{enumerate}
\end{definition}

\setcounter{theorem}{2}%
Let $\mathbb P_\Lambda$ be the probability on $(k,\lambda,C,D)$ given by the uniform law of $k\in\{1,\dots,n\}$ times $\mathsf M_\Lambda/\mathsf M_\Lambda(1)$.

\begin{proposition}\label{prop:regular}
Let $\eta,C_0$ be given and $0<\theta<1$, $q_1\in\mathbb N$.
There is $K_0=K_0(\eta,C_0,\theta,q_1)$ with the following property.
For every offset pattern with $|\mathcal O_1|\le q_1$ there are $K_1,R_0,\ell$ and $c_2>0$, depending only on $\eta,C_0,\theta$ and the pattern, such that for $r\ge r_2(\eta,C_0,\theta,\mathcal O)$ and every ensemble,
\[
  \mathbb P_\Lambda\big(k \text{ is not regular}\big)\le\theta .
\]
In particular $K_0$ does not depend on the values of the offsets, only on their number.
\end{proposition}

\setcounter{theorem}{4}%
\begin{corollary}\label{cor:common-index}
Let $\Lambda,\Lambda'$ be two ensembles for the same $r$ and offset pattern and suppose $\theta\le\epsilon/40$ for some $0<\epsilon<1$.
Then there is $k\in\{1,\dots,n\}$ such that the normalized $\mathsf M_\Lambda$-mass and the normalized $\mathsf M_{\Lambda'}$-mass of configurations for which $k$ is not regular are both at most $\epsilon$.
\end{corollary}

\begin{proof}
For each ensemble the fraction of indices at which the normalized non-regular mass exceeds $\epsilon$ is at most $\theta/\epsilon\le 1/40$ by Markov's inequality. Two such sets of indices cannot cover $\{1,\dots,n\}$.
\end{proof}

For the proof of Proposition~\ref{prop:regular} we use an exponential moment of the loss from \cite[\S12]{Huang}, which holds for many bands at once. With it we bound the sum of the losses $K_{os_k}(J)$ over all indices $k$ by a constant times the number of indices, outside an event of negligible weight, and this gives (R1) and (R2) for most $k$. With the band cut \eqref{eq:band-cut} we then bound the total variation of $\log a_m$ and $\log b_m$ over the scales, and (R3) and (R4) hold where the variation is small. For the lower bound (R5) we need one more idea. Inside the band we connect a region where the correlation with one endpoint is large to a region where the correlation with the other endpoint is large, by a chain of small cubes that avoids the cubes with a large loss. The details are in Appendix~\ref{app:regular}, with Lemmas~\ref{lem:reg-K}--\ref{lem:reverse}.

\section{Joining the inner and outer pairs}\label{sec:bridge}

We now come to the main step. We have an inner pair of disjoint arms at scale $r$ and an outer family of pairs of disjoint arms. We cut each pair in two successive steps and join the four loose ends by two disjoint tubes. The stability tolerance is always below the thresholds of Lemmas~\ref{lem:band-projection} and~\ref{lem:local-row}, and constants are uniform below these thresholds.

\setcounter{subsection}{0}\setcounter{theorem}{0}\setcounter{equation}{0}%
\subsection{Statement}

\begin{proposition}\label{prop:bridge}
Let $\eta\in(0,1/10)$ and $C_0<\infty$ be fixed. There are $c>0$ and $r_0$ such that the following holds for all $r\ge r_0$ for which all scales through $1000r$ are in the stable window.
Let $x=0$, $y=e_1$, let $a,b$ be sites with $r/C_0\le|a|,|b|\le C_0r$, let $y'\in Q_{200r^{1-3\eta}}$, and let $\Lambda_O$ be a set of pairs $(a',b')$ with $r\le |a'|,|b'|\le r^{C_0}$ and $|\Lambda_O|\le r^{C_0}$. Put
\[
  I=M_F(x,a;y,b),\qquad O=\sum_{(a',b')\in\Lambda_O}M_F(0,a';y',b'),
\]
and suppose $I,O\ge r^{-C_0}$. Then
\begin{equation}\label{eq:bridge-final}
  \sum_{(a',b')\in\Lambda_O}M_F(x,a';y,b')\ \ge\ c\,\frac{I\,O}{A_r^{2}} .
\end{equation}
\end{proposition}

We keep the bond $\{x,y\}$ of the inner pair and the far sites $a',b'$ of the outer pairs. We discard $a,b$ and the starting sites $0,y'$ of the outer pairs.

\begin{figure}[t]
\centering
\pgfmathsetseed{11}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 arm/.style={line width=1.2pt,decorate,decoration={random steps,segment length=2.3mm,amplitude=0.75mm},rounded corners=0.5mm},
 site/.style={circle,inner sep=0pt,minimum size=4.2pt}]
\newcommand{\bands}{%
 \foreach \xx in {3.1,4.7,7.3,8.9} {\fill[grayopen!75] (\xx-0.28,-0.05) rectangle (\xx+0.28,2.95);}
 \draw[ink] (0,-0.05) -- (14.1,-0.05);
 \foreach \xx/\scalename in {3.1/$s$,4.7/$Ls$,7.3/{$Bs/L$},8.9/$Bs$,10.9/$r$} {\draw[ink] (\xx,-0.05) -- (\xx,-0.13) node[anchor=base,yshift=-9pt] {\scalename};}
}
\begin{scope}[yshift=4.35cm]
\bands
\node[anchor=south west,inner sep=2pt] at (0,2.98) {\textbf{(a)} The two weights before the cuts};
\draw[arm,blueaccent] (0.45,2.7) -- (10.9,2.7);
\draw[arm,amberaccent] (0.45,2.0) -- (10.9,2.0);
\draw[arm,blueaccent!60] (0.45,1.1) -- (13.5,1.1);
\draw[arm,amberaccent!65] (1.9,0.4) -- (13.5,0.4);
\foreach \xx/\yy/\cc in {0.45/2.7/blueaccent,10.9/2.7/blueaccent,0.45/2.0/amberaccent,10.9/2.0/amberaccent,0.45/1.1/blueaccent,13.5/1.1/blueaccent,1.9/0.4/amberaccent,13.5/0.4/amberaccent} {\node[site,fill=\cc] at (\xx,\yy) {};}
\node[left] at (0.4,2.7) {$0$}; \node[left] at (0.4,2.0) {$e_1$};
\node[right] at (10.95,2.7) {$a$}; \node[right] at (10.95,2.0) {$b$};
\node[left] at (0.4,1.1) {$0$}; \node[left] at (1.85,0.4) {$y'$};
\node[right] at (13.55,1.1) {$a'$}; \node[right] at (13.55,0.4) {$b'$};
\node at (6.0,2.35) {inner pair, weight $I$};
\node[above,inner sep=2pt] at (1.75,2.72) {$C$}; \node[below,inner sep=2pt] at (1.75,1.95) {$D$};
\node at (6.0,0.75) {outer pair, weight $O$};
\end{scope}
\begin{scope}[yshift=0cm]
\bands
\node[anchor=south west,inner sep=2pt] at (0,2.98) {\textbf{(b)} After the cuts, with the two tubes};
\fill[bluefill] (3.1,1.98) rectangle (8.9,2.42);
\draw[blueaccent,line width=0.7pt] (3.1,1.98) rectangle (8.9,2.42);
\fill[amberfill] (4.7,0.63) rectangle (7.3,1.07);
\draw[amberaccent,line width=0.7pt] (4.7,0.63) rectangle (7.3,1.07);
\draw[arm,blueaccent] (0.45,2.2) -- (3.1,2.2);
\draw[arm,blueaccent!60] (8.9,2.2) -- (13.5,2.2);
\draw[arm,amberaccent] (0.45,0.85) -- (4.7,0.85);
\draw[arm,amberaccent!65] (7.3,0.85) -- (13.5,0.85);
\foreach \xx/\yy/\cc in {0.45/2.2/blueaccent,3.1/2.2/blueaccent,8.9/2.2/blueaccent,13.5/2.2/blueaccent,0.45/0.85/amberaccent,4.7/0.85/amberaccent,7.3/0.85/amberaccent,13.5/0.85/amberaccent} {\node[site,fill=\cc] at (\xx,\yy) {};}
\node[left] at (0.4,2.2) {$0$}; \node[left] at (0.4,0.85) {$e_1$};
\node[right] at (13.55,2.2) {$a'$}; \node[right] at (13.55,0.85) {$b'$};
\node at (6.0,2.2) {tube $\mathbb X$}; \node at (6.0,0.85) {tube $\mathbb Y$};
\node[above] at (1.75,2.35) {$C_1$}; \node[above] at (11.4,2.35) {$C_2$};
\node[above] at (2.1,1.0) {$D_1$}; \node[above] at (10.6,1.0) {$D_2$};
\node[above,inner sep=2pt] at (3.1,2.45) {$u$}; \node[above,inner sep=2pt] at (8.9,2.45) {$u'$};
\node[above,inner sep=2pt] at (4.7,1.1) {$v$}; \node[above,inner sep=2pt] at (7.3,1.1) {$v'$};
\node[anchor=north,inner sep=1pt] at (7.0,-0.52) {distance from the origin (logarithmic scale)};
\end{scope}
\end{tikzpicture}
\caption{The proof of Proposition~\ref{prop:bridge}. The horizontal axis shows the distance from the origin on a logarithmic scale (schematic), and $L$ and $B$ are large constants. The gray strips are the bands $E_s$, $E_{Ls}$, $E_{Bs/L}$ and $E_{Bs}$. \textbf{(a)}~The two weights that we can bound from below. The inner pair, with the arms $C$ and $D$, starts at the bond $\{0,e_1\}$. The outer pair (pale) starts at $0$ and a site $y'$ and ends at far sites $a',b'$. \textbf{(b)}~We cut the arms at the scales $s\ll Ls\ll Bs/L\ll Bs$ and join their tips by two disjoint tubes. The arms $D_1$ and $D_2$ avoid the tube $\mathbb X$, and the arms $C_1$ and $C_2$ avoid the tube $\mathbb Y$.}
\label{fig:joining}
\end{figure}

\lead{The two cuts.} We fix large powers of two $M_1$, $L$, $M_2$ and $B$, each chosen after the previous ones, and then a small tube radius $\rho$. By Section~\ref{sec:regular} we can choose a scale $s$ between $r^{1-2\eta}$ and $r^{1-\eta}$, up to constant factors, that is regular for most of the mass of both pairs. Consider the inner pair, with the arm $C$ from $x=0$ to $a$ and the arm $D$ from $y=e_1$ to $b$. In the first cut we replace $C$ by an arm $C_1$ from $x$ to a random tip $u$ in the band $E_s$. This arm stays inside $Q_{M_1s}$. At the same time we ask that $D$ avoids the tube $T(u)$ of radius $\rho s$ around the radial segment from $u$ outward. By (R1)--(R5) this event keeps a fixed fraction of the mass. In the second cut we replace $D$ by an arm $D_1$ from $y$ to a random tip $v$ in the band $E_{Ls}$. The new arm stays inside $Q_{M_2Ls}$ and still avoids $T(u)$, by Proposition~\ref{prop:protected-cut}. The outer pair is treated in the same way from the outside. This gives an arm $C_2$ from $a'$ to a tip $u'$ in $E_{Bs}$ and an arm $D_2$ from $b'$ to a tip $v'$ in $E_{Bs/L}$, and $D_2$ avoids the tube $T(u')$ around the radial segment from $u'$ inward. On the inner side the discarded end is at distance about $r$, where a pair has size $A_r$. The new tip is at distance about $s$, where a pair has the larger size $A_s$, so each cut gains at least a factor of order $A_s/A_r$. On the outer side the discarded end is near the origin, and the new tip is at a distance of order $s$ from it, so each cut loses at most a constant factor. If $N_2^{\mathrm{in}}$ and $N_2^{\mathrm{out}}$ are the masses after both cuts, then by Corollary~\ref{cor:bridge-cuts}
\[
  N_2^{\mathrm{in}}\ge c\,I\,\frac{A_s^2}{A_r^2},\qquad N_2^{\mathrm{out}}\ge c\,O .
\]

\lead{The two tubes.} We join $u$ to $u'$ by a tube $\mathbb X$ and $v$ to $v'$ by a tube $\mathbb Y$ at a positive distance from $\mathbb X$, both of radius comparable to $s$ (Lemma~\ref{lem:bridge-geometry}). Near its two ends $\mathbb X$ runs inside the tubes $T(u)$ and $T(u')$, so the arms $D_1$ and $D_2$ do not meet it. The arms $C_1$ and $C_2$ do not meet $\mathbb Y$, since they are confined to other scales. By Lemma~\ref{lem:bridge-tube}, the correlation through a tube in which no bond has been removed is at least $c/A_s$ times the product of the correlations with its two ends. Hence each of the two connections contributes a factor of at least $c/A_s$. To keep the connections disjoint, we first erase the vacuum components that meet $\mathbb Y$. With probability at least $1/2$ none of them meets $\mathbb X$ (Lemma~\ref{lem:bridge-two}). The inner and outer arms are far apart, so their joint weight is comparable to the product of their weights (Lemma~\ref{lem:bridge-vacant}). Together we have
\[
 \sum_{(a',b')\in\Lambda_O}M_F(x,a';y,b')\ \ge\ \frac{c}{A_s^2}\,N_2^{\mathrm{in}}N_2^{\mathrm{out}}\ \ge\ c'\,\frac{IO}{A_r^2} .
\]
The scale $s$ cancels, and we are left with \eqref{eq:bridge-final}. The order in which we choose the constants matters: the ratios $M_1,L,M_2,B$ come after the bound $K_0$ in (R1), and $\rho$ comes after the constants in (R2)--(R5). Appendix~\ref{app:bridge} contains the complete proof.

\section{From the joining estimate to the thermal laws}\label{sec:integration}

We now combine the estimates and prove the upper bounds. Let us first do this without the small losses, that is, we suppose for the moment that $A_r=r^{-p}$ and that all factors $r^{o(1)}$ are equal to one. We take $r=t^{-\nu}$ and $H=\chi/U_r$. Then the inner weight in Proposition~\ref{prop:inner-arm} is $I=A_rr^{-E}$, and by Proposition~\ref{prop:coarse} the outer weight is $O=\chi^2H^{-a}$ with some $a<1/2$. We join the two pairs by Proposition~\ref{prop:bridge} and find
\[
 k(e_1)\ \ge\ \frac{IO}{\chi^2A_r^2}=r^{p-E}H^{-a}
\]
up to constants. Since $\chi'=6\chi^2k(e_1)$ and $U_r=r^{3-p}$, this gives
\[
 H'\ \ge\ U_r\,r^{p-E}H^{2-a}=r^{3-E}H^{2-a}=t^{-1}H^{2-a} .
\]
Here $r$ stays fixed while the coupling runs from $\beta$ to $\beta+t/2$. Since $2-a>1$, a large value of $H$ at $\beta$ would make $H$ infinite before the end of this interval, which is impossible below $\beta_c$. So $H$ is bounded, and this means that $\chi\le Ct^{-\gamma}$.

In the actual proof we follow the same lines, and we have to control the small losses. We first bound $\chi$ by some power of $1/t$, then we bound $k(e_1)$ from below, and finally we fix a scale slightly below $t^{-\nu}$ and integrate.

Recall that $p=2\Delta$. Write
\[
 d=3-p,\qquad b_0=3-2p,\qquad a_0=b_0/d<1/2 .
\]
We begin with a coarse upper bound on $\chi$, which controls the number
\setcounter{subsection}{0}\setcounter{equation}{0}%
of possible endpoints. Take a fixed sufficiently large $r$ in
\eqref{eq:coarse}, valid for all $\beta$ sufficiently close to
$\beta_c$. By the square-root triangle inequality and cubic symmetry
we have $K_*(r)\le C_r k(e_1)$, and by \eqref{eq:bubble} we have
$\mathcal B\le C_r\chi^a$. Since $\chi\to\infty$ by
\eqref{eq:liminf}, the term with $1/H$ tends to zero even with the
logarithms. By \eqref{eq:sus-der},
\[
 \chi' \ge c_r\chi^{2-a}/\log(2+\chi)^C .
\]
We integrate this with any fixed small loss in the power, so that the exponent
of $\chi$ stays greater than one, and we obtain $\chi\le t^{-C'}$ for some
finite $C'$.

\subsection{A lower bound on the nearest-neighbor response}

Fix $c_*>0$, $C_*<\infty$ and a sufficiently small $\eta>0$.
Suppose that $r$ is large, that the model is stable through $1000r$
at the fixed tolerance required below, and that
\[
 H=\chi/U_r\ge r^{c_*},\qquad \chi\le r^{C_*}.
\]
We use the scale $r_0=\lfloor r^{1-3\eta}\rfloor$, and we will apply the
joining estimate of Section~\ref{sec:bridge} with intermediate radii
between $r^{1-2\eta}$ and $r^{1-\eta}$ up to fixed factors.

For the inner ensemble we use the fixed marks $0,e_1$ as the retained
endpoints. We choose $a,b$ as in Proposition~\ref{prop:inner-arm},
so that $|a|,|b|\asymp_\eta r$ and the mass is
\begin{equation}\label{eq:inmass}
 I=M_F(0,a;e_1,b)\ge c_\eta A_r r^{-E-\eta}.
\end{equation}
The permissible stability tolerance can be taken sufficiently small
after $\eta$ is fixed.

For the outer ensemble we take $x'=0$ and a site $y'$ with $|y'|\le200r_0$ at which $k$ is largest. By Proposition~\ref{prop:coarse} at the scale $r_0$ this value is not small. We keep the endpoints $a',b'$ with $r\le|a'|,|b'|\le2\chi^4$. The others contribute little, and in Appendix~\ref{app:integration} we show that
\setcounter{equation}{1}%
\begin{equation}\label{eq:outmass}
 O=\sum_{a',b'}M_F(x',a';y',b')
 \ge c'_\eta\chi^2 r^{-3\eta b_0-\eta} H^{-a_0-\eta}.
\end{equation}

\setcounter{subsection}{1}\setcounter{equation}{2}%
Thus both ensembles meet Definition~\ref{def:ensemble} with a fixed
polynomial bound on the number of labels and a fixed inverse
polynomial lower bound on total mass. In particular
$200r_0\le r^{1-5\eta/2}$ for large $r$. By Proposition~\ref{prop:bridge}, with the
same summation marks retained, we have
\[
 \chi^2 k(e_1)\ \ge\
 \sum_{a',b'} M_F(0,a';e_1,b')
 \ \ge\ c\, I O / A_r^2 .
\]
Using \eqref{eq:inmass}, \eqref{eq:outmass} and
$A_r=r^{-p+o(1)}$, we conclude that
\begin{equation}\label{eq:fullresponse}
 k(e_1)\ge c_\eta r^{p-E-(3+3b_0)\eta}H^{-a_0-\eta}.
\end{equation}
The constants may also depend on $c_*,C_*$. This is a lower
bound for a response summed over actual terminal sites, and we do not
claim a lower bound for a prescribed remote pair.

\subsection{A fixed scale while varying the temperature}

For $\alpha>0$ small put $r=\lfloor t^{-\nu+\alpha}\rfloor$.
By Lemma~\ref{lem:first-loss} the required stable window is available
at all $\beta'\in[\beta,\beta+t/2]$. On this interval we have $\chi(\beta')\le r^{C_*}$ by the preliminary
polynomial estimate, for a fixed
$C_*$ whenever $\alpha<\nu/2$ and $t$ is small.

Suppose along a sequence that $H(\beta)=\chi(\beta)/U_r\ge r^{c_*}$.
By Griffiths' inequality this lower bound persists on the whole interval.
We apply \eqref{eq:fullresponse} there, with all critical units frozen, that is, $A_r$ and $U_r$ stay fixed while the coupling varies.
By \eqref{eq:sus-der} we have
\[
 H' \ge c_\eta U_r r^{p-E-(3+3b_0)\eta}H^{2-a_0-\eta}.
\]
We integrate and use $U_r=r^{3-p+o(1)}$ to obtain
\[
 t r^{3-E-(3+3b_0)\eta+o(1)}
 \le C_\eta H(\beta)^{-1+a_0+\eta}.
\]
Since $3-E=1/\nu$, the left side is
$r^{-\alpha/(\nu(\nu-\alpha))-(3+3b_0)\eta+o(1)}$.
We first choose $\eta$ and then $\alpha$ so that the total loss is less
than $c_*(1-a_0-\eta)$. This contradicts the assumed sequence.
Thus for every $c_*>0$ and all sufficiently small fixed $\alpha>0$
depending on $c_*$, $H<r^{c_*}$ for small $t$.
By \eqref{eq:c-tail}, $\xi\le C r^{1+c_*}$, and
$\chi\le r^{3-p+c_*+o(1)}$. When we let $c_*$ decrease to zero and
use \eqref{eq:liminf}, we obtain the exponents of $\xi$ and $\chi$.

For $\xi_2$ the numerator is at least $c r^{5} A_r$ by the stable
lower bound on a shell at $r$. For every $\epsilon>0$ the contribution
beyond $t^{-\nu-\epsilon}$ is smaller than every power of $t$
by \eqref{eq:c-tail} with $c_*$ sufficiently small. The rest
is at most $C t^{-(5-p)(\nu+\epsilon)+o(1)}$ by critical domination.
We let $\alpha,\epsilon$ decrease to zero and divide by $6\chi$, and this
proves the second-moment assertion.

\section{Magnetic responses and joint approaches}\label{sec:consequences}

It remains to treat the magnetic field. We bound the derivatives of the pressure from above by summing spin cumulants. For the fourth derivative the matching lower bound comes from the critical theory, whose fourth cumulant is strictly negative, and for the higher derivatives it comes from the theorem of Lee and Yang. At the end we compare the magnetization along $h=t^q$ with the one that a field produces when it acts only in a finite cube.

\setcounter{subsection}{0}
\subsection{Infinite-volume derivatives}

Fix $\beta<\beta_c$ and let $P_\Lambda=|\Lambda|^{-1}\log Z_\Lambda$ in a free cube $\Lambda$. In Appendix~\ref{app:consequences} we show that $P=\lim P_\Lambda$ exists and that the field derivatives of $P_\Lambda$ converge to those of $P$. Let $u_j(z_1,\ldots,z_j)$ be the joint cumulant of the spins at $z_1,\ldots,z_j$, where we allow repetitions. At every real field, in a free box or in the limit, we have
\setcounter{equation}{0}%
\begin{equation}\label{eq:cluster}
 |u_j(z_1,\ldots,z_j)|\le C_j
 \max_{\substack{i\in I\\ k\notin I}} G(z_i-z_k)
\end{equation}
for every split of the labels into two nonempty groups $I$ and $I^c$ with disjoint sites, and
\setcounter{equation}{1}%
\begin{equation}\label{eq:sum-rule}
 \partial_h^j P(\beta,h)=\sum_{z_2,\ldots,z_j}
      u_j(0,z_2,\ldots,z_j),\qquad j\ge2.
\end{equation}

\setcounter{subsection}{1}%
\subsection{The fourth derivative and all higher orders}

At zero field put $D_{2j}=\partial_h^{2j}P(\beta,0)$.
For any fixed $\epsilon>0$ the part of \eqref{eq:sum-rule} beyond
diameter $l=\lceil t^{-\nu-\epsilon}\rceil$ is negligible to every
power of $t$ by \eqref{eq:cluster} and \eqref{eq:c-tail} with a
sufficiently small loss. For diameter at most $l$, we bound each product of
moments in the cumulant formula by Wick sums with
kernel $G_c$, that is, by sums over all pairings of products of pairs \cite[(2.13)]{Huang}. The pair that contains the origin costs at most $U_l$
on summation, and every other pair costs at most $C l^3 U_{2l}$.
For each fixed $j$ we let $\epsilon$ decrease to zero, and we find
\[
 |D_{2j}|\le t^{-\nu(2j y_h-3)+o(1)} .
\]

For the lower bound at order four use nonpositivity of each
fourth cumulant by switching. Take a fixed nonzero nonnegative
smooth compact test $f$ and $r=\lfloor t^{-\nu+\alpha}\rfloor$.
By Lemmas~\ref{lem:first-loss} and~\ref{lem:local-moments}, the
fourth cumulant of $X_r(f)$ tends to the strictly negative critical
value in \cite[Theorem 1.1]{Huang}. Here stability holds eventually
at each prescribed tolerance. Undoing the normalization and bounding
the sum in the first point by the volume of the support gives
\[
 -D_4\ge c\,s_r^4/r^3 \asymp r^9 A_r^2 .
\]
Let $\alpha$ decrease to zero. This proves \eqref{eq:responses}
at $j=2$, while $D_2=\chi$ supplies $j=1$.

For the higher orders we use the theorem of Lee and Yang \cite{LeeYang52} in a finite volume. In the variable $z=e^{-2h}$, and up to the factor $e^{nh}$ with $n=|\Lambda|$, the partition function is a polynomial of degree $n$ whose roots all have modulus one. For completeness we give the short proof by Asano's contraction \cite{Asano70} in Appendix~\ref{app:consequences}. We write the roots as $e^{-2i\theta_l}$ and put $x_l=\sin^2\theta_l$. Then
\[
 P_\Lambda(\beta,h)-P_\Lambda(\beta,0)=\frac1{2n}\sum_{l=1}^n\log(1+\sinh^2h/x_l).
\]
So the even derivatives at $h=0$ are linear combinations of the moments $n^{-1}\sum_lx_l^{-j}$. Let $a_j$ be the limits of these moments in infinite volume. Then $a_1=\chi$ and $D_4=4a_1-6a_2$, and in $D_{2j}$ the coefficient of $a_j$ is $(-1)^{j-1}(2j)!/(2j)$. The moments of a positive measure are log convex, and therefore
\[
 a_j\ge a_1(a_2/a_1)^{j-1}.
\]
By the results for the orders two and four we have $a_2/a_1=t^{-2\nu y_h+o(1)}$. So this lower bound has the power that we want, and the term with $a_j$ dominates in $D_{2j}$. Together with the upper bounds on $D_{2j}$ this proves \eqref{eq:responses}. The details are in Appendix~\ref{app:consequences}.

\setcounter{subsection}{2}%
\subsection{Positive fields on a power scale}

For the upper bound on the magnetization we impose the field in two steps. The field outside a cube $Q_l$ contributes at most a constant times $\sqrt{A_l}=l^{-\Delta+o(1)}$, and the field inside contributes at most $hU_l=h\,l^{3-2\Delta+o(1)}$. Up to small losses the two bounds agree at $l=h^{-1/y_h}$. For the lower bound we keep only the field inside $Q_l$.

At $h>0$, \cite[Corollary 1.3]{DSS} gives $m\le h\chi$ by
integration. Also, first imposing the field only outside $Q_l$
gives a mean of $\sigma_0$ of at most $C\sqrt{A_l}$ by \cite[Theorem 14.4]{Huang}
and critical comparison. Turning on the inside field costs at
most $h U_l$ by the same covariance comparison. Taking
$l=\lfloor h^{-1/y_h}\rfloor$ gives
$m\le h^{\Delta/y_h+o(1)}$ as $h\downarrow0$, uniformly for
$\beta\le\beta_c$.

For the lower bound retain just the field in $Q_l$, which decreases
the mean by association. With $S_l=\sum_{z\in Q_l}\sigma_z$,
at zero field the numerator and the denominator of the resulting mean $\langle\sigma_0e^{hS_l}\rangle_\beta/\langle e^{hS_l}\rangle_\beta$ satisfy
\[
 \langle\sigma_0 e^{hS_l}\rangle_\beta
   \ge h\sum_{z\in Q_l}G(z),
 \qquad
 \langle e^{hS_l}\rangle_\beta
   \le \exp(C h^2 l^3 U_l).
\]
These follow from positivity of spin moments and Wick domination.
For $h=t^{q+o(1)}$ take $l=\lfloor t^{-b}\rfloor$ with
$0<b<\min(\nu,q/y_h)$. The denominator tends to one and
the numerator is at least $c h U_l$ by stability. When we increase
$b$ to the endpoint, we find the claimed magnetization exponent,
since $1-(3-2\Delta)/y_h=\Delta/y_h$.
Finally, by monotonicity the pressure increment lies between $(h/2)m(\beta,h/2)$
and $h m(\beta,h)$. This proves \eqref{eq:paths}
and completes the proof of Theorem~\ref{thm:thermal}.

\section{Discussion}\label{sec:discussion}

In our proof we start at the critical point and move into the disordered phase. The main thermal information that we use is that a bond, seen from distance $r$, has size $r^{-E+o(1)}$. This is why the single even dimension $E$ determines the correlation length, and why the magnetic exponents follow from $E$ and $\Delta$ alone.

After the first version of this paper, these results were extended in several directions. The spontaneous magnetization vanishes with exponent $\Delta/(3-E)$ as the temperature rises to its critical value \cite{GoelOrdered}. The truncated correlation length and the susceptibility have the same exponents on both sides of the transition, and the exponents of the specific heat and of the surface tension are determined as well \cite{GoelMatch}. In units of the second-moment length and the susceptibility, the spin field has a unique massive scaling limit as the temperature decreases to its critical value at zero field \cite{GoelMassive}.

All exponents in this paper are logarithmic, so we do not exclude slowly varying corrections to the power laws. In two dimensions the exact solution shows that the leading behavior of $\xi$ and $\chi$ is a pure power \cite{WMTB76}. In four dimensions a logarithmic correction to the susceptibility is expected, and an upper bound of this kind is known \cite{AizenmanGraham83}. A logarithm in $\xi$ and $\chi$ can be expected when the critical theory has an even scalar whose dimension equals that of the space. In three dimensions, numerical work puts the second even scalar at dimension about $3.83$ \cite{SimmonsDuffin17}, so we expect no logarithm.

\setcounter{theorem}{0}
\begin{conjecture}
The limits of $t^{\nu}\xi(\beta)$ and $t^{\gamma}\chi(\beta)$ as $t\downarrow0$ exist, and they are finite and positive.
\end{conjecture}

In our proof of the laws for $\xi$ and $\chi$ we lose factors $t^{o(1)}$ in four places. At criticality we only use $A_r=r^{-p+o(1)}$ in \eqref{eq:orders}. In each step of the transport in Section~\ref{sec:even} we lose a small factor. In the estimate \eqref{eq:coarse} we lose a power of $\log(2+\chi)$, and in Section~\ref{sec:integration} we join the clusters at a scale that is smaller than $r$ by a small power. In \cite{GoelMassive} the last two losses are reduced to constant factors. To prove the conjecture along these lines, we would also need to control the first two losses over all scales.

The second conjecture concerns the lattice. The construction in \cite{Huang} and our reflection argument in Lemma~\ref{lem:local-row} use the symmetry of the cubic lattice with equal couplings in all directions. In his list of fifteen problems in mathematical physics, Simon asked for a proof that the critical exponents of the three-dimensional Ising model do not depend on the ratios of the coupling strengths in the three directions \cite[Problem~8B]{Simon84}.

\begin{conjecture}\label{conj:ratios}
Theorem~\ref{thm:thermal} holds, with the same $\Delta$ and $E$, for the nearest-neighbor ferromagnet on $\mathbb Z^3$ whose three coupling strengths in the coordinate directions have arbitrary fixed positive ratios.
\end{conjecture}

The last problem concerns the critical theory itself. By \cite{GoelMatch} the specific heat has the exponent $\max\{2-3\nu,0\}$ above the critical temperature, and this is positive exactly when $E<3/2$. The numerical value $E\approx1.4126$ satisfies this condition, but there is no proof. The upper bound in Proposition~\ref{prop:even-gap} is larger than $2$ for every $p>1$. The bound $E\le3-2\Delta$ from \cite{GoelMatch} is sharper, but it is also larger than $3/2$, since $2\Delta<3/2$ by Theorem~\ref{thm:thermal}.

\begin{openquestion}
Is $E<3/2$ for the critical Ising model on $\mathbb Z^3$? Equivalently, does the specific heat diverge with a positive exponent?
\end{openquestion}

\appendix

\section{Currents and the order of exposure}\label{app:currents}
\numberedas{1}

This appendix completes Section~\ref{sec:currents}. We first list the estimates that we take from earlier work.

\begin{table}[!ht]
\centering\small
\caption{Inputs from earlier work. The numbers in the second column refer to version~1 of \cite{Huang} unless another source is named. In the third column a section includes the appendix that completes it.}
\label{tab:inputs}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.40\textwidth}>{\raggedright\arraybackslash}p{0.37\textwidth}>{\raggedright\arraybackslash}p{0.17\textwidth}@{}}
\toprule
Input & Source & Used in\\
\midrule
Critical limit, conformal covariance, negative fourth cumulant, factorization of a close pair & Theorems 1.1, 1.2, 4.1 and 6.6, \S3.4 & Sections \ref{sec:results}, \ref{sec:stability}, \ref{sec:even}, \ref{sec:consequences}\\
Power bounds, square sum and normalization of the critical pair correlation & Lemma 3.1, (4.20), (7.6), (7.12) & \eqref{eq:power}, \eqref{eq:orders}\\
Switching identities, association, Wick domination and other inequalities for lists of spins & \S\S2.1--2.3, Lemma 9.1, (5.9), (11.14), (44.1) & throughout\\
Positive prediction and its size & Theorem 4.6, (4.13), (4.18), (9.4) & Sections \ref{sec:lower}, \ref{sec:projection}, \ref{sec:bridge}\\
Excursions of current components & (7.2), \S7.1.3, Corollary 7.2 & \S\ref{sec:currents}, Lemma \ref{lem:tube-loss}\\
Reflection inside a cube, layers with holes & Lemma 10.1, \S11.2 & Lemmas \ref{lem:band-projection}, \ref{lem:local-row}\\
Exponential moments of a loss & Lemma 12.1, (12.2), (12.12) & Sections \ref{sec:coarse}, \ref{sec:regular}\\
Conditional spin means and dependence across a gap & Theorems 14.4 and 14.5, Lemma 14.6, Corollary 14.7 & Sections \ref{sec:stability}, \ref{sec:lower}--\ref{sec:coarse}, \ref{sec:bridge}, \ref{sec:consequences}\\
Saturation, screening, finite readings, Markov property & Theorems 15.2, 15.3 and 15.6, Lemmas 15.4, 15.5 and 15.8, (15.1), (15.13) & Sections \ref{sec:stability}, \ref{sec:even}\\
Radial spectrum and local fields & \S\S35.1, 35.4 and 36.1.1, Lemma 35.3, Theorems 35.4, 36.1 and 36.6 & Section \ref{sec:even}\\
\midrule
Uniqueness of the zero-field state & \cite[Corollary 1.5, Proposition B.1]{ADS} & throughout\\
Exponential decay above the critical temperature & \cite[Theorem 2.1]{DCT} & throughout\\
Correlation inequality with signed fields & \cite[Theorem 1.1, Corollary 1.3]{DSS} & throughout\\
\bottomrule
\end{tabular}
\end{table}

We use the Griffiths inequalities and monotonicity in boundary
spins as in \cite[\S2.1.2]{Huang}. For FKG association and the
Fortuin--Kasteleyn representation with Edwards--Sokal coloring
see the proof of \cite[Lemma 9.1]{Huang}.
We use the switching identities in \cite[\S2.1]{Huang}.

\lead{The order of exposure.} We now describe the joint weight of several clusters. With more than two clusters the convention after \eqref{eq:arm}
\setcounter{equation}{6}%
applies successively. In fact, if $T_{ia}(C)$ is the sum of internal
two-current weights with those marks and connected union on $C$,
the joint weight for disjoint prescribed sets $C_\ell$ is
\begin{equation}\label{eq:measure}
 \prod_\ell T_{i_\ell a_\ell}(C_\ell)
 \left(\frac{Z_{J-\bigcup_\ell C_\ell}}{Z_J}\right)^2 .
\end{equation}
This follows by the vacant cut at each revealed component, and it
shows that the weight does not change when we permute the order of exposure.
The remainder carries two vacua. If an arm has to avoid a prescribed set, we can equivalently first
erase all components meeting that set in two vacua and then insert
the arm on the remainder, as in \cite[(11.14)]{Huang}.
We use these identities also on infinite graphs. The excursion
bound \cite[(7.2), \S7.1.3]{Huang} makes each of finitely many
marked components tight in free exhaustion, including vacuum
components at prescribed sites. Conditional on any fixed finite
realization the remaining free correlations converge. Sums with
nonnegative terminal measures can then be increased from finite
ones. In particular all the order changes can be checked with
fixed marks before summation.

\begin{proof}[Proof of the triangle inequality for $\sqrt k$]
Write $\mathcal J$ for
minus one half the fourth spin cumulant. For any fixed sites $a,b$,
the matrix $\mathcal J(i,j,a,b)$ is positive semidefinite in $i,j$
by differentiating the signed-field covariance comparison of
\cite[Corollary 1.3]{DSS} twice at zero along an arbitrary signed
field. Sum over $a,b$ by truncation, using \eqref{eq:switch} and
$0\le\mathcal J(i,j,a,b)\le G(i,a)G(j,b)$ from switching.
The resulting positive kernel is $\chi^2(1-k(i-j))$ with
diagonal $\chi^2$. Its Gram representation proves the assertion.
\end{proof}

\begin{proof}[Proof of \eqref{eq:sus-der}]
Differentiate the sum of the pairs from the origin in
free boxes. The crossed products in \eqref{eq:switch} give an
absolutely summable majorant for all sites and bonds, uniformly on
every compact subinterval of $(0,\beta_c)$ by comparison with
the upper endpoint. We pass to the limit and translate the
varying edge to the origin to get the formula.
\end{proof}

\section{Screening with weakened couplings}\label{app:stability}
\numberedas{2}

This appendix completes Section~\ref{sec:stability}. We keep its conventions. In particular $\beta\le J_e\le\beta_c$ for all lattice bonds, and we assume \eqref{eq:stable}.

\begin{proof}[Proof of Lemma~\ref{lem:local-moments}]
For the step field put $b_n\sigma_i$ on each mesh cube
$n^{-1}(i+[0,1)^3)$. At separated points the normalized pair
error tends to zero by \eqref{eq:stable} and \eqref{eq:power}.
For even lists we use \cite[(44.1)]{Huang} and compare to the critical
couplings. The difference of the moments is bounded by a constant
depending on list size times the sum of pair differences multiplied
by critical Wick sums on the remaining labels. Odd moments vanish.
Critical point convergence now gives convergence almost everywhere.
The absolute normalized pair is bounded by $C|u-v|^{-p_+}$ in
scaled coordinates, including distances below the mesh. The bound
for an even list is the sum of products over perfect matchings by
\cite[(2.13)]{Huang}. It is in $L^q$ for some $q>2$ since
$qp_+<3$ is possible and each variable occurs only once per
matching. This proves the assertions, also with the cell samples
of the corresponding tests. Wick domination gives moment
determinacy for each fixed vector of smears.
\end{proof}

\setcounter{subsection}{0}\setcounter{theorem}{1}\setcounter{equation}{0}%
\subsection{Saturation with weakened couplings}
For a patch $B=Q_d(z)$ put
$Z_B=(|B|\sqrt{A_d})^{-1}\allowbreak\sum_{x\in B}\sigma_x$.
Write $HB=Q_{Hd}(z)$ with a large fixed integer $H$.
For an increasing local observable $f$ supported outside $B$
let $D(f,B)$ denote the difference of its conditional means given
all plus and all minus on $B$, using the current law. This is the
oscillation over assignments by positive association and
monotonicity in boundary conditions.

\begin{lemma}[Uniform saturation]\label{lem:saturation}
Fix a sufficiently large integer $H$. Let $B=Q_d(z)$, $HB=Q_{Hd}(z)$
and $2Hd\le R$. Use the full zero-field graph with couplings
$J_e\in[\beta,\beta_c]$ and \eqref{eq:stable}.
The exterior, including the shell $\partial(HB)$, under a plus pin
on $B$ and under the tilt $\exp(s Z_B)$, $s\ge1$, has laws with
absolute log density ratio at most
\begin{equation}\label{eq:uniform-saturation}
 C_H s^{-\omega}+ C_H\delta s^2\exp(C_Hs^2)
\end{equation}
for some $\omega>0$, uniformly in $J,d,z,\beta,R$. This also holds
with signs reversed. Common positive reweighting on the exterior
costs at most a factor two in this bound, including limits giving
pins or free deletions outside the shell.
\end{lemma}
\begin{proof}
We give the comparison for the uniform approximation of a pin
by a finite tilt. Let $u,v$ be the nonnegative coefficient vectors
of $Z_B$ and the similarly normalized uniform average on
$\partial(HB)$ (using $\sqrt{A_{Hd}}$). For
$L_J(g)=\log\langle\exp(\sum_i g_i\sigma_i)\rangle_J$ put
\[
 D_\pm(s,w)=L_J(su\pm wv)-L_J(su)-L_J(wv),\qquad
 D_*(s,w)=D_+(s,w)-D_-(s,w)
\]
for $s,w\ge0$, taking limits for pins.
The mixed derivatives of $D_+$ and $-D_-$ are covariances of
nonnegative spin sums, hence nonnegative by association.
Both functions vanish on the coordinate axes and increase in
each argument. In addition, by \cite[(15.1)]{Huang},
$D_*=2\operatorname{arctanh}\rho$ where $\rho$ is the pair
of two ghost spins coupled with weights $su,wv$ respectively.
Thus $D_*$ increases with the couplings as well.

For any signed $g$ in the window set
$V=G_c(|g|,|g|)$ and $W=(G_c-G_J)(|g|,|g|)\le C\delta V$.
Then
\[
 |L_c(g)-L_J(g)|\le
 |\exp L_c(g)-\exp L_J(g)|\le \tfrac12 W e^{2V}.
\]
Indeed spin reversal gives $\langle e^X\rangle=\langle\cosh X\rangle\ge1$ for each linear spin sum $X$.
Apply \cite[(44.1)]{Huang} term by term. At degree $2k$ the
factor on $W V^{k-1}$ is
$2^{2k-2}\binom{2k}{2}(2k-3)!!/(2k)!=2^{k-2}/(k-1)!$.
For $g=s(u\pm v)$ we have $V\le C_Hs^2$ by
\eqref{eq:power} summed in the cube and on its faces.
For the latter bound only $p_+<2$ is needed.

We now take the inner tilt from $s\ge1$ to a pin, with the other side
pinned. The absolute change of either signed interaction is then at most
\begin{align*}
 D_{*,J}(\infty,\infty)-D_{*,J}(s,\infty)
 &\le D_{*,c}(\infty,\infty)-D_{*,J}(s,s)\\
 &\le C_H s^{-\omega}+C_H\delta s^2 e^{C_H s^2}.
\end{align*}
For the first term we apply critical saturation
\cite[Theorem 15.2, (15.4)]{Huang} at both ends and both signs,
and we use the lower density bound in \cite[Theorem 14.5]{Huang}
to take logarithms. We choose $H$ first, then $s$, then $\delta$.
The ratio of the exterior densities for a pin and a tilt is
bracketed by the ratios at the constant assignments on the
separating shell. Indeed the conditional expectation of the
additional increasing tilt in the already tilted law is increasing
in the shell assignment. For negative tilts we use spin reversal.
By the nearest-neighbor property we then have the same log bound on the
entire exterior. A common positive reweighting there at most doubles
the bound on renormalization. This proves the claimed uniformity
for finite exterior changes, then for free subgraphs by cutting
off beyond increasing boxes.
\end{proof}

\begin{lemma}\label{lem:clean}
For every $a>0$, taking $\delta$ small enough, whenever
$2Hd\le R$ and $f$ is supported off $HB$,
\begin{equation}\label{eq:clean}
 D(f,B)\le a D(f,HB)+C_a\Cov(f,Z_B).
\end{equation}
This also holds with arbitrary fields off $HB$, and on subgraphs
obtained by modifying or deleting bonds and sites strictly exterior
to the separating shell, retaining ferromagnetic interactions at
most critical.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:saturation}. The rest of the proof of \cite[(15.9)]{Huang} applies as
follows. Replacing the pins by these two tilts costs as small a
multiple of $D(f,HB)$ as desired, by conditioning on $HB$.
The mean of $Z_B$ is bounded uniformly by comparison with plus
and minus shells and \cite[Theorem 14.4]{Huang}. Its centered
Laplace transform at $w$ is bounded by $\exp(Cw^2)$ by
\cite[Corollary 1.3]{DSS} integrated twice, using the critical
variance bound. Truncating each fixed exponential tilt at a large
constant thus costs an arbitrarily small multiple of $D(f,B)$
in its normalized covariance with $f$. Each truncated function
has bounded Lipschitz constant in $Z_B$, so association bounds the
absolute covariance by that constant times $\Cov(f,Z_B)$.
Since $D(f,B)\le D(f,HB)$ this gives \eqref{eq:clean}.
\end{proof}

\setcounter{subsection}{1}\setcounter{theorem}{3}\setcounter{equation}{2}%
\subsection{Uniform screening by noisy spins}
We now prove the version of \cite[Theorem 15.3]{Huang} needed
here. We use a spin observation of precision $\tau_i$ at $i$, namely
$\sqrt{\tau_i}\sigma_i$ plus an independent standard normal.
We write $Y$ for the observations and use subscripts $Y$ for posterior
quantities. The posterior is an Ising law in changed, possibly signed,
fields. All the arguments with finitely many sites and observations
can be made first in a finite box and then passed to free exhaustion.
The bounds \eqref{eq:clean} on such boxes hold when the comparison
shells remain intact.

\begin{lemma}[Oscillation after observations]\label{lem:oscillation}
Given $N>0$, there are $\delta_N>0$ and $C_N<\infty$ with the
following property under \eqref{eq:stable} at $\delta\le\delta_N$.
Use a cube $Q_b\subset Q_D$ with $1\le b\le D$, $2D\le R$.
All internal couplings in $Q_D$ lie in $[\beta,\beta_c]$.
Fields and further pins are allowed outside $Q_D$, as are free
deletions there. Let $f$ be increasing, bounded and local outside
$Q_D$. If the sites of $Q_D\setminus Q_b$ are observed at precision
at least $1/U_l$ for an integer $l\ge1$, then
\begin{equation}\label{eq:decay-reading}
 \mathbb E D_Y(f,Q_b)
 \le C_N\left(\frac{\max(l,b)}D\right)^N D(f,Q_D).
\end{equation}
Extra observations are allowed. For a fixed separating collar
of positive rescaled width, observe the step field on the collar
at white-noise precision $T\ge1$. For bounded increasing tests $f,g$
on opposite sides with fixed positive clearance, the corresponding
bound, for every $M>0$, is
\begin{equation}\label{eq:posterior}
 \mathbb E|\Cov_Y(f,g)|\le C_M T^{-M}\|f\|_\infty\|g\|_\infty .
\end{equation}
Here the constant and tolerance may also depend on the collar
geometry. Take $n$ sufficiently large at fixed $T$, with the
comparison neighborhoods contained in the window. In
\eqref{eq:posterior} the original fields and deletions must stay
outside those neighborhoods. Neither bound otherwise depends on
the exterior data.
\end{lemma}

\setcounter{equation}{4}%
\begin{proof}
\emph{Two elementary comparisons.}
Adding observations can only decrease the mean oscillation,
as in \cite[(15.8)]{Huang}. Indeed the mean given a plus pin
is increasing in the observed values. The observation law given
that pin dominates the unconditional one by coupling with the same
noises. The opposite comparison holds for the minus pin. This
works also for exact reveals off the pinned set and for increments
of precision over a posterior law. Readings on the pinned set do
not affect the oscillation. Enlarging the pinned set increases the
range by conditioning.

For $B=Q_d(z)$ with $f$ and the initial fields off $HB$, suppose
$\tau_i\le\tau$ throughout $HB$. Then
\begin{equation}\label{eq:noisy-clean}
 \mathbb E D_Y(f,B)\le C_a\mathbb E\Cov_Y(f,Z_B)
          +(a+C C_a\tau U_d)\mathbb E D_Y(f,HB).
\end{equation}
First condition on data outside $HB$, and apply \eqref{eq:clean}
without the inside data. Their restoration does not change the
range on $HB$. As in \cite[(15.10)]{Huang}, the drop in mean
covariance on restoring them is
\[
 \int_0^1\sum_{i\in HB}\tau_i\,\mathbb E\!\left[
  \Cov_{Y_v}(f,\sigma_i)\Cov_{Y_v}(\sigma_i,Z_B)\right]dv ,
\]
where $Y_v$ includes inside precision $v\tau_i$. For example,
observe $dX_i(v)=\sqrt{\tau_i}\sigma_i\,dv+dW_i(v)$ with independent
Brownian motions. When we differentiate the finite posterior weights, which are
proportional to $\exp(\sum_i\sqrt{\tau_i}X_i(v)\sigma_i)$, we find
martingale coefficients $\sqrt{\tau_i}\Cov_{Y_v}(f,\sigma_i)$
against the observation increments minus their conditional drifts.
These innovations have unit diagonal quadratic variations and zero
cross variations. We take the expected bracket with the corresponding
martingale for $Z_B$, and the formula follows by total covariance.
The second covariance is bounded by $C\sqrt{A_d}$ by
\cite[Corollary 1.3]{DSS} and the critical row sum. The first
covariances are nonnegative and their sum is at most
$C D_{Y_v}(f,HB)d^3\sqrt{A_d}$ by conditioning $f$ on $HB$ and
bounding the variance of its spin sum by the same comparison.
This gives \eqref{eq:noisy-clean}.

\emph{One band.}
We extend \cite[Lemma 15.4]{Huang} to the above couplings.
We prove that for any $\eta>0$ and $L$ sufficiently large, observations
on $P=Q_{5HL}\setminus Q_{2HL}$ at precision $1/U_m$,
$m=\lfloor\lambda L\rfloor$, give
\[
 \mathbb E D_Y(f,Q_L)\le\eta D(f,Q_{8HL})
\]
if $\lambda>0$ is sufficiently small. Here $f$ and fields are off
$Q_{8HL}$, and $16HL\le R$. Put $D_0=D(f,Q_{8HL})$,
$K(Z)=\mathbb E\Cov_Y(f,Z)$ and
$Z_P=(|P|\sqrt{A_L})^{-1}\sum_{x\in P}\sigma_x$.
Apply \eqref{eq:clean} to $Q_L$ in the posterior with $a=\eta/2$.
By the observation comparison it suffices to make
$K(Z_{Q_L})$ an arbitrarily small multiple of $D_0$.

We take an integer radius $v$ uniform in $[3HL,4HL]$. We tile its
boundary by disjoint patches of side at most $d\le L/16$,
and we enclose each patch in a cube $B=Q_d(z)$ centered on it.
On each face we use a regular grid and assign seams once. For any
$w\ge d$ the number of centers within $w$ of a point is
$O((w/d)^2)$. After the readings, reveal these patches in order.
At the end $f$ and $Z_{Q_L}$ are conditionally independent, so
their posterior covariance is the sum of the expectations of
products of the two conditional-mean increments. For $f$ the mean
absolute increment is bounded by the expected range on that
patch. We average away previous pins before we enlarge the patch to
$B$, which gives $\mathbb E D_Y(f,B)$. For the other increment the
range is at most $C\sqrt{A_L/A_d}$ uniformly: remove all common
fields and pins by \cite[Theorem 1.1]{DSS}, then increase the
couplings and pin set by Griffiths and use
\cite[Lemma 14.6, (14.14)]{Huang} for each spin. The counterpart
of \cite[(15.11)]{Huang} is
\begin{equation}\label{eq:reveal}
 K(Z_{Q_L})\le C\sqrt{A_L/A_d}\,\mathbb E_v
                      \sum_B\mathbb E D_Y(f,B).
\end{equation}

Use $\gamma_0>0$ small and $J_0$ large, the parameters denoted by
$\gamma,J$ in \cite[\S15.2.2]{Huang}. Take $a$ small and then
$\kappa<1/(16H)$ small so that the coefficient in parentheses in
\eqref{eq:noisy-clean} is at most $H^{-J_0}$ for radii at most
$\kappa m$ and $\tau=1/U_m$. This follows from \eqref{eq:power}.
We use $d=\lfloor\lambda^{\gamma_0}m\rfloor$, $d_i=H^id$ and
$B_i=Q_{d_i}(z)$, and we stop at the first $j$ with $d_j>\kappa m$.
For small $\lambda$ and large $L$ all these cubes lie in $P$ and
$d\le\kappa m/2$. By iteration we have
\[
 \mathbb E D_Y(f,B)\le C_a\sum_{i<j}H^{-J_0i}K(Z_{B_i})
                         +H^{-J_0j}D_0 .
\]
A site is covered only for an $O(d_i/L)$ fraction of the radii,
with overlap $O((d_i/d)^2)$ there. Summing nonnegative
covariances with individual spins therefore gives
\[
 \mathbb E_v\sum_B K(Z_{B_i})
    \le C(L/d)^2\sqrt{A_L/A_{d_i}}\, K(Z_P).
\]
The square root grows by at most $C H^i$ relative to the initial
one. We substitute this in \eqref{eq:reveal} and find the counterpart
of \cite[(15.12)]{Huang},
\[
 K(Z_{Q_L})\le C_{J_0}(L/d)^2
 \left[(A_L/A_d)K(Z_P)+(d/m)^{J_0} D_0\right].
\]
For $K(Z_P)$ replace $f$ by its prior conditional mean on the
outer shell at $8HL$, whose range is at most $D_0$. The sum of
the observed values with the signal normalization undone predicts
$Z_P$ with mean squared error at most $C U_m/U_L$. Conditional
Cauchy--Schwarz gives $K(Z_P)\le C D_0\sqrt{U_m/U_L}$.
Writing $\epsilon_0=p_--1>0$, the resulting two coefficients,
apart from fixed constants, are bounded by
\[
 \lambda^{\epsilon_0/2-\gamma_0(1-\epsilon_0)}
       \quad\text{and}\quad
 \lambda^{\gamma_0J_0-2(1+\gamma_0)} .
\]
For the first use
$(L/d)^2(A_L/A_d)\sqrt{U_m/U_L}
=(m/L)\sqrt{U_L/U_m}(d/m)(U_m/U_d)$.
We choose $\gamma_0$ first so that the first exponent is positive, and then
$J_0$ so that the second is positive. This proves the band assertion.
Only two fixed accuracies of \eqref{eq:clean} are required before
choosing $\lambda$. In particular the tolerance is independent of
all subsequent scales.

\emph{Iteration and a collar.}
Use $\eta=(8H)^{-N}$. At $L\ge C_N\max(l,b)$ we can thin the
readings on $P$ to the required precision, since $m\ge l$ and
$U_m$ increases. For an upper bound discard the other inside
readings and condition on all readings outside $Q_{8HL}$. The
outer range is unchanged by its inside readings. We iterate from
such an $L$ by factors $8H$ up to $D$, increase the constant for bounded
ratios, and obtain \eqref{eq:decay-reading}. This proves the counterpart of \cite[(15.7)]{Huang}.

Lastly, take a separating lattice layer with clearance at least
$2c n$ in the observed collar. On whole observed cells the precision
is $T b_n^2/n^3\asymp T/U_n$. For large fixed $T$ let
$l=\lceil C n T^{-1/(3-p_-)}\rceil$, with $C$ sufficiently large
so that this precision is at least $1/U_l$ by \eqref{eq:power}.
Cover the separating layer with $O((n/l)^3)$ disjoint pieces in
cubes of radius $l$. As in the reveal argument, the range for $g$
costs at most $2\|g\|_\infty$ and \eqref{eq:decay-reading} in
cubes of radius $\lfloor cn\rfloor$ bounds the expected range for
$f$ by $C_N(l/n)^N\|f\|_\infty$. Posterior covariance is nonnegative
by association. Take $N$ sufficiently large for the desired $M$,
and use the trivial bound on bounded $T$. This proves
\eqref{eq:posterior}, the counterpart of \cite[(15.17)]{Huang}.
\end{proof}

\setcounter{subsection}{2}\setcounter{theorem}{4}\setcounter{equation}{6}%
\subsection{Finite readings and arbitrary end tests}
Hereafter we again use the zero-field law without deletions, with
$\beta\le J_e\le\beta_c$. We need uniform estimates over the
end tests even though convergence of those tests is not assumed.
Let $\varphi_n$ denote the step field in Lemma~\ref{lem:local-moments},
and restrict it to a bounded collar $A$ in the window. Use
$Y=W+\sqrt T\,\varphi_n$ with white noise $W$ independent of
the spins. White noise here means independent standard normals on
an orthonormal basis of $L^2(A)$.

The next lemma is the uniform density estimate corresponding
to \cite[Lemma 15.5]{Huang}.

\begin{lemma}[Weighted noise densities]\label{lem:hermite}
Fix $T<\infty$ and fixed positive clearance between the collar
and the support of a test $f$ with $\mathbb E|f|\le1$.
Along any sequence $n\to\infty$, $\delta\to0$ the signed densities
of $Y$ weighted by $f$ relative to white noise form a relatively
compact family in $L^2$ of the noise law. The tails in Hermite
degree are uniformly summable in squared norm. The unweighted
density converges there to the continuum observation density.
The weighted densities converge as well for a fixed polynomial
of smooth smears in the window with the stated clearance.
\end{lemma}

\begin{proof}
Let $F_{n,j}=\mathbb E\varphi_n^{\otimes j}$ and
$H_{n,j}=\mathbb E[f\varphi_n^{\otimes j}]$ on $A^j$.
For even $j\ge2$ the first kernel is nonnegative. On an enclosing
fixed cube, the $j$-th norm of the integral of the step field is
bounded by $C j^{1/4}$. This follows by Griffiths comparison of
even moments with \cite[(15.13)]{Huang}. To see the growth
directly, we partition into cubes of lattice side
$l=\lceil n/\lceil j^{1/3}\rceil\rceil$ when $n>\lceil j^{1/3}\rceil$.
We color these cubes periodically in a fixed number of colors so that same-color
cubes have clearance at least a large multiple of $l$. For each
color the joint density relative to the independent product costs
at most $C^{Cj}$ by successively applying
\cite[Corollary 14.7]{Huang}. In the product law, Wick domination
within cubes gives a sub-Gaussian sum of variance proxy
$Cj l^3 U_l/s_n^2\le C j^{-1/2}$ by \eqref{eq:power}.
Its $j$-th norm is at most $C j^{1/4}$, and the density factor
costs only a constant after taking the root. Sum over colors.
For smaller $n$ use the deterministic bound $C b_n\le C n^{3/4}$.

Consequently $\|F_{n,j}\|_1\le(Cj^{1/4})^j$. On the other hand
the Wick product bound of Lemma~\ref{lem:local-moments} gives
$\|F_{n,j}\|_q\le(C_q j^{1/2})^j$ for fixed $2<q<3/p_+$.
Interpolating at $1/2=\theta+(1-\theta)/q$ gives
\begin{equation}\label{eq:hermite-power}
 \|F_{n,j}\|_2\le (C j^{1/2-\zeta})^j,\qquad \zeta=\theta/4>0.
\end{equation}
This is the uniform counterpart of \cite[(15.14)]{Huang}.
For odd $j$ the unweighted kernel is zero.

By the separated density bound \cite[(14.19)]{Huang}, prediction
of $f$ on the spins of the collar is bounded by a fixed constant.
Here an unbounded end may be replaced by its intervening boundary.
For any orthogonal projection $D$ on $L^2(A^j)$, duality and
Cauchy--Schwarz give
\begin{align*}
 \|D H_{n,j}\|_2^2
 &\le C\sup_{\|u\|_2=1}\mathbb E
           |\langle Du,\varphi_n^{\otimes j}\rangle|^2
 \le C\|D F_{n,2j}D\|_{\mathrm{HS}},
\end{align*}
viewing $F_{n,2j}$ as an integral kernel, as in
\cite[(15.23)]{Huang}. For fixed $j$ this tends uniformly to zero
for projections off increasing complete finite-dimensional
spaces of box steps, by strong convergence of $F_{n,2j}$.

The Gaussian shift density for fixed spins is the exponential of
$\sqrt{T}W(\varphi_n)-T\|\varphi_n\|_2^2/2$ on $A$. From its generating
series, or from the Hermite polynomial identity on finitely many noise
coordinates, we see that the squared norm in degree $j$ after
weighting and averaging is $T^j\|H_{n,j}\|_2^2/j!$. By the
bound above with $D=I$ and by \eqref{eq:hermite-power}, this is at most
$C(C_T j^{-2\zeta})^j$ for $j\ge1$, since $j!\ge(j/e)^j$.
Together with the finite-dimensional approximation this proves
relative compactness. For the convergence assertions each
coefficient on fixed box coordinates converges by
Lemma~\ref{lem:local-moments}. Integrals against bounded continuous
tests of finitely many coordinates identify the limit by independent
Gaussian smoothing. This proves the lemma without asserting a
limit for arbitrary varying $f$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:collar}]
Fix $\epsilon>0$ and normalize both $L^1$ norms to one.
We may take real tests and adjust the error by an absolute factor.
We use a slightly smaller collar for the readings, and we put an intervening
layer between each end and the collar, leaving fixed positive gaps.
By the nearest-neighbor property, for tests paired with the opposite
end and with the readings we may replace each by its prediction
on its intervening layer. An unbounded exterior may first be
projected onto a finite separating layer.

We give the order comparison from \cite[(15.22)]{Huang}.
For one end region $B$ and intervening layer $I$, put
\[
 Z=\mathbf1_{B+}/\Pr(B+)-\mathbf1_{B-}/\Pr(B-),\qquad
 Z_I=\mathbb E[Z\mid\sigma_I],\qquad f_I=\mathbb E[f\mid\sigma_I].
\]
For the outer end take $B$ to be the finite layer just described.
The conditional-to-marginal ratios on $B$ given an assignment on
$I$ lie in a common positive compact interval by
\cite[Corollary 14.7]{Huang}. Compare two ordered assignments
$i'\ge i$ on $I$. The ratio of the two conditional masses is
increasing in the assignment on $B$ by the FKG lattice condition
(change one pin at a time). Its extreme log values bracket zero.
Their difference is bounded by $C(Z_I(i')-Z_I(i))$, using the
bounded log derivative on the compact interval and the opposite
monotonicities for the two extreme assignments. The difference
of conditional masses at each assignment is thus bounded in
absolute value by this same expression times a constant times
its marginal mass. Sum against $|f|$. Both $C Z_I\pm f_I$ are
therefore bounded increasing functions with uniform bounds.
Apply the same argument to $g$. By \eqref{eq:posterior} and
conditional independence given the separating layers, a fixed
sufficiently large $T$ makes
$\mathbb E|\Cov(f,g\mid Y)|\le\epsilon/2$ for the full readings.
Here and below take $\delta\le\delta_0(\epsilon)$ and
$n\ge n_0(\epsilon)$, with constants also depending on the
fixed geometry.

To pass to finite bins, let $p_f,p$ be the weighted and ordinary
densities, $\Pi$ conditional expectation in the noise law onto a
finite partition of box coordinates, and $m=\mathbb E[f\mid Y]$,
$m_0=\mathbb E[f\mid\Pi Y]$ where $\Pi Y$ denotes the bin.
The two predictions are bounded uniformly by separation.
Since $mp=p_f$ and $m_0\Pi p=\Pi p_f$,
\[
 \mathbb E|m-m_0|\le\|p_f-\Pi p_f\|_1+
                       \|m_0\|_\infty\|p-\Pi p\|_1 .
\]
Choose nested finite partitions by rectangular bins of a growing
list of box coordinates generating the noise sigma field. The
boundaries have zero Gaussian measure, also after any fixed
shift. By Lemma~\ref{lem:hermite} the right side tends uniformly
to zero for sufficiently small tolerances and large radii.
Otherwise a diagonal sequence with $n\to\infty$, $\delta\to0$
and partitions increasing to the full field contradicts
compactness and contraction in $L^1$ norm.
When we multiply the prediction error by the uniformly bounded
prediction of $g$ on $Y$, the cost is now at most $\epsilon/2$ in
expectation. This proves \eqref{eq:collar} for the finite reading,
where we use the identity
$\mathbb E[(f-\mathcal P f)g]=\mathbb E\Cov(f,g\mid\Pi Y)$
with the corresponding bin predictor. Use both families of end
tests when choosing the partition. Refinement by sign reversal
preserves the argument, and null bins can be discarded. Joint bin
probabilities for independent noises follow from convergence on
fixed box coordinates and Gaussian smoothing.
\end{proof}

\section{The even sector}\label{app:even}
\numberedas{3}

This appendix completes Section~\ref{sec:even}, with the notation introduced there. Some results that we cite from \cite[\S\S35--36]{Huang} assume Hypothesis~C of that work. This is conformal covariance with $1/2<\Delta<3/4$, and it holds by \cite[Theorem 1.1]{Huang}.

\begin{proof}[Proof of Proposition~\ref{prop:even-gap}]
For four distinct points divide the four-spin correlation by the product
of the first and last pairs. This quantity is invariant under conformal
changes of coordinates. On the line in the configuration $0,z,1,\infty$
it is
\[
 f(z)= z^p \langle\phi(0)\phi(z)\phi(1)\phi(\infty)\rangle,
 \qquad 0<z<1 ,
\]
where the insertion at infinity includes the factor $|x|_2^p$ in the
limit. When we interchange $0$ and $1$, we have
$f(z)=(z/(1-z))^p f(1-z)$. At $z=1/2$ the three pair products in these
units are $1,1,2^{-p}$. The negative half of the fourth cumulant is
bounded by each pair product, by \cite[(2.1), (2.5)]{Huang}. Thus
\[
 f(1/2)\ge 2-2^{-p},\qquad f'(1/2)=2p f(1/2).
\]
The switching inequalities here and below pass to separated continuum
points by the convergence of the spin correlations, then to infinity
by conformal covariance.

Use $z=4\rho/(1+\rho)^2$, $0<\rho<1$. The ordered points
$-\sqrt\rho,\sqrt\rho,1/\sqrt\rho,-1/\sqrt\rho$ have this cross ratio.
For a unit vector $n$ let $P_a(n)$ be the state of the pair at $\pm an$
divided by its two-point function, with $0<a<1$. Its vacuum coefficient
is one. Reflection and dilation
\cite[(35.1)--(35.2)]{Huang} give
\[
 f(z)=1+\sum_{\lambda>0} c_\lambda \rho^\lambda,\qquad
 c_\lambda=a^{-2\lambda}\|\Pi_\lambda P_a(n)\|^2 .
\]
To see this, we choose $a>\sqrt\rho$ and apply radial transfer to each half.
The coefficients are independent of $a,n$. We may differentiate the series
on compact subintervals by comparison with its value
at a larger $\rho<1$. Let $e$ be the first positive energy with
$c_e>0$. At $z=1/2$ we have $(\log\rho)'=2\sqrt{2}$, so
\[
 e\le \frac{p}{\sqrt{2}}\frac{f(1/2)}{f(1/2)-1}
 \le \frac{p}{\sqrt{2}}\frac{2-2^{-p}}{1-2^{-p}} .
\]
The right side increases up to $p=3/2$, since the derivative of
$p/(2^p-1)$ is at least $-1$ by $\exp(x)\ge 1+x$. Its value at $3/2$
is less than $2.71$.

We now check that we have not missed a lower positive even level. For a fixed
inner pair scaled by $t\downarrow0$ and a fixed exterior pair, the
normalized covariance is $O(t^e)$. To see this, we put the four points in a
plane by a conformal map of their sphere, and we use the complex cross
ratio $z$ in the same order. Its modulus is the product of the two
within-pair distances divided by the two corresponding cross distances,
and hence it is $O(t)$. On the branch through zero,
$\rho=z/4+O(z^2)$. The symmetric configuration now has inner and
outer radii $\sqrt{|\rho|},1/\sqrt{|\rho|}$ with a relative rotation
through $\arg\rho$. This follows by substituting the two antipodal pairs
in the cross ratio. In each eigenspace the rotation is orthogonal, so the
absolute centered sum is bounded by $\sum_{\lambda>0}c_\lambda|\rho|^\lambda$.

We take a list of $k$ distinct spin positions, $k$ even, strictly inside
the unit ball and away from zero, and we pair its centered radial state with
its dilation by $t$. We apply \cite[(2.15)]{Huang} to the contracted list
and the reflected list. Each term uses two slots on each side in a
disjoint-pair mass, bounded by the covariance of the corresponding
two spin pairs by \cite[(2.1), (2.5)]{Huang}. The pair covariance
is $O(t^{e-p})$ in the original units. In the remaining Wick sum at
most $(k-2)/2$ inner pairs cost $t^{-p}$ each, and the radial
normalization contributes $t^{k\Delta}$. Thus the centered diagonal
matrix element is $O(t^e)$. Its spectral coefficients are nonnegative.
Such lists span a dense even space by construction and continuity at
the origin, so $E=e$. For the pairs at $\pm t$ and $\pm1$ the
unnormalized covariance is asymptotic to a strictly positive constant
times $t^{E-p}$. It tends to zero by \cite[Theorem 6.6, (6.10)]{Huang}.
This proves the strict inequality $E>p$.

Finally $v(n)=a^{-E}\Pi_E P_a(n)$ has nonnegative inner product with
every rotation of itself. This follows if we take the leading coefficient
of the centered radial pairing with the rotated pair, which is
nonnegative by Griffiths' inequality. The inner product is strictly
positive at the identity. When we average over rotations, we find a nonzero
scalar projection, which is also invariant under reflections, since the pair is
invariant under point inversion. The special conformal generators
lower the energy by one and preserve spin parity
\cite[\S35.4]{Huang}. Since $E>1$, they annihilate this projection.
\end{proof}

\lead{The scalar two-point function \eqref{eq:even-scalar}.}
Indeed $r^{-E}v_{z,r}$ represents the local field of $v$ by
\cite[Theorem 36.1]{Huang}. Translation, rotation and dilation fix
its two-point function up to the value at unit distance. The radial
pairing at zero and infinity fixes that constant to $\langle v,v\rangle=1$
by scalar primary covariance and reflection
\cite[\S35.1, \S36.1.1 and Theorem 36.6]{Huang}.

\begin{proof}[Proof of Lemma~\ref{lem:even-transfer}]
The centered spin-even continuum prediction between sphere germs at
radii $1,L$ has singular values $L^{-\mu}$ with the even positive
radial energies $\mu$ counted with multiplicity
\cite[Lemma 35.3 and Theorem 35.4]{Huang}. Fix $L$ so that the first
singular value after the initial $m_E$ is below $\lambda/8$.
Here we use discreteness, with no prescribed size of the gap.

We first give an upper estimate uniform over all lattice tests.
Place two disjoint open collars in the gap between the annuli, within
logarithmic distance $3a$ of the two corresponding central spheres
and with positive clearance. Take independent finite noisy readings
$Y_1,Y_2$ there as in Lemma~\ref{lem:collar}, with error $\xi$ and
sign-symmetric partitions. For unit tests $f,g$ on the two annuli let
$f_1=\mathbb E[f\mid Y_1]$, $g_2=\mathbb E[g\mid Y_2]$. Then
\[
 \big|\mathbb E[fg]-\mathbb E[f_1g_2]\big|\le 2\xi .
\]
To see this, we apply the first estimate to $f,g$, then the second to $g$
and the average of $f_1$ over its noise at fixed spins. This last
test is supported in the first collar and has $L^1$ norm at most one.
This argument only uses that the readings are independent given the
spins.

Thus $T_s$ is within $2\xi$ in operator norm of a product of two
contractions with the reading-to-reading prediction. All maps preserve
centering and parity. On normalized indicators the middle matrix
has entries
\[
 \frac{\Pr(Y_1=i,Y_2=j)}
      {\sqrt{\Pr(Y_1=i)\Pr(Y_2=j)}} .
\]
By Lemma~\ref{lem:local-moments} and Gaussian smoothing the entries are
arbitrarily close to their continuum values at sufficiently large
radii and small stability tolerance. The limiting marginals are
positive. The sign permutation is fixed and the unit constant vectors
converge, so the same comparison holds after restricting to centered
even tests. In the continuum the middle prediction factors by
conditional independence through the sphere germs at radii
$\exp(4a)$ and $L\exp(-4a)$
\cite[Theorem 15.6 and Lemma 35.3]{Huang}. The outside factors are
contractions. By the singular value bound for products, the first
and $(m_E+1)$-st singular values cost at most the corresponding
powers of $L\exp(-8a)$. We choose $a$ sufficiently small, then $\xi$
sufficiently small, and this gives the claimed norm bound and
$s_{m_E+1}(T_s)\le\lambda/4$.

Choose an orthonormal basis of the $E$-space starting with $v$.
Each basis variable is measurable in every open annulus about its
sphere by the definition of the germ. Approximate it there in $L^2$
by an even polynomial in a finite set of smooth compactly supported
smears. Such polynomials are dense by the exponential moment bound
and spin symmetry, as in \cite[Lemma 35.3]{Huang}. Take the same
polynomials at all scales, using the critical normalization of
Lemma~\ref{lem:local-moments}. Their centered Gram matrices are
uniformly close to the identity and the adjacent pairing matrices
are uniformly close to $\lambda I$ by that lemma and the continuum
prediction. Orthonormalize by the positive inverse square root of
each Gram matrix. The errors can be taken arbitrarily small for
fixed $a,L$. This gives the bound on $A$ with the same coordinates
wherever two successive maps share an annulus.

Apply the full norm bound to the first summand for $T_s$ and its
adjoint, and use the least singular value of $A$. Each off-diagonal
norm is at most $2\sqrt{\eta}\lambda$. When we drop these blocks,
the $(m_E+1)$-st singular value is at most
$(1/4+4\sqrt{\eta})\lambda$. Since all $m_E$ singular values of $A$
are larger than this for small $\eta$, the bound on $D_0$ follows.
\end{proof}

\setcounter{equation}{1}%
Two consequences of this lemma will be useful. Given $0<\kappa<1$
and $0<\epsilon<1$, choose $\eta$ sufficiently small. For a vector
with components $(u,w)$ in the stated splitting, the cone
$\|w\|\le\kappa\|u\|$ is invariant. Indeed the output top norm is at least
$(1-\eta-4\kappa\sqrt\eta)\lambda\|u\|$, and the remaining norm is at
most $(4\sqrt\eta+\kappa/3)\lambda\|u\|$. In particular, on inputs in
the initial $m_E$-dimensional subspace, the product through $n$ steps
followed by projection onto the corresponding final subspace is
invertible with least singular value at least
\begin{equation}\label{eq:even-product}
 ((1-\epsilon)\lambda)^n .
\end{equation}
The full product has norm at most $((1+\eta)\lambda)^n$.

\begin{proof}[Proof of Lemma~\ref{lem:bond-routing}]
Take two copies $\sigma,\sigma'$ and write
$s=(\sigma+\sigma')/2$, $t=(\sigma-\sigma')/2$. At a site exactly
one of $s,t$ is a sign. Given the two supports, use the independent
bond representations on them as in \cite[Lemma 9.1]{Huang}.
Since $\sigma_i\sigma_j-\sigma'_i\sigma'_j=2(s_it_j+t_is_j)$,
the covariance is twice the sum over the four oriented assignments
of the probability that the two pairs of like signs connect in their
respective systems. This follows by averaging the independent fair
cluster signs.

Keep only the exterior types and the bonds with both ends outside.
In any completion witnessing the event there are two exterior paths
from $a,b$ to first entries into $Q$ at distinct sites, one of each
type. We preserve those paths and the two entrance bonds, and inside the cube
we join the two entrance sites to the unordered ends of $e$ by disjoint
paths. Such paths exist by two-vertex-connectivity of a cubic grid
box and Menger's theorem, allowing a path of length zero at a common
terminal. For instance, after deleting one vertex the remaining box
is connected by routing through an intact parallel face. Assign each
path the type of its entrance, open all its bonds and close all other
bonds meeting the cube, apart from the two entrance bonds. Complete
the remaining types arbitrarily. This witnesses the event for $e$.

With the signs summed out the weights are products of local edge
factors times two to the number of clusters. Only boundedly many
factors and cluster counts can change. The positive local factors
are bounded above and away from zero on the coupling interval, and
the number of completions is bounded in terms of $Q$. We compare
conditionally on the exterior and then sum, and this proves the assertion.
\end{proof}

\lead{Even lists.}
We will also use the even-list estimate
\cite[Lemma 2.3, (2.15)]{Huang}. For two even lists on opposite
sides of a gap it bounds the covariance by a constant depending only
on the list lengths times a sum over two chosen slots on each side.
Each term is at most the covariance of the two selected spin pairs
times the Wick sum on the remaining slots. This applies to repeated
labels and to lists summed against nonnegative coefficients.
Consequently if the inner observable is a bounded even function in a
fixed box, we may expand it in spin monomials and use absolute
coefficients. For an outer polynomial in a fixed number of smooth
smears in critical units at radius $r$, the leftover Wick factors
cost a bounded constant after summation against absolute weights.
Indeed inner pairs cost at most one, absolute outer smears have
bounded variance by \eqref{eq:power} and critical domination, and
mixed pairs satisfy Cauchy--Schwarz. Each of the two selected
outer smear coefficient lists has total absolute mass at most
$C A_r^{-1/2}$.

\begin{proof}[Proof of Proposition~\ref{prop:inner-arm}]
Use Lemma~\ref{lem:even-transfer} with center zero, starting at a
fixed sufficiently large radius $s_0$, and stop at
$s=s_0L^n\le r<Ls$. Start with a unit vector in the first summand.
By \eqref{eq:even-product}, some final basis coordinate has absolute
value at least $c_\epsilon r^{-E-\epsilon}$, choosing the per-step
loss sufficiently small. This coordinate is the covariance of the
initial function and the final normalized polynomial. The initial
function has uniformly bounded supremum since its support is fixed
and all atom probabilities there are bounded below by finite energy.
The coefficients of the final polynomial are bounded uniformly by
the Gram matrix estimate.

We apply the even-list comparison above and Lemma~\ref{lem:bond-routing}
in the initial box with $e=\{0,e_1\}$. It follows that
\[
 c_\epsilon r^{-E-\epsilon}
 \le C A_s^{-1} \max_{a,b\in\mathcal A_s(0)}
        \operatorname{Cov}(B_e,\sigma_a\sigma_b).
\]
Since $A_s\asymp A_r$, one of the two orientations in the current
identity gives the result, exchanging $a,b$ if necessary.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:critical-bonds}]
We use two copies of the annulus construction, at $z,w$, with
$s=s_0L^n$ chosen so that $6\le d/s<6L$. The two outer annuli enclose
disjoint balls. Condition on both separating annuli and use the lattice
Markov property in the two interiors. The covariance of centered
functions in the two starting boxes is therefore the pairing of their
predictions onto the respective final annuli. The upper bound follows from
Corollary~\ref{cor:even-decay}, or the full product norm estimate
on each side.

For the lower bound choose the first basis polynomials so that their
pairing on the two final annuli is at least $(6L)^{-2E}/2$ for
large $d$. Indeed \eqref{eq:even-scalar} gives the continuum lower
bound $(6L)^{-2E}$ before approximation. The $L^2$ approximation
cost is uniform by Cauchy--Schwarz. Moment convergence for the
polynomials is uniform by taking subsequences of the displacement
$(w-z)/s$ in the compact range, using the uniform variance bounds
for small changes of the translated smooth tests.

Choose $\kappa$ with $2\kappa+\kappa^2<(6L)^{-2E}/4$ and then the
transfer errors sufficiently small. On each side invert the projected
product in \eqref{eq:even-product} on the first coordinate vector
and normalize the input to norm one. The resulting top outputs are
positive multiples of the chosen final basis vectors. After dividing
by those multiples, the two remaining components change the pairing
by at most $2\kappa+\kappa^2$. Thus for every $\epsilon>0$ these two
initial even functions have covariance at least
$c_\epsilon d^{-2E-\epsilon}$, with sufficiently small per-step loss.
Their fixed supports and finite energy give bounded spin-monomial
coefficients. Apply the even-list comparison and then
Lemma~\ref{lem:bond-routing} in each box in turn. This bounds their
covariance above by a fixed multiple of
$\operatorname{Cov}_c(B_e,B_f)$ and proves the claim.
\end{proof}

\section{The first loss}\label{app:lower}
\numberedas{4}

This appendix completes Section~\ref{sec:lower}. We keep the notation $\epsilon,\delta,N$ introduced there and put $e=E-\epsilon$.

\begin{proof}[Proof of Lemma~\ref{lem:first-loss}]
\setcounter{equation}{0}%
First decrease just the bonds strictly inside $Q_{KN}$ from
$\beta_c$ to $\beta$, with $K\ge 10$ a fixed integer to be chosen.
The change is a finite reweighting. For a varying bond $f$ let
$u$ be its distance to the nearer of $0,z$, raised to at least one.
Throughout this interpolation,
\begin{equation}\label{eq:localder}
 |\Cov_J(B_f,\sigma_0\sigma_z)|\le C A_N \min(u,N)^{-e}.
\end{equation}
For $u\ge c_0 N$ surround the three supports by disjoint shells
of radii comparable to $N$ with sufficiently small proportionality
constant. Predict the centered bond and the two spins on their
own shells. Their product expectation is unchanged by conditional
independence. The first prediction costs $C N^{-e}$ in $L^2$
norm by Corollary~\ref{cor:even-decay}, applied with the stable
reference throughout. Each spin costs $C\sqrt{A_N}$ in supremum
norm by \cite[(14.19)]{Huang} and spin symmetry.
For $u<c_0N$, suppose $0$ is nearer. Predict the bond and that spin
on disjoint shells of radii comparable to $u$. The product is odd
and supported in $Q_{Cu}$ with $L^1$ norm at most
$C u^{-e}\sqrt{A_u}$. For bounded $u$ use the original product.
The two-set bound \cite[(14.19)]{Huang} against $\sigma_z$ costs
$C A_N/\sqrt{A_u}$ by choosing $c_0$ small. This proves
\eqref{eq:localder}. The shells may be taken one layer farther
out than the sets on which the predictions are defined.

When we sum \eqref{eq:localder} on doubling shells and integrate,
the cost is at most $C_K t N^{3-e}A_N$. The remaining change is at most
the cost of deleting the boundary of $Q_{KN}$ from the partially
weakened graph, by separation and Griffiths. Cover the boundary by
$O(K^2)$ patches of diameter at most $N/2$. Within each patch
all pairs are at least $c A_N$ by stability, while pairs to either
endpoint are at most $C A_{KN}$ by critical domination. By positive
prediction \cite[(4.13), (4.18)]{Huang} the cost is at most
\[
 C K^2 A_{KN}^2/A_N \le C K^{2-2p_-} A_N .
\]
Choose $K$ large enough that this is less than $\delta A_N/2$.
This proves the first assertion. For the second choose $\epsilon$
so that $1/(3-E+\epsilon)>\nu-\alpha$, decreasing the tolerance
if needed.
\end{proof}

\begin{proof}[Proof of \eqref{eq:liminf}]
Summing to $N/2$ gives $\chi\ge c U_N$. The axial pair is log
convex. Indeed, reflection about a site plane gives a conditional
square and reflection about a bond plane gives a positive kernel by
expanding each crossing factor as
$\cosh\beta(1+\tanh\beta\,\sigma_i\sigma_{i'})$. In symmetric free
exhaustions, reflect the two sites $0,e_1$ about the plane with
first coordinate $(n+1)/2$ to obtain the positive semidefinite
matrix with entries $G((n+1)e_1),G(ne_1),G((n-1)e_1)$.
For $j=\lfloor N/5\rfloor$, the ratio $G(2je_1)/G(je_1)$
is bounded below by a positive constant. The increasing log slopes
then give $\xi^{-1}\le C/N$. We let $\epsilon$ decrease to zero, and this proves
\eqref{eq:liminf}.
\end{proof}

\section{Prediction bounds on depleted graphs}\label{app:projection}
\numberedas{5}

This appendix completes Section~\ref{sec:projection}. As there, we assume \eqref{eq:stable} through $8m$ with sufficiently small tolerance, and all subgraphs have couplings bounded by those of $F$.

\lead{The boundary of a tube.} In the condition before Lemma~\ref{lem:tube-loss} one may use the union of the unit cells
of $T$ to define the boundary. This bound holds for a bounded number
of segments thickened by a cube, uniformly in direction, width and
length. Each thickened segment before discretization is a convex
polytope with a bounded number of faces, being the sum of four
segments. Slice near each face along a coordinate of largest absolute
normal component. Rounding increases the required thickness by
a bounded amount. The empty set is also allowed.

\begin{proof}[Proof of Lemma~\ref{lem:tube-loss}]
By the vacant-cut identity \cite[(11.14)]{Huang}, the expected loss
of an entry $G_J(i,j)$ is the mass in $W_J(i,j)$ of a hit of $T$.
This is a positive semidefinite kernel in $i,j$. In fact, ordering
the vertices of $T$ and erasing the vacuum components at successive
vertices $z$, each increment conditional on the current graph $J'$
is $G_{J'}(i,z)G_{J'}(z,j)$ by switching. Thus for a cube at distance
at least $d$ from $T$ its mean loss costs at most $C A_d$, using
\cite[Corollary 7.2]{Huang} at each diagonal entry and
Cauchy--Schwarz. Use $d=m$ for all distances beyond $m$. At all
distances the loss of the cube average costs at most
$G(V_B,V_B)\le C A_u$.

The cubes not omitted at distance less than $u$ from $T$ lie in a
boundary neighborhood of width $O(u)$, so their total volume
divided by $m^3$ is at most $C u/m$. For distances in $[d,2d)$ with
$u\le d\le m$ the same fraction is at most $C d/m$. At distances
comparable to $m$ the trivial volume bound suffices. The expected
increment of the inner sum of losses multiplied by $(u/m)^3$ is
therefore at most
\[
 C\left(\frac{u}{m}A_u+
 \sum_{d=u,2u,4u,\ldots\le m}\frac{d}{m}A_d+A_m\right)
 \le C\frac{u}{m}A_u .
\]
Here $p_->1$ is essential. We multiply by $w_u/A_m$, and what remains is
$C(u/m)^\kappa$, which is summable over the dyadic sides.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:band-projection}]
\setcounter{equation}{6}%
We give the changes to \cite[\S11.2]{Huang}, including the two
places where the scale powers enter.

\medskip\noindent\textbf{Rows on passing cubes.} 
Call $B$ passing if $d_J(B)\le (u/m)^{\nu_0} A_u$. For a surviving
site $z$, each cube through it contained in $E_m$ is counted in
\eqref{eq:modified-loss}. Write $B_u$ for its cube of side $u$.
When the cubes through $z$ of every side up to $u$ pass, with
$u/m$ sufficiently small, we have
\begin{equation}\label{eq:passing-row}
 G_J(z,V_{B_u})\ge c A_u .
\end{equation}
We explain why the proof of \cite[(11.5)]{Huang} applies with this
reference. Put $a_u=G(z,V_{B_u})\asymp A_u$ and
$\alpha_u=G_J(z,V_{B_u})/a_u$. Translation invariance of $F$ gives
\[
 |G(y,V_{B_u})-a_u|\le C(v/u)a_u,\qquad y\in B_v,\quad v\le u .
\]
Indeed the difference uses slabs of thickness $O(v)$, with at most
$C\min(l^3,v l^2)$ sites in a shell of radius $l$. Sum by
\eqref{eq:power} using $p_+<2$.

Write $j=\log_2(m/u)$ and take $0<6b<\nu_0$. For $u<2^{bj}$ the
bound on the loss of a single row follows from $u^3 d_J(B_u)$.
Otherwise take the consecutive dyadic sides $v_1<\cdots<v_n$ from
$u2^{-bj}$ to $u2^{-bj/2}$, so $n\asymp j$. In the measure
$\mu=W_J(z,V_{B_u})/a_u$ of mass $\alpha_u$ write
$Z_i=V_{B_{v_i}}(C)/a_{v_i}$ for the marked component $C$. As in
\cite[(11.7)--(11.9)]{Huang},
\[
 \int Z_i\,d\mu\ge\alpha_{v_i}-C2^{-c j},\quad
 \int Z_i Z_l\,d\mu\le\alpha_{v_i}+C(2^{i-l}+2^{-c j})\quad(i<l),
 \qquad \int Z_i^2\,d\mu\le C .
\]
For the first moment, switching gives the average of
$G_J(z,y)G_J(y,V_{B_u})/(a_{v_i}a_u)$ over $B_{v_i}$.
The last row has bounded relative loss of mean at most
$C2^{-(\nu_0-3b)j}$ on this smaller cube. The first normalized row
has bounded second moment by \eqref{eq:power}. Hence replacing the
last row by that of $F$ costs $O(2^{-c j})$ by Cauchy--Schwarz.
Use the translation
estimate on the last row. For the second moment drop the subtracted
square in \cite[(2.7)]{Huang}. In the order visiting $B_{v_i}$ first,
bound the middle and last rows by those of $F$, whose averages
cost at most $(1+C v_i/v_l)a_{v_l}$ and
$(1+C2^{-bj/2})a_u$. This retains coefficient one on
$\alpha_{v_i}$. The other order costs $C A_{v_l}/A_{v_i}$
by Cauchy--Schwarz on the larger cube and the critical square sum,
also giving the diagonal bound. We integrate
$(1-n^{-1}\sum_i Z_i)^2$ and obtain
$\alpha_u\ge\min_i\alpha_{v_i}-C/j$.
On iteration $j$ grows by a factor at least $1+b/2$, so the total
error is $O(1/j)$, proving \eqref{eq:passing-row}.

\medskip\noindent\textbf{Counting first failures.} 
Consider an interval of radii in $[5m/2,5m]$ of length $\ell m\ge8$,
$0<\ell\le1$. Let $q$ be the maximum row from $i$ on its layers and
$h=G_J(i,V_m)$. Take the largest dyadic side at most $\tau m$, with
$\tau$ sufficiently small. Among the cubes through each surviving site on a layer
we search from the singletons, which pass, up to this side,
and we stop at the first failure. We group first failures of side $u$ by child.
By \eqref{eq:passing-row} and Cauchy--Schwarz against the child
average, a probability on such a group has variance at least $c A_u$.
Thus a failing cube costs at most $C/A_u$ in squared reciprocal
norm. These costs add over groups by positivity between them and
Cauchy--Schwarz on their masses. The same bound times $q^2$ controls
the squared positive prediction.

There are at most $K(m/u)^{3+\nu_0}A_m/(w_u A_u)$ failing cubes at
side $u$ containing a surviving site. Each meets at most a fraction
$C u/(\ell m)$ of the layers. After multiplication by $A_m$, the expected
reciprocal cost at that side is at most
\begin{align*}
 \frac{C K}{\ell}(m/u)^{2+\nu_0}
             \left(\frac{A_m}{A_u}\right)^2 w_u^{-1}
 &=\frac{C K}{\ell}(m/u)^{1+\nu_0+\kappa}\frac{A_m}{A_u}\\
 &\le\frac{C K}{\ell}(u/m)^\zeta,\qquad
 \zeta=p_--1-\nu_0-\kappa>0 .
\end{align*}
For the bound on $c_S$ take $\tau$ small and fixed. The remaining
passing groups also cost at most $C/A_m$ in total by
\eqref{eq:passing-row} and the fixed number of top cubes.

\medskip\noindent\textbf{The row bound.} 
For variable $\tau$, apply \eqref{eq:twovisit} with marks $i,V_B$
and weights $\pi$ supported on the passing top group in $B$. Its
left side is at least $c A_u^2 G_J(i,\pi)^2$, and its right side is
at most $C G_J(i,V_B) q A_u G_J(\pi,\pi)$. Sum these projection bounds
using disjointness of the top cubes. The result, including the
failures, is
\[
 \E_{\rm interval} p_S(i)^2
 \le \frac{C}{A_m}\left(\frac{K}{\ell}\tau^\zeta q^2+
                  \tau^{-3} q h\right).
\]
For $\tau m<1$ use singletons directly, with $|E_m|h\le C\tau^{-3}h$.
To remove $q$ use successive intervals starting at $[7m/2,4m]$
and going toward the side of $i$. Give the $j$-th interval length
$2^{-j-1}m$ starting with $j=0$, and leave a gap of the length of
the next interval before that interval. Stop with a length in $[8,16)$.
Write $P_j$ for the average squared prediction and $q_j$ for
the maximum row there. Prediction across the next layer using
\eqref{eq:positive-prediction} and \cite[(9.4)]{Huang} gives
$q_j^2\le C 2^{2j} A_m P_{j+1}$. We take
$\tau=c_\alpha(2^{3j}K)^{-1/\zeta}$ in the last display and apply
Young's inequality to get
\[
 P_j\le \alpha P_{j+1}+C_\alpha 2^{a_* j} K^{a_*} h^2/A_m
\]
for any sufficiently small fixed $\alpha>0$, with $a_*$ independent
of $\alpha$. The terminal estimate is $P_j\le |E_m|^2 h^2$ by
singletons. We choose $\alpha$ so that $\alpha 2^{a_*}<1$ and
$\alpha<2^{-6}$, and we iterate to obtain \eqref{eq:band-projection}.
For bounded $m$ use the singleton bound with a larger constant.
Finally average \eqref{eq:positive-prediction} on the separating
layers and apply Cauchy--Schwarz to get \eqref{eq:band-cut}.
\end{proof}

\setcounter{subsection}{2}\setcounter{theorem}{2}\setcounter{equation}{7}%
\subsection{Wiring and confinement from one band}

\begin{lemma}\label{lem:wired-hit}
For a set $P$ write $m_J(i\mid P+)$ for the spin mean with all
surviving sites of $P$ pinned plus. Then
\begin{equation}\label{eq:wired-hit}
 W_J(i,j)[\text{hits }P]\le m_J(i\mid P+)m_J(j\mid P+).
\end{equation}
In two vacua on $J$ the probability of a connection between disjoint
sets $P,Q$ is at most the squared correlation of their two wired
ghosts. For two patches of radius $h$ at distance $s\ge C h$ this
probability is at most $C(A_s/A_h)^2$.
\end{lemma}

\begin{proof}
Attach a ghost $g$ to $P$ with strength $k$ on each added edge.
In two vacua the weight of a fixed component of $i$ missing $P$
has constant internal factor and complementary factor
$(Z_{J'-C}/Z_{J'})^2$ on the augmented graph $J'$. Its logarithmic
derivative is nonpositive by Griffiths since every changed bond
survives the deletion. Thus the hit probability increases. In a
finite graph every surviving site of $P$ connects to $g$ with
probability tending to one as $k\to\infty$. Indeed conditional on
edge parities the counts are independent Poisson weights restricted
to the specified parities, so the chance of zero on an added edge
is at most $1/\cosh k$. By switching, the probability that $i$ connects
to $g$ is the squared pair, tending to $m_J(i\mid P+)^2$. This proves
the diagonal bound. Apply Cauchy--Schwarz to the positive semidefinite
hit kernel used in Lemma~\ref{lem:tube-loss}.

For two sets, expose the union of all vacuum components meeting $Q$
on a miss. Each such union avoids $P$, so the same argument applies
to attaching $g$. We repeat this on the augmented graph with the roles
reversed, and then we take the wiring limits to get the two-ghost bound.
The ghost pair is the hyperbolic tangent of one quarter of the
log cross ratio for the four constant assignments on the two
surviving sets. Thus \cite[Corollary 14.7, (14.19)]{Huang} gives
the patch estimate. Empty surviving sets contribute zero.
\end{proof}

\begin{lemma}\label{lem:band-truncate}
In the setting of Lemma~\ref{lem:band-projection}, suppose that
every layer of radius in $[7m/2,4m]$ separates $P$ from $i$, and
$m_J(z\mid P+)\le u$ on $E_m$. When $u\le c\sqrt{A_m/K}$,
\begin{align}
 m_J(i\mid P+)&\le C K^{b_*} \frac{u}{A_m}G_J(i,V_m),
       \label{eq:band-pin}\\
 W_J(i,V_m)[\text{hits }P]&\le C K^{b_*} \frac{u^2}{A_m}G_J(i,V_m).
       \label{eq:band-truncate}
\end{align}
Here $b_*$ is a fixed positive constant.
For $|i|\le m$ take $P$ to be the exterior of $Q_{Lm}$.
For $|i|\ge8m$ take $P=Q_{\lfloor m/L\rfloor}$. In either case
the relative cost in \eqref{eq:band-truncate} is at most
$C K^{b_*} L^{-p_-}$ for $L$ sufficiently large in terms of $K$ and
$m\ge 2L$.
\end{lemma}

\begin{proof}
Use a ghost attached to $P$ and write $p_S^+$ for prediction on the
augmented graph. Write $m_z$ for its spin-ghost correlations.
The separator bound, Griffiths and signed-field comparison give
\[
 m_i\le 2p_S^+(i)p_S^+(g),\qquad
 p_S^+(g)\le u c_S,\qquad
 p_S^+(i)\le p_S(i)+m_i p_S^+(g).
\]
Indeed $S$ separates $i$ from $g$. The variance of any nonnegative
predictor increases on augmentation. Conditional on the ghost sign
the ordinary pair is a covariance plus the product of means, and
the covariance is at most the original zero-field pair by
\cite[Corollary 1.3]{DSS}. Divide the first numerator by the original
predictor norm for an upper bound and keep the augmented norm for
the product term. These arguments apply at finite ghost strengths
with the same bound $u$.

Select a layer where both bounds in \eqref{eq:band-projection}
hold within a factor four. For the stated small $u$ we can absorb
$2m_i p_S^+(g)^2$ into the left side. Pass to the limit to obtain
\eqref{eq:band-pin}, then apply \eqref{eq:wired-hit} and average the
second endpoint to get \eqref{eq:band-truncate}.
For the exterior target, $u=C\sqrt{A_{Lm}}$ suffices by
\cite[Theorem 14.4]{Huang}. For the inner target,
$u=C A_m/\sqrt{A_{\lfloor m/L\rfloor}}$ suffices by
\cite[Lemma 14.6]{Huang}. Both use Griffiths with a ghost to
increase the graph to the full critical lattice. Now use
\eqref{eq:power}. No stability assumption at the target is needed.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:protected-cut}]
Expose $D$ first. In the remaining vacua on $H_0-D$ let $B$ be the
union of components meeting $T$. Since $D$ misses $T$, these are
precisely the components meeting $T$ in the original experiment.
By \eqref{eq:modified-loss}, \eqref{eq:tube-loss} and Markov's
inequality, at least half of $I$ has
\[
 K_m^T(H_0-D-B)\le K_1,\qquad K_1=C K_0+2C(C_{\mathrm{surf}}).
\]
On this event $K_m^T(H_0-B)\le K_1$ as well, since restoring $D$
decreases the loss and leaves the index set in \eqref{eq:modified-loss}
unchanged.

Expose $B$ first instead. Its components carry no sources. By
\eqref{eq:measure} their weight is that in two vacua on $H_0$ times
the remaining pair weight on $H=H_0-B$. Dropping the other restrictions
on $D$ gives
\[
 I/2\le \E_B\big[\mathbf 1_{\{K_m^T(H)\le K_1\}}G_H(i,j)\big],
\]
where the expectation now uses two vacua on $H_0$. All sites of
$T$ are absent from $H$, so apply \eqref{eq:band-cut}. The $j$ row
is at most $G_F(j,V_m)$. By Lemma~\ref{lem:band-truncate}, for
$L$ sufficiently large the $i$ row is bounded by twice
$W_H(i,V_m)[D\cap P=\varnothing]$. Drop the indicator after making
this comparison. The last expectation satisfies
\[
 \E_B W_{H_0-B}(i,V_m)[D\cap P=\varnothing]
   = W_{H_0}(i,V_m)[D\cap(T\cup P)=\varnothing].
\]
To see this, we expose the new marked component before $B$. It must miss $T$,
and for each such component the remaining vacuum experiment has
total probability one. This proves \eqref{eq:protected-cut}.
\end{proof}

All identities with vacuum erasures above can first be taken for
finite targets and graphs. The vacant-cut identities pass to free
exhaustion as in Appendix~\ref{app:currents}. For infinite exterior
targets in the hit bounds, increase finite subsets to the target.
In the applications the erased tubes themselves are finite.

\section{The susceptibility inequality}\label{app:coarse}
\numberedas{6}

In this appendix we prove Proposition~\ref{prop:coarse}, with the notation $A,U,H,\mathcal B,\ell_\chi$ of Section~\ref{sec:coarse}.

\setcounter{subsection}{0}\setcounter{equation}{3}%
\subsection{A local pin estimate}
For a center $z$ denote by $V^z$ uniform probability on $z+E_r$,
and by $K$ the original loss $K_r(J)$ centered at $z$. For $P\subset
Q_r(z)$ and $|i-z|\ge 8r$ we claim
\begin{equation}\label{eq:localpin}
 m_J(i\mid P+)\le C K^C G_J(i,V^z)/\sqrt A .
\end{equation}
Decompose $P$ into patches of radius $\lfloor r/D\rfloor$, where
$D=\lceil D_0 K^{1/p_-}\rceil$ with $D_0$ a sufficiently large
constant. Choose the centers in $Q_r(z)$ and partition the pins
among the patches. Suppose first $r\ge 2D$. The plus magnetization from any one
patch on the prediction band is at most $C A/\sqrt{A_{\lfloor r/D\rfloor}}$
by \cite[Lemma 14.6, (14.14)]{Huang} and critical comparison.
By \eqref{eq:power} this is small enough for \eqref{eq:band-pin}.
The magnetization from the union is at most the sum of those
from its $O(D^3)$ pieces. To see this, we telescope between the two constant
assignments and remove the other pins at each step by
\cite[Theorem 1.1]{DSS}. Its common field can have either sign,
with the changed field nonnegative and at least one of the two
fields finite at every site. Here common pins and flipped pins
are disjoint. This proves \eqref{eq:localpin}. If $r<2D$, sum
over singletons instead. Their effects are pairs $G_J(i,v)$,
each bounded by $C K^C G_J(i,V^z)$ by \eqref{eq:band-cut} and
$G_J(v,V^z)\le CA$. There are at most $C D^3$ of them.

\subsection{A surface cut retaining the depleted graph}
We use grid cubes of side $r$, indexed by their centers $w$ with
rounding to a lattice site. If $\mathsf C$ is any finite set containing
the origin, let $T$ be the sites at distance $20r$ from it.
For $\dist(y,\mathsf C)>40r$, put $J=F-\mathsf C$. Then
\begin{equation}\label{eq:cut2}
 G(0,y)\le \frac{C}{A}\sum_{w:\ \text{cube meets }T}
                   G(0,V^w) G_J(y,V^w).
\end{equation}
Use the random-cluster representation obtained by expanding each
edge weight as $e^{-\beta}[1+(e^{2\beta}-1)
\mathbf 1_{\sigma_i=\sigma_j}]$. Given the open edges the cluster signs
are independent fair signs. The edge law is unchanged on conditioning
the spin at zero to be plus or minus. Couple the two configurations
by flipping just the cluster of zero. The probability that this affects
a piece $P$ of $T$ is at most $m_F(0\mid P+)$, by wiring $P$.
Indeed the open-edge conditional odds increase upon wiring
\cite[Lemma 9.1, proof]{Huang}, and with $P$ wired its connection
to zero has this probability.

Given $T$, the mean at $y$ is independent of the spin at zero and
equals the mean computed on $J$ with the same assignments. Telescope
the change of this conditional mean by pieces. For any fixed other
pins the range when $P$ changes is at most $2m_J(y\mid P+)$ by
monotonicity and the signed-field comparison just used. We average
and divide by two to get the sum of products of the two pin
effects. The full graph has $K=1$. On $J$ the loss on each required
band is bounded by a constant by the observation following
\eqref{eq:positive-prediction}, since $\mathsf C$ is at distance greater
than $r$ from the band. Apply \eqref{eq:localpin} twice. The
argument works by finite exhaustion for each fixed set and marks.

With $F$ on both sides we may use any separating cube boundary of
radius $l$ between $M$ and $2M$, for $M\ge20r$, $|y|>4M$. Each
center occurs for at most $C r$ such radii. The translated bands
have bounded overlap. When we average the cut, we have
\[
 G(0,y)\le\frac{C\chi}{M r^2 A}\max_{|w|\le3M} G(w,y).
\]
Take $M$ a sufficiently large multiple of $r\max(1,H)$ and iterate
by translation to get \eqref{eq:c-tail}. Since $U\ge c r$, the tail
scale is at most $C\chi$. We can truncate a row beyond
$N=\lceil\chi^4\rceil$ at cost smaller than any fixed inverse
power of $\chi$ for large $\chi$.

\subsection{The weighted hit}
Sample an endpoint $a$ and a component $\mathsf C$ from the probability
measure $\chi^{-1}\sum_a W_F(0,a)$. For a subgraph $J$ write
$\chi_J(v)=\sum_y G_J(v,y)$. By \eqref{eq:arm} and \eqref{eq:switch},
\begin{equation}\label{eq:k-id}
 \mathbb E\,\chi_{F-\mathsf C}(v)=\chi k(v).
\end{equation}
Let $Q(z)$ denote the grid cube with center $z$, and put
\[
 g_z=G(0,V^z),\qquad b_z=\sum_{u\in Q_{16r}(z)} G(0,u).
\]
For $|z|>16r$, $|z|\le 2N$ and $|v-z|\le 40r$ we claim, up to
additive errors at most $\chi^{-60}$,
\begin{align}
 \Pr(\mathsf C\cap Q(z)\ne\varnothing)
    &\le b_z/\chi+C g_z/A,\label{eq:hit1}\\
 \mathbb E[\mathbf1_{\{\mathsf C\cap Q(z)\ne\varnothing\}}\chi_{F-\mathsf C}(v)]
    &\le b_z+C\ell_\chi^C (g_z/A)\chi K_*(r).\label{eq:hit2}
\end{align}
For $|z|\le16r$ use one and $\chi K_*(r)$ respectively, by
\eqref{eq:k-id}. To prove the claims, first note that for both
$i,j$ outside $Q_{16r}(z)$,
\begin{equation}\label{eq:hit-general}
 W_J(i,j)[\text{hits }Q(z)]
 \le C K^C G_J(i,V^z)G_J(j,V^z)/A .
\end{equation}
This is \eqref{eq:wired-hit} and \eqref{eq:localpin}. For
\eqref{eq:hit1}, use it on $F$ with $i=0$, $j=a$ and sum in $a$.
The omitted nearby $a$ give the first term.

For \eqref{eq:hit2}, expand the row at $v$ into a sum over $y$.
The joint measure in the expectation, before dividing by $\chi$,
can be written in either order,
\[
 W_F(0,a)(d\mathsf C)\, W_{F-\mathsf C}(v,y)(dD)
   = W_F(v,y)(dD)\,W_{F-D}(0,a)(d\mathsf C).
\]
The terms with $a$ near $z$ contribute at most $b_z$, by the first order.
Use \eqref{eq:hit-general} on $J=F-D$ in the second order.
For any fixed $v,y$ we can discard $K>C_1\ell_\chi$ at cost
at most $\chi^{-120}$ in the unnormalized measure $W_F(v,y)$.
Indeed $K-1$ is the loss tested by the positive array of
\eqref{eq:old-loss}. Its squared covariance-weighted
Hilbert--Schmidt norm in critical units is bounded by a constant
by \cite[(12.2) and the paragraph following it]{Huang}.
The difference being measured is relative to $F$ itself.
Apply \cite[Lemma 12.1]{Huang} on $F$ with point marks, whose
prefactor is at most a constant, then exponential Markov with
$C_1$ large. The remaining hit mass is at most one even on the
exceptional set. First restrict $a$ and $y$ to distance $N$ from
their respective row origins by \eqref{eq:c-tail}. Thus summing
these errors is harmless.

On the retained part bound the first factor $G_J(0,V^z)$ by
$g_z$, then increase the second row sum over $a$ to
$\chi_J(V^z)$. We integrate $D$, sum over $y$ and apply
\eqref{eq:k-id} translated to $v$, and the result is $\chi^2$ times the
$V^z$ average of $k(u-v)$, which is at most $\chi^2 K_*(r)$.
Division by $\chi$ proves \eqref{eq:hit2}.

\begin{proof}[Proof of Proposition~\ref{prop:coarse}]
It suffices to prove \eqref{eq:coarse} for large $\chi$.
For $\chi$ bounded by a fixed constant, $1/H=U/\chi$ is bounded
below and $\mathcal B\ge cUA$.
Average $\sum_{|y|\le N}G(0,y)$ over $\mathsf C$. Put
$b'_z=\sum_{u\in Q_{42r}(z)}G(0,u)$. Bounded overlap and
Cauchy--Schwarz give
\[
 \max_z b'_z\le C U,\quad \sum_z b_z\le C\chi,\quad
 \sum_z (b'_z)^2\le Cr^3\mathcal B,\quad
 \sum_z g_z^2\le C\mathcal B/r^3,\quad \max_z g_z\le C A .
\]
The two pointwise bounds follow from critical domination, using
the critical row sum near zero and \eqref{eq:orders} farther out.
The contribution from $\dist(y,\mathsf C)\le40r$ is bounded by summing
$b'_z$ times the hit probabilities in \eqref{eq:hit1}. It costs
at most $C U+C\mathcal B/A$ up to negligible errors.

For the other sites use \eqref{eq:cut2}. Each $w$ in that cut lies
within $22r$ of a hit cube center $z$, with only boundedly many
choices in each direction. For this sum we may first restrict the
cut to $|w|\le 2N-22r$, up to a negligible error, by the tail of
$g_w$ and the bound $\chi_{F-\mathsf C}\le\chi$. Now increase the sum on
$y$ to the whole depleted row. Apply \eqref{eq:hit2} for the
average over $v$ in the band at $w$. This costs at most
\[
 C\chi K_*(r)+
 \frac{C}{A}\sum_{|z-w|\le22r} g_w b_z
 +\frac{C\ell_\chi^C\chi K_*(r)}{A^2}
       \sum_{|z-w|\le22r}g_w g_z
 \le C\frac{\mathcal B}{A}
     +C\ell_\chi^C\chi K_*(r)\frac{\mathcal B}{UA}.
\]
The middle sum uses the square bounds above. All discarded errors
remain negligible over at most $O(N^3)$ centers. Divide by $\chi$
and use $\mathcal B\ge cUA$ to obtain \eqref{eq:coarse}.
\end{proof}

\section{Regular scales}\label{app:regular}
\numberedas{7}

This appendix contains the proof of Proposition~\ref{prop:regular}. We keep the notation of Section~\ref{sec:regular} and use three standing facts.
\begin{enumerate}
\item[(F1)] Band cut, \eqref{eq:band-cut}: if $|i|\le m$ and $|j|\ge 8m$ then $G_J(i,j)\le C K_m(J)^{a_*} A_m^{-1}G_J(i,V_m)G_J(j,V_m)$, also for nonnegative combinations of sites on either side.
\item[(F2)] Pair bounds in the stable window: $G_J\le G\le G_c$ by Griffiths; $G(x,z)\ge c_\ast A_u$ whenever $|x-z|\le 2u$ and \eqref{eq:stable} holds through $2u$; and $\sum_{|w|\le 2u}G_c(0,w)\le C u^3A_u$ by \eqref{eq:orders} and \eqref{eq:power}.
\item[(F3)] Power bounds \eqref{eq:power}: for $1\le u\le m$, $A_m/A_u\le C(u/m)^{p_-}$ and $A_u/A_m\le C(m/u)^{p_+}$.
\end{enumerate}
All constants called $C,c$ are absolute unless their dependence is indicated.

\lead{Scales and offsets.}
Fix $B_0=2^{18}$. Let $n=\lfloor \eta\log r/\log B_0\rfloor$, let $s_0$ be the largest power of $B_0$ not exceeding $r^{1-2\eta}$, and put $s_k=B_0^{k}s_0$ for every integer $k$. The candidate indices are $1\le k\le n$, and for these $s_k\in[r^{1-2\eta}/B_0,r^{1-\eta}]$.
An \emph{offset pattern} is a finite set $\mathcal O$ of powers of two in $[\omega^{-1},\omega]$ for some $\omega\ge 1$, together with a subset $\mathcal O_1\subset\mathcal O$ of \emph{designated} offsets.
Put $J_0=\lceil\log_{B_0}(8\omega^2)\rceil+1$ and $\mathcal O B_0^{[-J_0,J_0]}=\{oB_0^t: o\in\mathcal O,\ t\in\mathbb Z,\ |t|\le J_0\}$.
For $r\ge r_1(\eta,\omega)$ every band $m=oB_0^{t}s_k$ with $o\in\mathcal O$, $|t|\le 2J_0+2$ satisfies $8\varrho_-\le m$ and $48m\le\varrho_+$, so the band cut \eqref{eq:band-cut} applies with the arm's inner endpoint inside $Q_m$ and the outer endpoint outside $Q_{8m}$, and every such band lies in the stable window.

\setcounter{theorem}{3}%
\begin{remark}\label{rem:reg-order}
The quantifiers are ordered so that later geometric ratios may be chosen after $K_0$: first $\eta,C_0,\theta,q_1$, then $K_0$, then the offset values (which may depend on $K_0$), then $K_1,R_0,\ell,c_2$, then $r$.
The two-tier threshold is essential. Bounds at auxiliary bands, used only to compare averages and suprema, are allowed to grow with the spread $\omega$ of the pattern; the designated bounds (R1) are not.
Neither the crossing of any band by the arms nor any property of the retained labels is used.
\end{remark}

\setcounter{subsection}{1}\setcounter{theorem}{5}\setcounter{equation}{0}%
\subsection{Losses on many bands}

\begin{lemma}\label{lem:reg-K}
For every $L<\infty$ there is $C_L<\infty$ such that the following holds for every offset $o$, every family of translation vectors $(v_k)$, and all sites $i,j$.
Let $I$ be a set of integers for which the bands $m_k=os_k$, $k\in I$, lie in the stable window. Then
\[
  W_F(i,j)\Big\{C:\ \sum_{k\in I}K_{m_k}(F-C;v_k)>C_L|I|\Big\}\le C\,e^{-L|I|}.
\]
\end{lemma}

\begin{proof}
For each $k$ let $M_k$ be the kernel with $M_k:(G-G_H)=K_{m_k}(H;v_k)-1$ for all $H\subset F$, namely
$M_k=\sum_{s\le m_k}(s/m_k)^{\nu_0+3}A_{m_k}^{-1}\sum_{B}V_B\otimes V_B$, the inner sum over cubes of side $s$ of the translated grid contained in $E_{m_k}$.
It is symmetric, entrywise nonnegative and positive semidefinite, and it satisfies the hypotheses stated before \cite[(12.12)]{Huang}: these use only the geometry of $E_{m_k}$, the cube structure and the critical bounds, so they hold uniformly in the translation $v_k$ \cite[(12.2)]{Huang}.
The supports of $M_k$ for distinct $k$ lie in annuli whose radii differ by factors at least $B_0/6$, so \cite[(12.12)]{Huang} applies to $M=\sum_{k\in I}M_k$ and gives $\operatorname{tr}(MG_cMG_c)\le C|I|$ and $\|G_c^{1/2}MG_c^{1/2}\|_{\mathrm{op}}\le C$.
The graph $F$ has couplings at most critical, so \cite[Lemma~12.1]{Huang} with the point tests $\pi=\delta_i,\ \omega=\delta_j$ and a fixed small $u>0$ gives
\[
  \int e^{u\,M:(G-G_{F-C})}\,W_F(i,j)(dC)\le C\sqrt{G_c(i,i)G_c(j,j)}\;e^{C|I|}=C e^{C|I|}.
\]
Here $M:(G-G_{F-C})=\sum_{k\in I}(K_{m_k}(F-C;v_k)-1)$. Exponential Markov with $C_L=1+(C+L)/u$ proves the claim.
\end{proof}

Note that the bound is on the unnormalized measure $W_F(i,j)$, of mass $G(i,j)\le 1$; no division by a small pair occurs.

\begin{lemma}\label{lem:reg-exceptional}
Given $\eta,C_0$ put $L'=3C_0+1$ and $L=2\log B_0\,(3C_0+1)/\eta$, and let $C_1=C_L$ from Lemma~\ref{lem:reg-K}.
Fix an offset pattern and an integer $\ell\ge1$.
Let $\mathcal X$ be the set of $(\lambda,C,D)$ for which, for some arm with arm graph $J$ and endpoints $i,j$, either $G_J(i,j)<r^{-L'}$, or for some $o\in\mathcal O B_0^{[-J_0,J_0]}$ and some $v\in\{0,e_1,e_2,e_3\}$,
\[
  \sum_{k=1-J_0}^{n+J_0+1}K_{os_k}\big(J;\,2^{-\ell}os_k\,v\big)>C_1(n+2J_0+1).
\]
Then $\mathsf M_\Lambda(\mathcal X)\le \frac{\theta}{4}\,\mathsf M_\Lambda(1)$ for $r\ge r_3(\eta,C_0,\theta,\mathcal O,\ell)$.
\end{lemma}

\begin{proof}
Consider arm $2$, with $J=F-C$. The $\mathsf M_\Lambda$-mass of $\{G_{F-C}(i_2,j_2)<r^{-L'}\}$ is
$\sum_\lambda\int 1\{G_{F-C}(i_2,j_2)<r^{-L'}\}\,G_{F-C}(i_2,j_2)\,W_F(i_1,j_1)(dC)\le r^{-L'}|\Lambda|$, since $W_F(i_1,j_1)$ has mass $G(i_1,j_1)\le1$.
For one offset and one $v$, the mass of the loss event is at most $\sum_\lambda W_F(i_1,j_1)\{\cdots\}$, because the factor $G_{F-C}(i_2,j_2)$ is at most one; by Lemma~\ref{lem:reg-K} this is at most $C|\Lambda|e^{-Ln}$.
Arm $1$ is identical after exchanging the order of exposure.
There are at most $8(2J_0+1)|\mathcal O|$ such events. Since $n\ge \eta\log r/(2\log B_0)$ for large $r$, the total is at most $C(\mathcal O)\,r^{C_0}(r^{-L'}+r^{-3C_0-1})\le\frac\theta4 r^{-C_0}\le\frac\theta4\mathsf M_\Lambda(1)$ for $r$ large.
\end{proof}

\subsection{Total variation of band averages}

Fix an arm, its arm graph $J$ and an offset $o$. Write $m_k=os_k$ and
\[
  \Delta^a_k=\log a_{m_{k+1}}-\log a_{m_k},\qquad \Delta^b_k=\log b_{m_{k+1}}-\log b_{m_k}.
\]

\begin{lemma}\label{lem:reg-onesided}
If $m'\ge 8m$ are two bands as above then
\[
  a_{m'}\le CK_m(J)^{a_*} a_m,\qquad b_m\le CK_{m'}(J)^{a_*} b_{m'} .
\]
Moreover $\sup_{E_{m'}}G_J(e_{\mathrm{in}},\cdot)\le CK_m(J)^{a_*} a_m$ and $\sup_{E_m}G_J(e_{\mathrm{out}},\cdot)\le CK_{m'}(J)^{a_*} b_{m'}$.
\end{lemma}

\begin{proof}
Apply (F1) at the band $m$ with $i=e_{\mathrm{in}}\in Q_m$ and the test $V_{m'}$, supported on $|z|\ge 2m'\ge 8m$. The middle factor is $G_J(V_{m'},V_m)\le CA_{m'}\le CA_m$ by (F2) and (F3), since the supports are at distance at least $2m'-6m\ge m'$.
This gives the first inequality; the same computation with a single site $z\in E_{m'}$ in place of $V_{m'}$ gives the first supremum bound.
For the second, apply (F1) at the band $m'$ with the test $V_m$ (or a single site $z\in E_m$), supported in $Q_{6m}\subset Q_{m'}$, and $j=e_{\mathrm{out}}$ outside $Q_{8m'}$. The middle factor is $G_J(V_m,V_{m'})\le CA_{m'}$, since the supports are at distance at least $2m'-6m\ge m'$.
\end{proof}

\begin{lemma}\label{lem:reg-tv}
Outside $\mathcal X$, for every arm, every $o\in\mathcal O B_0^{[-J_0,J_0]}$ and both rows,
\[
  \sum_{k=1-J_0}^{n+J_0}\big(|\Delta^a_k|+|\Delta^b_k|\big)\le \Lambda_0\,n,
\]
with $\Lambda_0$ depending only on $\eta,C_0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:reg-onesided} with $m'=m_{k+1}=B_0m_k$, $(\Delta^a_k)^+\le C+a_*\log K_{m_k}(J)$ and $(-\Delta^b_k)^+\le C+a_*\log K_{m_{k+1}}(J)$.
For the endpoint values, (F1) at any band gives $G_J(e_{\mathrm{in}},e_{\mathrm{out}})\le CK_{m}(J)^{a_*}A_m^{-1}a_mb_m$. Outside $\mathcal X$ the left side is at least $r^{-L'}$, while $a_m,b_m\le 1$ and $A_m\ge r^{-3}$. Hence
$\log a_m,\ \log b_m\in[-(L'+3)\log r-C-a_*\log K_m(J),\,0]$.
Telescoping, the sum of the negative parts of $\Delta^a$ equals the sum of the positive parts minus the net change, so the total variation of $\log a$ over the progression is at most
\[
  2\sum_k\big(C+a_*\log K_{m_k}(J)\big)+(L'+3)\log r+C+a_*\log K_{m_{\mathrm{end}}}(J).
\]
Use $\log K\le K$, the bound on $\sum_kK_{m_k}(J)$ from the definition of $\mathcal X$, and $\log r\le 2n\log B_0/\eta$. The row $b$ is identical with the direction reversed.
\end{proof}

\subsection{Suprema and ratios}

\begin{lemma}\label{lem:reg-ratio}
Outside $\mathcal X$ the following holds for every arm. Let $k$ be such that, for every $o\in\mathcal O$ and $|t|\le J_0$,
\[
  |\Delta^a_{k+t}|+|\Delta^b_{k+t}|\le \Lambda_0/\theta' \quad\text{on the progression of }o,\qquad K_{oB_0^ts_k}(J)\le K_1 .
\]
Then (R3) and (R4) hold at $k$ with $R_0=CK_1^{a_*}e^{J_0\Lambda_0/\theta'}$.
\end{lemma}

\begin{proof}
Let $m=os_k$ and $m_\pm=B_0^{\pm1}m$. By Lemma~\ref{lem:reg-onesided}, $\sup_{E_m}G_J(e_{\mathrm{in}},\cdot)\le CK_{m_-}^{a_*}a_{m_-}\le CK_1^{a_*}e^{|\Delta^a_{k-1}|}a_m$ and $\sup_{E_m}G_J(e_{\mathrm{out}},\cdot)\le CK_{m_+}^{a_*}b_{m_+}\le CK_1^{a_*}e^{|\Delta^b_k|}b_m$. This is (R3).
For (R4) let $o<o'$ in $\mathcal O$; recall $B_0\ge 8$. Let $t\le J_0$ be least with $B_0^to\ge 8o'$.
\begin{itemize}
\item By Lemma~\ref{lem:reg-onesided} and telescoping along the progression of $o$,
\[
 a_{os_k}\le e^{\sum_{0\le t'<t}|\Delta^a_{k+t'}|}a_{B_0^tos_k}
 \le CK_1^{a_*}e^{J_0\Lambda_0/\theta'}a_{o's_k}.
\]
\item Since $B_0^{-1}o\le o'/8$, $a_{o's_k}\le CK_{B_0^{-1}os_k}^{a_*}a_{B_0^{-1}os_k}\le CK_1^{a_*}e^{|\Delta^a_{k-1}|}a_{os_k}$.
\item Since $B_0o'\ge 8o$, $b_{os_k}\le CK_{B_0o's_k}^{a_*}b_{B_0o's_k}\le CK_1^{a_*}e^{|\Delta^b_{k}|}b_{o's_k}$, telescoping one step on the progression of $o'$.
\item Applying Lemma~\ref{lem:reg-onesided} before telescoping gives
\[
 b_{o's_k}\le CK_{B_0^tos_k}^{a_*}b_{B_0^tos_k}
 \le CK_1^{a_*}e^{J_0\Lambda_0/\theta'}b_{os_k}.
\]
\end{itemize}
All bands used are of the form $oB_0^{t}s_k$ with $o\in\mathcal O$, $|t|\le J_0$.
\end{proof}

\subsection{The reverse inequality}

The following deterministic statement is where the mesh enters. It concerns an arbitrary subgraph and two arbitrary sources.

\begin{lemma}\label{lem:reverse}
For every $R_0,K_1<\infty$ there are an integer $\ell=\ell(R_0,K_1)$ and $c_2=c_2(R_0,K_1)>0$ with the following property.
Let $J\subset F$, let $m\ge2^\ell$ be a power of two with stability through $8m$, put $u=2^{-\ell}m$, and let $i,j$ be sites. Suppose that
\begin{enumerate}
\item[(a)] $\sup_{E_m}G_J(i,\cdot)\le R_0\,G_J(i,V_m)$ and $\sup_{E_m}G_J(j,\cdot)\le R_0\,G_J(j,V_m)$;
\item[(b)] $K_m(J;v)\le K_1$ for $v\in\{0,ue_1,ue_2,ue_3\}$.
\end{enumerate}
Then
\begin{equation}\label{eq:reverse}
  G_J(i,j)\ge c_2\,\frac{G_J(i,V_m)\,G_J(j,V_m)}{A_m}.
\end{equation}
\end{lemma}

\begin{proof}
Write $h=G_J(i,\cdot)$, $g=G_J(j,\cdot)$, $h_m=G_J(i,V_m)$, $g_m=G_J(j,V_m)$, and assume both are positive.
The parameters are chosen in the order
\[
  f=\frac1{48R_0},\qquad \lambda=\frac{c_\ast f^2}{512},\qquad \delta_0=2^{-\ell}\ \text{small in terms of } R_0,K_1,\lambda,
\]
where $c_\ast$ is the constant of (F2).

\emph{High sets.} Let $S_h=\{z\in E_m:h(z)\ge h_m/2\}$. Since $h_m\le h_m/2+R_0h_mV_m(S_h)$, we have $V_m(S_h)\ge 1/(2R_0)$, and likewise for $g$.

\emph{Cells and boxes.} Tile by the dyadic cubes of side $u$, called cells. $E_m$ is the union of the six closed boxes $S_{\pm i}=\{z:\pm z_i\in[2m,6m],\ |z_{i'}|\le 6m\ (i'\neq i)\}$, each with all sides between $4m$ and $12m$.
Two boxes $S_{\sigma},S_{\sigma'}$ with $\sigma'\ne-\sigma$ intersect in a box with all sides at least $4m$, and the graph on the six boxes so defined is connected with diameter two.
A cell is interior to a box if its cube of radius $3u$ about its center lies in the box. The non-interior cells of all boxes cover at most a fraction $C\delta_0$ of $E_m$, which we require to be at most $1/(100R_0)$.

\emph{Good adjacencies.} Two face-adjacent cells $Q,Q'=Q+ue_{i}$ are contained in a cube $B$ of side $2u$ of the grid translated by $0$ or by $ue_i$ (the parity of the $i$-th cell coordinate decides which). Call the adjacency \emph{good} if $d_J(B)\le\lambda A_u$, and call a cell \emph{bad} if it belongs to a bad adjacency with both cells interior.
Since $K_m(J;v)\ge (2u/m)^{3+\nu_0}A_m^{-1}\sum_{B\text{ side }2u}d_J(B)$, assumption (b) and (F3) bound the number of bad cells by
\[
  N_{\mathrm{bad}}\le C K_1\lambda^{-1}(m/u)^{3+\nu_0}A_m/A_u\le CK_1\lambda^{-1}\delta_0^{\,p_--3-\nu_0}.
\]
A coordinate line of cells is \emph{obstructed} if it contains a bad cell. The number of cell lines in one direction meeting $Q_{6m}$ is at most $(12m/u+2)^2$, and each bad cell lies on one line per direction, so the obstructed fraction is
\[
  \epsilon_{\mathrm{line}}\le CK_1\lambda^{-1}\delta_0^{\,p_--1-\nu_0},
\]
which tends to zero with $\delta_0$ because $\nu_0<p_--1$.

\emph{A chain of good adjacencies.} By pigeonhole choose boxes $S_\alpha$ and $S_\beta$ with $V_m(S_h\cap S_\alpha)\ge 1/(12R_0)$ and $V_m(S_g\cap S_\beta)\ge1/(12R_0)$.
Let $\mathcal P$ be the set of interior cells of $S_\alpha$ in which $S_h$ has density at least $f$; by the previous bounds $\mathcal P$ contains at least a fraction $1/(48R_0)$ of the interior cells of $S_\alpha$. Define $\mathcal T\subset S_\beta$ likewise for $g$.
Choose a path $S_\alpha=S_{\gamma_0},\dots,S_{\gamma_t}=S_\beta$, $t\le2$, in the box graph.
Let $P$ be uniform on $\mathcal P$, $T$ uniform on $\mathcal T$, and $Q_1,\dots,Q_t$ uniform on the interior cells of the overlaps $S_{\gamma_{\iota-1}}\cap S_{\gamma_\iota}$, all independent.
Join consecutive cells of $P,Q_1,\dots,Q_t,T$ inside their common box by changing the first, then the second, then the third coordinate. Since boxes are products of intervals, all cells used are interior cells of that box.
At most nine coordinate lines are used. The two transversal coordinates of each come from one or two of the independent random cells, and each random cell has joint density (hence also each marginal density) at most $CR_0$ relative to the uniform mesh of $Q_{6m}$. Thus each line is obstructed with probability at most $CR_0^2\epsilon_{\mathrm{line}}$. For sufficiently small $\delta_0$ the probability of any obstructed line is below $1/3$. Also $\Pr(P=T)\le 1/|\mathcal T|<1/3$ by independence, decreasing $\delta_0$ further. Thus some realization has distinct endpoints and uses no obstructed line.
This gives a chain $P=X_0,X_1,\dots,X_N=T$ of cells with good consecutive adjacencies, $1\le N\le 9\cdot 12/\delta_0$.

\emph{One step.} Let $X,X'$ be cells with a good adjacency, and suppose $h\ge q\,h_m$ on a fraction at least $f$ of $X$.
By (F2), $G(x,z)\ge c_\ast A_u$ for $x\in X$, $z\in X'$. The pairs with $G(x,z)-G_J(x,z)>c_\ast A_u/2$ form at most a fraction $2\cdot 64\lambda/c_\ast$ of $X\times X'$, since the mean loss over $X\times X'$ is at most $64\,d_J(B)$.
By Markov's inequality, for all $z$ outside a fraction $256\lambda/(c_\ast f)\le f/2$ of $X'$, at least a fraction $f/2$ of $X$ consists of sites $x$ with $h(x)\ge qh_m$ and $G_J(x,z)\ge c_\ast A_u/2$.
For such $z$ apply \cite[(2.8)]{Huang} on $J$ with tests $i$ and $z$ and the uniform weights $\pi=V_X$:
\[
  \Big(\frac{f}{2}\,qh_m\,\frac{c_\ast A_u}{2}\Big)^2\le 2h(z)\sum_{x,x'}\pi_x\pi_{x'}h(x)G_J(x,x')G_J(x',z)\le 2h(z)\,R_0h_m\,(CA_u)^2 ,
\]
using (a) and (F2) twice for the row sums over $X$. Hence $h\ge\kappa q^2h_m$ on a fraction at least $1-f/2\ge f$ of $X'$, where $\kappa=c_\ast^2f^2/(32C^2R_0)$.

\emph{Iteration and conclusion.} On $X_0=P$ we have $q_0=1/2$. Inductively $h\ge q_th_m$ on a fraction at least $f$ of $X_t$, with $q_{t+1}=\kappa q_t^2$, so $q_N\ge(\kappa/2)^{2^N}$. On $X_N=T$ the set where $h\ge q_Nh_m$ has fraction at least $1-f/2$ and the set where $g\ge g_m/2$ has fraction at least $f$, so they overlap in a fraction at least $f/2$.
Apply \cite[(2.8)]{Huang} on $J$ with tests $i,j$ and $\pi=V_T$:
\[
  \Big(\frac f2\,q_Nh_m\,\frac{g_m}2\Big)^2\le 2G_J(i,j)\,R_0h_m\,R_0g_m\,G(V_T,V_T)\le 2G_J(i,j)\,R_0^2h_mg_m\,CA_u .
\]
Finally $A_u\le C\delta_0^{-p_+}A_m$ by (F3). This gives \eqref{eq:reverse} with $c_2=c f^2(\kappa/2)^{2^{N_*+1}}\delta_0^{p_+}R_0^{-2}$,
where $N_*=\lceil108/\delta_0\rceil$ bounds the number of steps for every chain chosen above.
\end{proof}

\begin{remark}\label{rem:reverse}
The constant $c_2$ is doubly exponential in $1/\delta_0$, but it is fixed once $R_0$ and $K_1$ are fixed. Any later small parameter, such as a tube width, must be chosen after $c_2$.
No intactness of $J$ is assumed anywhere; holes enter only through the losses $d_J$, so the lemma applies with the opposite arm crossing the band.
\end{remark}

\subsection{Proof of Proposition~\ref{prop:regular}}

Fix $L,L',C_1,\Lambda_0$ by Lemmas~\ref{lem:reg-exceptional} and~\ref{lem:reg-tv}; they depend only on $\eta,C_0$.
Put $K_0=16\,q_1C_1/\theta$. Given the pattern, put $J_0$ as above, $\theta'=\theta/(32(2J_0+1)|\mathcal O|)$, $K_1=64(2J_0+1)|\mathcal O|C_1/\theta$, $R_0$ as in Lemma~\ref{lem:reg-ratio}, and $\ell,c_2$ from Lemma~\ref{lem:reverse} applied with $R_0,K_1$.
Take $r$ so large that Lemma~\ref{lem:reg-exceptional} holds with this $\ell$, $r\ge r_1(\eta,\omega)$ and $n\ge 2J_0+1$.

By Lemma~\ref{lem:reg-exceptional}, $\mathcal X$ has normalized mass at most $\theta/4$. Fix $(\lambda,C,D)\notin\mathcal X$ and an arm. For each designated $o$ the sum of $K_{os_k}(J)$ over $k$ is at most $2C_1n$, so the fraction of $k$ with $K_{os_k}(J)>K_0$ is at most $2C_1/K_0$; over both arms and all designated offsets this is at most $\theta/4$.
Similarly the fraction of $k$ at which some $K_{oB_0^ts_k}(J;v)$ with $o\in\mathcal O$, $|t|\le J_0$, $v$ one of the four translations, exceeds $K_1$ is at most $\theta/4$.
By Lemma~\ref{lem:reg-tv} and Markov's inequality, for each $o$, arm and shift $t$, the fraction of $k$ with $|\Delta^a_{k+t}|+|\Delta^b_{k+t}|>\Lambda_0/\theta'$ is at most $\theta'$. Over the $2(2J_0+1)|\mathcal O|$ choices this costs at most $\theta/16$.
At the remaining indices, (R1) and (R2) hold, (R3) and (R4) hold by Lemma~\ref{lem:reg-ratio}, and (R5) holds at every band $m=os_k$ by Lemma~\ref{lem:reverse} applied to the arm graph with its two endpoints, using (R2) and (R3).
Integrating over $(\lambda,C,D)$ proves the proposition. \qed

\section{Tubes and bridges}\label{app:bridge}
\numberedas{8}

In this appendix we prove Proposition~\ref{prop:bridge}. For a set $S$ and $t>0$ we write $S^{(t)}$ for its closed $t$-neighborhood in the maximum norm. For a measure $\mu$ on sites and a set $N$, $\mu|_N$ is its restriction to $N$.

\setcounter{subsection}{1}\setcounter{theorem}{1}\setcounter{equation}{1}%
\subsection{Choice of constants}\label{sec:bridge-constants}

The constants are fixed in the following order; each depends only on $\eta,C_0$ and the preceding ones. The scale ratios $M_1,L,M_2,B$ are powers of two.
\begin{enumerate}
\item $\theta=1/800$ and $q_1=4$; $K_0=K_0(\eta,C_0,\theta,q_1)$ from Proposition~\ref{prop:regular}.
\item $M_1$: so large that Lemma~\ref{lem:band-truncate} with $K=CK_0$ gives relative cost at most $1/10$ at ratio $M_1$.
\item $L\ge 128M_1$; $K_0'=K_0+C_6$ with $C_6$ from Lemma~\ref{lem:bridge-far}; $M_2\ge 4$: so large that Proposition~\ref{prop:protected-cut} applies with $K_0'$ at ratio $M_2$.
\item $B\ge 10^4(LM_2)^2$, also so large that Lemma~\ref{lem:bridge-vacant} applies at ratio $B/(LM_2)^2$.
\item The offset pattern $\mathcal O=\{1,L,B,B/L\}\cup\{2^{-4},\,4LM_2,\,B/(32LM_2),\,8B\}$ with designated part $\mathcal O_1=\{1,L,B,B/L\}$; then $K_1,R_0,\ell,c_2$ from Proposition~\ref{prop:regular}.
\item $\rho$: the tube radius, so small that Lemma~\ref{lem:bridge-tube-loss} gives loss at most $1/(10R_0)$ on both sides.
\item The bridge geometry of Lemma~\ref{lem:bridge-geometry}: a finite cover, its clearances, bridge widths and windows.
\item Finally, $r$ is chosen sufficiently large.
\end{enumerate}
The thresholds $M_1,L,M_2,B$ are chosen after $K_0$, and $K_0$ depends only on the number $q_1$ of designated offsets (Remark~\ref{rem:reg-order}). The constants $K_1,R_0,c_2$ may depend on all offsets, and they are fixed before $\rho$.

\subsection{Tools}

\begin{lemma}[Separated components]\label{lem:bridge-vacant}
There are $\varpi_1,C_5<\infty$ such that the following holds. Let $J\subset F$, let $\mathcal S_1$ be a finite family of disjoint marked components inside $Q_\varrho$ and $\mathcal S_2$ one outside $Q_{\varpi\varrho}$, $\varpi\ge\varpi_1$. Then the joint weight \eqref{eq:measure} of $\mathcal S_1\cup\mathcal S_2$ on $J$ lies between $C_5^{-1}$ and $C_5$ times the product of the joint weights of $\mathcal S_1$ and of $\mathcal S_2$ on $J$.
\end{lemma}

\begin{proof}
By \eqref{eq:measure} the ratio is $\big(Z_{J-S_1-S_2}Z_J/(Z_{J-S_1}Z_{J-S_2})\big)^2$ with $S_\iota$ the union of $\mathcal S_\iota$. Isolate deleted sites by removing incident bonds. With normalized spin measure, $Z_{J-S}/Z_J=\E_J\phi_S$ with $\phi_S=\exp(-\sum J_e\sigma\sigma)$ over bonds incident to $S$, a positive function of the spins on $S$ and its one-step neighborhood. These neighborhoods are disjoint, so the ratio is $(\E_J[\phi_{S_1}\phi_{S_2}]/\E_J\phi_{S_1}\E_J\phi_{S_2})^2$.
By \cite[Corollary~14.7]{Huang}, valid on free subgraphs with weakened bonds, the absolute log cross ratio of the joint law of the two neighborhoods is bounded by a constant, since the first has diameter $O(\varrho)$ and distance at least $\varpi\varrho/2$ from the second. Integrating $\phi_{S_1}\phi_{S_2}$ against the joint law and against the product of marginals gives the claim.
\end{proof}

\begin{lemma}[Deletion far from a band]\label{lem:bridge-far}
There is $C_6$ such that for $J\subset F$, a band $m$ in the stable window, and a set $S$ contained in $Q_{m}$ or disjoint from $Q_{8m}$,
$K_m(J-S)\le K_m(J)+C_6$.
\end{lemma}

\begin{proof}
Let $w,w'\in E_m$. Every site of $E_m$ is at distance at least $m$ from $S$. By \cite[(4.13)]{Huang} on $J$ with the deletion set $S$, $0\le G_J(w,w')-G_{J-S}(w,w')\le 2p_S(w)p_S(w')$, and each positive prediction onto $S$ is at most the nonlinear prediction norm, at most $C\sqrt{A_m}$ by \cite[(9.4)]{Huang} on $J$. Thus $d_{J-S}(B)-d_J(B)\le CA_m$ for every cube $B\subset E_m$, and the increase of $K_m$ is at most $\sum_{s\le m}(s/m)^{\nu_0+3}(m/s)^3C\le C_6$.
\end{proof}

\begin{lemma}[Comparison inside a homogeneous cube]\label{lem:local-row}
Let $J\subset F$ have all bonds with both endpoints in $Q_R(w)$
present at the common strength $\beta$, with arbitrary weakening
or deletion outside. Assume zero field, $\beta\in[\beta_c/2,\beta_c]$,
and \eqref{eq:stable} through $2R$ at a sufficiently small absolute
tolerance. There are absolute $c,C>0$ such that for any site
$z\notin Q_R(w)$,
\[
 G_J(z,u)\le C G_J(z,v)\qquad (u,v\in Q_{cR}(w)).
\]
A row vanishing on the cube is allowed. In this statement
homogeneity on the cube is essential to the reflection argument.
No lower bound is assumed on the row from $z$.
\end{lemma}
\begin{proof}
Write $h(u)=G_J(z,u)$. We give the local folding argument of
\cite[Lemma 10.1]{Huang} and the comparison of the rows in the
present units. Work first with a finite graph.

If $Q_{200l}(u)$ is intact and $z$ lies outside this cube, then
\begin{equation}\label{eq:fold-average}
 h(u)\le C l^{-3}\sum_{22l\le |v-u|\le138l} h(v),\qquad l\in\mathbb N.
\end{equation}
Indeed, from a current with marks $u,z$ choose a path from $u$ to
$z$ in its occupied support. Look at the first vertex of distance
$t$ from $u$. For the signed coordinate realizing that distance
and its sums with either remaining coordinate signed toward the
vertex, the three resulting normals are independent and each has
dot product at least $t$ with the displacement. Thus one such normal
$n$ lies outside any prescribed proper subspace. The path visits
all the planes $n\cdot(q-u)=j$ for
$\lceil t/2\rceil\le j\le t$ before or at that exit, since the
increments of the dot product have modulus at most one.

For fixed $n,j$, reaching the plane within $Q_t(u)$ has weight in
pair units at most $h(u+2jn/|n|_2^2)$. To verify this, take the
union of the cube edges and their reflected images, all inside
$Q_{3t}(u)$, and keep all other counts fixed. Reflection is a lattice
symmetry for these normals and integer levels. Pair reflected edges,
keep the total on each pair fixed and distinguish its copies.
By homogeneity all allocations of those copies have equal
weight. Fold onto the side of $u$. Whenever the folded support
connects $u$ to the plane, choose a path to its first plane point
using the folded data alone. Exchange the sides of one selected
copy on each path edge. The operation is its own inverse since the
folded data are unchanged. Only $u$ and its reflected image change
parity. Edges in the plane are unnecessary, and no edge jumps from
one open side to the other. The original reach event implies the
folded event, giving the bound by forgetting the restriction after
the switch.

Sum over the fixed finite set of allowed normals and average over
levels, paying $C/t$. We use this successively at $t=64l,4l,l$,
and we move the center after each reflection and exclude the span of
the previous normals. The cubes needed stay inside $Q_{200l}(u)$.
The first displacement has maximum norm between $32l$ and $128l$,
the next two total at most $10l$, and the final vertex determines
the three levels for each ordered independent triple. This proves
\eqref{eq:fold-average}.

Take $l=\lfloor cR\rfloor$ with $c$ small and $u,v\in Q_{cR}(w)$.
For $q$ in the summation shell $S$ of \eqref{eq:fold-average},
$G_J(v,q)\asymp A_l$ uniformly. In fact in $F$ this follows by
stability and \eqref{eq:power}. Deleting the layer at radius
$\lfloor R/2\rfloor$ decreases those pairs by at most $C A_R$
by \eqref{eq:positive-prediction} and \cite[(9.4)]{Huang}, since
the sites are in the central quarter. The free interior gives
a lower bound on $J$. We choose $c$ so that the deletion cost is less
than half the floor. With weights $\mathbf1_S$ and endpoints
$z,v$, \eqref{eq:twovisit} gives
\[
 (c_1 A_l\sum_S h)^2\le C h(v) A_l U_l\sum_S h
\]
by the critical row sum. Since $U_l=l^3 A_l$ this and
\eqref{eq:fold-average} prove the comparison, including the
case $\sum_S h=0$. For bounded $R$ one can also compare along
an intact path by Griffiths and the positive lower bound on
$\tanh\beta$. Pass to free exhaustion.
\end{proof}

\begin{lemma}[A tube with intact interior]\label{lem:bridge-tube}
Let $\Gamma$ be a fixed polygonal path in $\R^3$ with $s\Gamma\subset Q_{1000r}$ and $1\ll s\le r$, and $0<\delta\le1$. Let $\mathbb T=(s\Gamma)^{(\delta s)}\cap\Z^3$, and let $N_1,N_2\subset\mathbb T$ be sets within distance $\delta s/10$ of the two ends of $s\Gamma$. Let $J\subset F$ contain every bond of $F$ with both ends in $\mathbb T$, and let $z,z'\notin(s\Gamma)^{(2\delta s)}$. Then for all measures $U$ on $N_1$ and $V$ on $N_2$ of mass at most one,
\begin{equation}\label{eq:bridge-tube}
  G_J(z,z')\ge c_\Gamma\,\frac{G_J(z,U)\,G_J(V,z')}{A_s},
\end{equation}
with $c_\Gamma>0$ depending only on $\Gamma$ and $\delta$.
\end{lemma}

\begin{proof}
Take $s$ sufficiently large at fixed $\delta,\Gamma$, and put $R=\lfloor\delta s/4\rfloor$. Use lattice centers obtained by rounding points of the path and the straight segments from the two chosen terminal sites to the corresponding path ends. Every such cube of radius $R$ is intact in $J$. Lemma~\ref{lem:local-row} applies to the rows from $z,z'$ on a concentric cube of radius $c'R$ for an absolute $c'>0$. All the scales it uses are in the stable window.

Use a chain of overlapping comparison cubes along the path and the terminal segments, with consecutive centers at distance at most $c'R/2$. Its length is bounded by $N=C(1+\operatorname{length}(\Gamma)/\delta)$. With $w_*$ a rounded path point and $Q_*=Q_{\lfloor c'R/2\rfloor}(w_*)$, both rows on $Q_*$ and at every allowed terminal site are within a factor $C^N$ of their values $\alpha,\beta$ at $w_*$. If either is zero the claimed product vanishes.
Apply \cite[(2.8)]{Huang} on $J$ with tests $z,z'$ and $\pi=1_{Q_*}$: the left side is at least $(C^{-2N}|Q_*|\alpha\beta)^2$, and the right side is at most $2G_J(z,z')\,C^{2N}\alpha\beta\sum_{w,w'\in Q_*}G(w,w')\le 2G_J(z,z')C^{2N+1}\alpha\beta|Q_*|^2A_{\delta s}$.
Hence $G_J(z,z')\ge \tfrac12 C^{-6N-1}\alpha\beta/A_{\delta s}$. Since $G_J(z,U)\le C^N\alpha$, $G_J(V,z')\le C^N\beta$ and $A_{\delta s}\le C\delta^{-p_+}A_s$ by \eqref{eq:power}, the claim follows.
\end{proof}

\begin{lemma}[Two tubes]\label{lem:bridge-two}
For $s$ sufficiently large at fixed $\delta$, let $\Gamma_X,\Gamma_Y$ be fixed polygonal paths at distance at least $\epsilon>0$. For $\delta\le\delta_*(\Gamma_X,\Gamma_Y,\epsilon)$ and every $J\subset F$, the probability in two vacua on $J$ that a component meets both $(s\Gamma_X)^{(\delta s)}$ and $(s\Gamma_Y)^{(\delta s)}$ is at most $1/2$.
\end{lemma}

\begin{proof}
Cover each tube by at most $C(\Gamma)/\delta$ cubes of radius $2\delta s$. For a pair of cubes, one from each tube, at distance at least $\epsilon s/2$, Lemma~\ref{lem:wired-hit} bounds the probability of a vacuum connection by $C(A_{\epsilon s}/A_{\delta s})^2\le C(\delta/\epsilon)^{2p_-}$. Summing over pairs gives at most $C(\Gamma_X,\Gamma_Y)\epsilon^{-2p_-}\delta^{2p_--2}$, which is at most $1/2$ for small $\delta$ since $p_->1$.
\end{proof}

\begin{lemma}[Loss to a thin tube]\label{lem:bridge-tube-loss}
Let $J\subset F$, let $k\in Q_{m_-}$ and $l\notin Q_{8m_+}$, and let $T=\sigma^{(\rho s)}$ for a segment $\sigma$ with $\sigma^{(\rho s)}\subset Q_{m_+}\setminus Q_{12m_-}$, where $m_-\le m\le m_+$ are bands in the stable window with $m_\pm/s$ fixed and stability through $8m_+$.
Take $0<\rho\le\rho_0$ sufficiently small in terms of $K_1$ and
$m_\pm/s$, and take $s$ sufficiently large at fixed $\rho$, in
particular $\rho s\ge2$. Fix $D_*>0$ and assume $|\sigma|\le D_*s$.
Suppose
\[
  K_{m_\pm}(J)\le K_1,\qquad G_J(k,V_{m_-})\le R_0G_J(k,V_m),\qquad G_J(l,V_{m_+})\le R_0G_J(l,V_m),
\]
and $G_J(k,l)\ge c_2G_J(k,V_m)G_J(l,V_m)/A_m$. Then
\[
  W_J(k,l)[\text{hits }T]\le C_7\,\rho^{\,p_--1}\,G_J(k,l),
\]
with $C_7$ depending only on $K_1,R_0,c_2,D_*$ and $m_\pm/s$.
\end{lemma}

\begin{proof}
Use $\lfloor\rho s\rfloor\ge\rho s/2$ in lattice averages.
Cover $T$ by $N\le C(1+|\sigma|/(\rho s))$ cubes $P_\iota$ of radius $2\rho s$ centered on $\sigma$. By \eqref{eq:wired-hit}, $W_J(k,l)[\text{hits }P_\iota]\le m_J(k\mid P_\iota+)\,m_J(l\mid P_\iota+)$.
For $w\in E_{m_-}$ the distance from $w$ to $P_\iota$ is at least $4m_-$, and for $w\in E_{m_+}$ it is at least $m_+/2$. Pinned means increase with the couplings, so by \cite[Lemma~14.6]{Huang} on the full critical lattice, $m_J(w\mid P_\iota+)\le u_-:=CA_{m_-}/\sqrt{A_{\rho s}}$ on $E_{m_-}$ and $\le u_+:=CA_{m_+}/\sqrt{A_{\rho s}}$ on $E_{m_+}$.
For $\rho$ small in terms of $K_1$ and $m_\pm/s$, $u_\pm\le c\sqrt{A_{m_\pm}/K_1}$, and \eqref{eq:band-pin} gives
\[
  m_J(k\mid P_\iota+)\le CK_1^{b_*}\frac{u_-}{A_{m_-}}G_J(k,V_{m_-}),\qquad
  m_J(l\mid P_\iota+)\le CK_1^{b_*}\frac{u_+}{A_{m_+}}G_J(l,V_{m_+}).
\]
Using the hypotheses, $W_J(k,l)[\text{hits }P_\iota]\le CK_1^{2b_*}R_0^2c_2^{-1}\,(A_m/A_{\rho s})\,G_J(k,l)$. Summing over $\iota$ and using $A_m/A_{\rho s}\le C(\rho s/m)^{p_-}$ gives the claim.
\end{proof}

\subsection{The two cuts}

Fix the constants of \S\ref{sec:bridge-constants} through $\rho$. Both ensembles of Proposition~\ref{prop:bridge} are ensembles in the sense of Definition~\ref{def:ensemble}: the inner one has the single label $(x,a;y,b)$ with $x,y$ retained, and the outer one has labels $(a',0;b',y')$ with $a',b'$ retained. By Corollary~\ref{cor:common-index} with $\epsilon=1/20$ fix an index $k$ such that, in both ensembles, configurations at which $k$ is not regular carry at most $1/20$ of the mass. Put $s=s_k$.

We describe one side at a time. On the inner side the first arm $C$ joins $i=x$ to $j=a$, the second arm $D$ joins $k_2=y$ to $l=b$, the first band is $m=s$ and the second is $n=Ls$. On the outer side $C$ joins $i=a'$ to $j=0$, $D$ joins $k_2=b'$ to $l=y'$, $m=Bs$ and $n=Bs/L$.
The confinement events are
\[
\begin{array}{lll}
  \text{inner}&\mathcal C=\{C_1\subset Q_{M_1m}\},&\mathcal D=\{D_1\subset Q_{M_2n}\},\\
  \text{outer}&\mathcal C=\{C_1\cap Q_{m/M_1}=\varnothing\},&\mathcal D=\{D_1\cap Q_{n/M_2}=\varnothing\}.
\end{array}
\]
For a tip $u\in E_m$ the tube $T(u)$ is the closed $\rho s$-neighborhood of the radial segment from $u$ to $2LM_2s\,u/|u|$ (inner), or from $u$ to $Bs\,u/(2LM_2|u|)$ (outer).

\begin{lemma}[First cut]\label{lem:bridge-first}
Let $\mathfrak M_{\mathrm{reg}}$ be the mass of the side's ensemble on configurations at which $k$ is regular. Put
\[
  N_1=\sum_\lambda\int V_m(du)\,M_F(i,u;k_2,l)\big[\mathcal C,\ D\cap T(u)=\varnothing,\ K_m(F-D)\le K_0,\ K_n(F-D)\le K_0\big].
\]
Then $\mathfrak M_{\mathrm{reg}}\le C(K_0)\,\Gamma_1\,N_1$, where $\Gamma_1=\max_\lambda G_F(j,V_m)/A_m$.
\end{lemma}

\begin{proof}
Fix a label. Consider the extended measure
\[
  M_F(i,j;k_2,l)(dC,dD)\,1_{\mathrm{reg}}\;V_m(du)\,\frac{W_{F-D}(i,u)(dC_1)}{h_D},\qquad h_D=G_{F-D}(i,V_m).
\]
Its total mass is $\mathfrak M_{\mathrm{reg}}$ for this label, since the last factor is a probability; $h_D>0$ on regular configurations.
\emph{Confinement.} For fixed regular $(C,D)$, Lemma~\ref{lem:band-truncate} with (R1) at the band $m$ shows that $\mathcal C$ fails with conditional probability at most $1/10$.
\emph{Tube.} The fixed $\rho$ was chosen before taking $r$ large.
In particular $s\ge r^{1-2\eta}/B_0$ gives $\rho s\ge2$ uniformly
over the candidate indices. The density of $u$ against $V_m$ is $G_{F-D}(i,u)/h_D\le R_0$ by (R3). Hence the extended mass of $\{D\cap T(u)\ne\varnothing\}$ is at most
\[
  R_0\int V_m(du)\int W_F(i,j)(dC)\,1_{\mathrm{reg}_D(C)}\,W_{F-C}(k_2,l)[\text{hits }T(u)],
\]
where we exposed $C$ first and kept only the regularity conditions of the arm $D$, which depend on $C$ alone. Lemma~\ref{lem:bridge-tube-loss} applies with $J=F-C$, the bands $m_-=2^{-4}s$, $m_+=4LM_2s$ (inner) or $m_-=Bs/(32LM_2)$, $m_+=8Bs$ (outer), the middle band $m$, and $D_*=2\sqrt{3}\,m_+/s$ (since the segment lies in $Q_{m_+}$, its length is at most $2\sqrt{3}\,m_+$), by (R2), (R4) and (R5). The site $k$ of that lemma is here the endpoint of $D$ in $Q_{m_-}$, that is, $y$ on the inner side and $y'$ on the outer side. It bounds the inner integral by $C_7\rho^{p_--1}G_{F-C}(k_2,l)$, so this mass is at most $\frac{1}{10}M_F(i,j;k_2,l)$ by the choice of $\rho$.
Summing over labels, the extended mass with $\mathcal C$ and $D\cap T(u)=\varnothing$ is at least $\mathfrak M_{\mathrm{reg}}-\frac1{10}\mathfrak M_{\mathrm{reg}}-\frac1{10}\sum_\lambda M_F(\lambda)\ge\frac12\mathfrak M_{\mathrm{reg}}$, using $\mathfrak M_{\mathrm{reg}}\ge\frac{19}{20}\sum_\lambda M_F(\lambda)$.
\emph{Removing $C$.} On this event drop all regularity conditions except $K_m(F-D)\le K_0$ and $K_n(F-D)\le K_0$, which depend on $D$ only. Integrating out $C$ gives the factor
\[
  \frac{1}{h_D}\int W_{F-D}(i,j)(dC)=\frac{G_{F-D}(i,j)}{h_D}\le CK_0^{a_*}\frac{G_F(j,V_m)}{A_m}
\]
by \eqref{eq:band-cut}. What remains is $\int W_F(k_2,l)(dD)\,V_m(du)\,W_{F-D}(i,u)(dC_1)$ with the stated restrictions, which equals the integrand of $N_1$ by the exchange of exposure order in \eqref{eq:measure}.
\end{proof}

\begin{lemma}[Second cut]\label{lem:bridge-second}
Let
\[
  N_2=\sum_\lambda\int V_m(du)\,V_n(dv)\,M_F(i,u;k_2,v)\big[\mathcal C,\ \mathcal D,\ D_1\cap T(u)=\varnothing\big].
\]
Then $N_1\le C(K_0')\,\Gamma_2\,N_2$, where $\Gamma_2=\max_\lambda G_F(l,V_n)/A_n$.
\end{lemma}

\begin{proof}
Fix a label, $u$ and $C_1\in\mathcal C$. On the inner side $C_1\subset Q_{M_1s}\subset Q_n$; on the outer side $C_1$ is disjoint from $Q_{Bs/M_1}\supset Q_{8n}$. Lemma~\ref{lem:bridge-far} gives $K_n(F-C_1-D)\le K_n(F-D)+C_6\le K_0'$ whenever $K_n(F-D)\le K_0$. The tube $T(u)$ is fixed and obeys the boundary condition of Lemma~\ref{lem:tube-loss} uniformly in its direction, length and width, since it is a thickened segment. Indeed it is the sum of a segment and a cube, with a bounded number of planar faces. In the local band, slice a face along a coordinate of largest absolute normal component. Each such line meets at most $C d$ lattice sites within distance $d\ge1$ of the face and there are $O(n^2)$ lines for $d\le2n$.
Proposition~\ref{prop:protected-cut} with $H_0=F-C_1$, marks $k_2,l$, band $n$, tube $T(u)$ and ratio $M_2$ gives
\begin{multline*}
  W_{F-C_1}(k_2,l)\big[D\cap T(u)=\varnothing,\ K_n(F-C_1-D)\le K_0'\big]\\
  \le C(K_0')\frac{G_F(l,V_n)}{A_n}\,W_{F-C_1}(k_2,V_n)\big[D_1\cap T(u)=\varnothing,\ \mathcal D\big].
\end{multline*}
Integrate against $V_m(du)\,W_F(i,u)(dC_1)1_{\mathcal C}$ and use \eqref{eq:measure} again.
\end{proof}

\begin{corollary}\label{cor:bridge-cuts}
Let $N_2^{\mathrm{in}}$ and $N_2^{\mathrm{out}}$ be the masses $N_2$ of the two sides. Then
\[
  N_2^{\mathrm{in}}\ge c\,I\,\frac{A_s^2}{A_r^2},\qquad N_2^{\mathrm{out}}\ge c\,O .
\]
\end{corollary}

\begin{proof}
On the inner side $G_F(a,V_s)\le CA_r$ and $G_F(b,V_{Ls})\le CA_r$ since $|a|,|b|\ge r/C_0$, so $\Gamma_1\le CA_r/A_s$ and $\Gamma_2\le CA_r/A_{Ls}\le C(L)A_r/A_s$ by \eqref{eq:power}.
On the outer side $G_F(0,V_{Bs})\le CA_{Bs}$ and $G_F(y',V_{Bs/L})\le CA_{Bs/L}$, so $\Gamma_1,\Gamma_2\le C$.
Combine Lemmas~\ref{lem:bridge-first} and~\ref{lem:bridge-second} with $\mathfrak M_{\mathrm{reg}}\ge\frac{19}{20}I$, respectively $\ge\frac{19}{20}O$.
\end{proof}

The outer inequality is summed over labels with label-independent constants; the number of labels does not enter.

\subsection{Bridge geometry}

Write $\mathcal K$ for the compact set of tuples $(\hat u,\hat v,\hat u',\hat v')$ with $\hat u\in\bar E_1$, $\hat v\in\bar E_L$, $\hat u'\in\bar E_B$, $\hat v'\in\bar E_{B/L}$ (continuum annuli), such that $\hat v$ has distance at least $\rho$ from the radial segment $R(\hat u)$ from $\hat u$ to $2LM_2\hat u/|\hat u|$, and $\hat v'$ has distance at least $\rho$ from the radial segment $R'(\hat u')$ from $\hat u'$ to $B\hat u'/(2LM_2|\hat u'|)$.
By construction the tips of the measures $N_2^{\mathrm{in}}\otimes N_2^{\mathrm{out}}$, divided by $s$, lie in $\mathcal K$: the second tip lies on $D_1$, which misses $T(u)$.

\begin{lemma}\label{lem:bridge-geometry}
There are finitely many tuples of windows $\mathcal N^{(\varsigma)}=(N_u,N_v,N_{u'},N_{v'})^{(\varsigma)}$ whose products cover $s\mathcal K\cap(\Z^3)^4$ for all sufficiently large $r$ and the selected $s$, and for each $\varsigma$ polygonal paths $X,Y$ and widths $\delta,\epsilon>0$ with the following properties, where $\mathbb X=(sX)^{(\delta s)}$ and $\mathbb Y=(sY)^{(\delta s)}$.
\begin{enumerate}
\item[(G1)] $N_u,N_{u'}$ lie within $\delta s/10$ of the two ends of $sX$, and $N_v,N_{v'}$ within $\delta s/10$ of the two ends of $sY$.
\item[(G2)] For $u\in N_u$, every set inside $Q_{M_2Ls}$ that misses $T(u)$ misses $\mathbb X$; for $u'\in N_{u'}$, every set outside $Q_{Bs/(LM_2)}$ that misses $T(u')$ misses $\mathbb X$.
\item[(G3)] Every set inside $Q_{M_1s}$ or outside $Q_{Bs/M_1}$ misses $\mathbb Y$.
\item[(G4)] $X$ and $Y$ are at distance at least $\epsilon$, and Lemma~\ref{lem:bridge-two} applies with width $\delta$.
\item[(G5)] $0,e_1$ and all sites with $|z|\ge r$ are outside $(sX)^{(2\delta s)}\cup(sY)^{(2\delta s)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix $\kappa=(\hat u,\hat v,\hat u',\hat v')\in\mathcal K$. Let $X_\kappa$ be $R(\hat u)$, followed by a polygonal arc lying, except for its endpoints, in the open shell $\{2LM_2<|z|<B/(2LM_2)\}$ to the inner end of $R'(\hat u')$, followed by $R'(\hat u')$ in reverse. The shell is nonempty since $B>4(LM_2)^2$.
The open shell $\mathcal A=\{L<|z|<7B/L\}$ contains $\hat v$ and $\hat v'$, and neither lies on $X_\kappa$: $\hat v$ has distance at least $\rho$ from $R(\hat u)$ and radius at most $6L<2LM_2$, and $\hat v'$ has distance at least $\rho$ from $R'(\hat u')$ and radius at least $2B/L>B/(2LM_2)$. An open connected subset of $\R^3$ minus a compact polygonal arc is connected, so there is a polygonal path $Y_\kappa\subset\mathcal A\setminus X_\kappa$ from $\hat v$ to $\hat v'$. Let $2\epsilon_\kappa>0$ be the distance between $X_\kappa$ and $Y_\kappa$, and choose $\delta_\kappa\le\min(\rho/4,\epsilon_\kappa/10)$ so small that Lemma~\ref{lem:bridge-two} applies.
(G3) holds because $\mathcal A^{(\delta_\kappa)}$ avoids $Q_{M_1}$ and the exterior of $Q_{B/M_1}$, as $L\ge128M_1$. (G5) holds for $r$ large.
For (G2), the part of $(X_\kappa)^{(\delta_\kappa)}$ inside $Q_{M_2L}$ lies within $\delta_\kappa$ of $R(\hat u)$, because every point of the connecting arc satisfies $|z|\ge 2LM_2>M_2L+\delta_\kappa$ (including its endpoint on that boundary). If $\hat u_1$ is within $\rho/(8LM_2)$ of $\hat u$, then $R(\hat u_1)$ is within $\rho/2$ of $R(\hat u)$ in Hausdorff distance, so this part lies in the $\rho$-neighborhood of $R(\hat u_1)$; the outer side is identical.
Let $U_\kappa$ be the product of open balls of radius $\min(\rho/(8LM_2),\delta_\kappa/20)$ about the four coordinates of $\kappa$. Then (G1)--(G5) hold for every tuple in $U_\kappa$ with the same $X_\kappa,Y_\kappa,\delta_\kappa,\epsilon_\kappa$, after rescaling by $s$. A finite subfamily of the $U_\kappa$ covers $\mathcal K$; the windows are the lattice points of $s$ times its factors.
\end{proof}

\subsection{Recombination}

\begin{proof}[Proof of Proposition~\ref{prop:bridge}]
The product measure $N_2^{\mathrm{in}}\otimes N_2^{\mathrm{out}}$ on tip tuples is carried by $s\mathcal K$, so for one tuple of windows from Lemma~\ref{lem:bridge-geometry}, with $\mathfrak n$ the number of tuples,
\begin{equation}\label{eq:bridge-window}
  N_2^{\mathrm{in}}[u\in N_u,v\in N_v]\cdot N_2^{\mathrm{out}}[u'\in N_{u'},v'\in N_{v'}]\ \ge\ \mathfrak n^{-1}N_2^{\mathrm{in}}N_2^{\mathrm{out}} .
\end{equation}
Fix this tuple, its paths and widths, and write
\[
  U_1=V_s|_{N_u},\quad U_2=V_{Ls}|_{N_v},\quad U_3=V_{Bs}|_{N_{u'}},\quad U_4=V_{Bs/L}|_{N_{v'}} .
\]
Fix $(a',b')\in\Lambda_O$. Let $\mathcal D_1=\{D_1\subset Q_{M_2Ls},\ D_1\cap\mathbb X=\varnothing\}$, $\mathcal D_2=\{D_2\cap Q_{Bs/(LM_2)}=\varnothing,\ D_2\cap\mathbb X=\varnothing\}$, $\mathcal C_1=\{C_1\subset Q_{M_1s}\}$, $\mathcal C_2=\{C_2\cap Q_{Bs/M_1}=\varnothing\}$.

\emph{Step 1: the $D$ bridge.} Restrict the component $C$ of $x$ to miss $\mathbb Y$. Then $F-C$ contains all bonds inside $\mathbb Y$, and Lemma~\ref{lem:bridge-tube} with (G1), (G5) gives
\[
  M_F(x,a';y,b')\ge\frac{c}{A_s}\int W_F(x,a')(dC)\,1[C\cap\mathbb Y=\varnothing]\;G_{F-C}(y,U_2)\,G_{F-C}(U_4,b').
\]
Restrict the two factors to components $D_1\in\mathcal D_1$ of $W_{F-C}(y,U_2)$ and $D_2\in\mathcal D_2$ of $W_{F-C}(U_4,b')$. They are separated by the ratio $B/(LM_2)^2$, so Lemma~\ref{lem:bridge-vacant} replaces their product by $C_5^{-1}$ times their joint weight on $F-C$. By \eqref{eq:measure} the three components may be exposed in the order $D_1,D_2,C$, giving
\[
  M_F(x,a';y,b')\ge\frac{c}{A_s}\int\Theta_F(dD_1,dD_2)\,1_{\mathcal D_1\times\mathcal D_2}\;W_J(x,a')[C\cap\mathbb Y=\varnothing],\qquad J=F-D_1-D_2,
\]
where $\Theta_F(dD_1,dD_2)$ is the joint weight of the two marked components with terminal measures $U_2,U_4$.

\emph{Step 2: erasure at $\mathbb Y$ and the $C$ bridge.} By the vacant-cut formula \eqref{eq:measure} (the complementary form of \cite[(11.14)]{Huang}),
\[
  W_J(x,a')[C\cap\mathbb Y=\varnothing]=\E^{0,0}_J\big[G_{J-\mathsf B}(x,a')\big],
\]
where $\mathsf B$ is the union of the components of two vacua on $J$ that meet $\mathbb Y$. Restrict to $\mathsf B\cap\mathbb X=\varnothing$. Since $D_1,D_2$ miss $\mathbb X$, the graph $J-\mathsf B$ contains every bond inside $\mathbb X$, and Lemma~\ref{lem:bridge-tube} gives $G_{J-\mathsf B}(x,a')\ge\frac{c}{A_s}G_{J-\mathsf B}(x,U_1)\,G_{J-\mathsf B}(U_3,a')$. Restrict to $C_1\in\mathcal C_1$ and $C_2\in\mathcal C_2$ and use Lemma~\ref{lem:bridge-vacant} on $J-\mathsf B$:
\[
  W_J(x,a')[C\cap\mathbb Y=\varnothing]\ge\frac{c}{A_s}\,\E^{0,0}_J\Big[1[\mathsf B\cap\mathbb X=\varnothing]\,\Theta_{J-\mathsf B}(\mathcal C_1\times\mathcal C_2)\Big].
\]

\emph{Step 3: reversing the erasure.} Expanding both sides with \eqref{eq:measure}, for every nonnegative function $f$ of the two components,
\begin{multline*}
  \E^{0,0}_J\big[1[\mathsf B\cap\mathbb X=\varnothing]\,\Theta_{J-\mathsf B}(f)\big]\\
  =\int f\,1[(C_1\cup C_2)\cap\mathbb Y=\varnothing]\,
  \Pr^{0,0}_{J-C_1-C_2}\big(\mathbb X\not\leftrightarrow\mathbb Y\big)\,
  \Theta_J(dC_1,dC_2).
\end{multline*}
Indeed both sides are sums over disjoint sets $C_1,C_2,\mathsf B$ of the same internal factors times $(Z_{J-C_1-C_2-\mathsf B}/Z_J)^2$; the arms must miss $\mathbb Y$ because every surviving site of $\mathbb Y$ lies in $\mathsf B$, and the remaining sum over $\mathsf B$ is the stated vacuum probability. On $\mathcal C_1\times\mathcal C_2$ the arms miss $\mathbb Y$ by (G3), and the probability is at least $1/2$ by (G4) and Lemma~\ref{lem:bridge-two}. Hence
\[
  M_F(x,a';y,b')\ge\frac{c}{A_s^2}\,\Theta_F\big(\mathcal C_1,\mathcal D_1,\mathcal C_2,\mathcal D_2\big),
\]
the joint weight of four disjoint marked components with terminal measures $U_1,\dots,U_4$.

\emph{Step 4: separating inner and outer pairs.} The inner union $C_1\cup D_1$ lies in $Q_{M_2Ls}$ and the outer union outside $Q_{Bs/(LM_2)}$, so Lemma~\ref{lem:bridge-vacant} gives $\Theta_F(\cdots)\ge C_5^{-1}\Theta_F(\mathcal C_1,\mathcal D_1)\Theta_F(\mathcal C_2,\mathcal D_2)$. Now restrict further to $D_1\cap T(u)=\varnothing$ and $D_2\cap T(u')=\varnothing$, where $u,u'$ are the tips of $C_1,C_2$; by (G2) these restrictions imply $D_1\cap\mathbb X=D_2\cap\mathbb X=\varnothing$. The resulting inner factor is the integrand of $N_2^{\mathrm{in}}$ restricted to the windows, and the outer factor is that of $N_2^{\mathrm{out}}$ for the label $(a',b')$, by symmetry of $W$ in its two marks.

\emph{Conclusion.} Summing over $(a',b')\in\Lambda_O$ and using \eqref{eq:bridge-window} and Corollary~\ref{cor:bridge-cuts},
\[
  \sum_{(a',b')}M_F(x,a';y,b')\ge\frac{c}{A_s^2\mathfrak n}N_2^{\mathrm{in}}N_2^{\mathrm{out}}\ge c'\,\frac{I\,O}{A_r^2}.
\]
All constants were fixed before $r$, and the cutting index was chosen by Corollary~\ref{cor:common-index}, so $c'$ depends only on $\eta,C_0$.
\end{proof}

\begin{remark}\label{rem:bridge-measure}
Every first-arm replacement is a conditional probability draw given the original pair, and every second-arm replacement is an upper bound for an original restricted weight by Proposition~\ref{prop:protected-cut}; no estimate is applied to the resampled pair as if it had the original law. The loss to the tube in Lemma~\ref{lem:bridge-first} is computed with the original first arm exposed first.
The inequality \eqref{eq:bridge-final} is between unnormalized masses. The number of outer labels enters only through $O$.
\end{remark}

\section{The weight of the outer pairs}\label{app:integration}
\numberedas{9}

In this appendix we prove \eqref{eq:outmass}, with the notation of Section~\ref{sec:integration}.

For the outer ensemble first find a substantial response at $r_0$.
For any sufficiently small $\zeta>0$,
\[
 \mathcal B\le C_\zeta r^{b_0+\zeta}H^{a_0+\zeta}.
\]
To see this, we split the sum at $l=r H^{1/d}$ as in \eqref{eq:bubble}
and use $A_l\le C_\zeta l^{-p+\zeta/4}$ and the same bound for $A_r$.
In \eqref{eq:coarse} at $r_0$, the contribution of $U_{r_0}/\chi$
is at most
\[
 C\log(2+\chi)^C\,\frac{\mathcal B}{\chi A_{r_0}}
 \le C_\zeta \log(2+\chi)^C r^{3\zeta} H^{a_0-1+\zeta}=o(1)
\]
for $\zeta$ sufficiently small in terms of $c_*$. Absorb
logarithms and choose the power losses smaller still to obtain
\[
 K_*(r_0)\ge c_\eta r^{-3\eta b_0-\eta}H^{-a_0-\eta},
\]
using $U_{r_0} A_{r_0}=r_0^{b_0+o(1)}$.
This is a lower bound for the value of $k$ at the site $y'$ that we chose. The sum over all $a',b'$, without restriction, is $\chi^2 K_*(r_0)$. By the product
upper bound on the disjoint weight and critical comparison,
it costs at most $C U_r\chi$ to discard either near mark. Relative
to the displayed scale this is bounded by
$C r^{\eta(3b_0+1)}H^{-1+a_0+\eta}=o(1)$ for sufficiently small
$\eta$ in terms of $c_*$. The far discard is negligible by
\eqref{eq:c-tail}.

\section{Pressure derivatives and the circle theorem}\label{app:consequences}
\numberedas{10}

This appendix completes Section~\ref{sec:consequences}.

\lead{Existence of the pressure.}
For fixed $\beta<\beta_c$ use free cubes $\Lambda$ with
$P_\Lambda=|\Lambda|^{-1}\log Z_\Lambda$. Tiling by smaller cubes
of side $n$ costs at most $C/n$ per site in the large-volume
limit, by the number of cut bonds, so $P$ exists. At every real
field the plus and minus boundary effects on a fixed spin tend to
zero by \cite[Theorem 1.1]{DSS} and zero-field uniqueness.
Indeed the fixed boundary acts through a nonnegative field change
with the sign of the boundary, in the presence of the common
field. Monotone coupling gives uniqueness and convergence on every
fixed finite set. The same argument gives bulk convergence away
from the boundary of a free box.

\begin{proof}[Proof of \eqref{eq:cluster}]
In fact the covariance of two spin products on opposite groups
is bounded in absolute value by the sum of the crossed pairs.
For each group take its spin sum with repetitions. The sum plus
or minus the product is increasing. We apply association to the
four choices of signs and add the two inequalities with equal
sign product, and then we apply \cite[Corollary 1.3]{DSS} and critical
or subcritical zero-field domination at the same coupling.
This also bounds the error in factorizing every mixed submoment.
Replace them in the partition formula by their factorized values.
The resulting cumulant vanishes by independence of the groups,
proving \eqref{eq:cluster}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:sum-rule}]
For diameter $D>0$ one can split with cross distances at least
$D/(2j)$ by taking components of the graph of shorter distances.
Exponential decay at the given $\beta$ thus makes the anchored
cumulants absolutely summable, uniformly in real field and box.
We average over the anchor and use bulk convergence, and we obtain \eqref{eq:sum-rule}.
To justify differentiation, use the analogous finite-volume
identities, with first derivative the mean magnetization. The
bounds on the next derivative are uniform on compact intervals,
so the pointwise limits of derivatives are continuous. Integrate
on intervals and pass to the limit. In particular $\partial_hP=m$
is the spin mean.
\end{proof}

\lead{The circle theorem in a finite volume.}
We give the finite circle argument to make the passage to higher
orders explicit. With $n=|\Lambda|$, factor $e^{nh}$ from the
partition function and use the variable $z=e^{-2h}$. The remaining
polynomial is reciprocal of degree $n$. To check its nonvanishing
for $|z|<1$, start with distinct variables at every edge end and
multiply factors $1+\lambda(v+w)+vw$, $\lambda=e^{-2\beta}$,
ignoring positive constants. Each factor is nonzero in the
open bidisk by
$|1+\lambda v|^2-|\lambda+v|^2=(1-\lambda^2)(1-|v|^2)>0$.
At one site replace two variables in a multiaffine polynomial
$A+Bv+Cw+Dvw$ by the single variable in $A+Dz$.
With all other variables in the disk the diagonal polynomial
has no roots there, so $A\ne0$ and $|D|\le |A|$ by the product
of the roots, also if $D=0$. This proves preservation of
nonvanishing. Repeating at each site retains just choices of all
or none of its incident ends. Include $1+z$ at isolated sites.
This is the required polynomial. Thus all roots have modulus one.

\lead{The moments of the roots.}
Write these roots as $e^{-2i\theta_l}$, counting multiplicities,
and put $x_l=\sin^2\theta_l>0$. Taking absolute values for real $h$
gives
\[
 P_\Lambda(\beta,h)-P_\Lambda(\beta,0)
 =\frac1{2n}\sum_{l=1}^n \log(1+\sinh^2 h/x_l).
\]
The moments $a_j^{\Lambda}=n^{-1}\sum_l x_l^{-j}$ have finite
limits $a_j$ for fixed $\beta$ by triangular inversion of the
Taylor coefficients at zero, using convergence of all finite-box
derivatives, which we proved above. In particular $a_1=\chi$,
$D_4=4a_1-6a_2$, and in $D_{2j}$ the coefficient of $a_j$ is
$(-1)^{j-1}(2j)!/(2j)$. By log convexity of the finite moment
sequence and passage to the limit,
\[
 a_j\ge a_1(a_2/a_1)^{j-1}.
\]
Since $a_2/a_1=t^{-2\nu y_h+o(1)}$, these lower bounds have
the required powers. Inductively the lower moments in $D_{2j}$
are of strictly smaller order. The upper bounds on $D_{2j}$
therefore give the matching upper bounds on $a_j$ and the claimed
alternating leading signs. This proves \eqref{eq:responses}.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\end{document}